\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Realization and global rigidity of CAT(-1) Cauchy surfaces in anti-de Sitter (2+1)-spacetimes},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremtwo}{Theorem 2}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}

\newtheorem*{remark*}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\AdS}{\mathrm{AdS}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\sltwo}{\mathfrak{sl}_2(\R)}
\newcommand{\Mtwo}{M_2(\R)}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}
\newcommand{\Haus}{\mathcal{H}}
\newcommand{\Leb}{\mathcal{L}}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\Euc}{\mathrm{Euc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ct}{\mathrm{ct}}
\newcommand{\sys}{\mathrm{sys}}
\newcommand{\len}{\mathrm{len}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\axis}{\mathrm{axis}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\jump}{\mathrm{jump}}
\newcommand{\Cantor}{\mathrm{Cantor}}
\newcommand{\spdom}{\mathrm{sp}}
\newcommand{\amb}{\mathrm{amb}}
\newcommand{\Th}{\mathrm{Th}}
\newcommand{\full}{\mathrm{full}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\III}{\mathrm{III}}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Ad}{Ad}

\title[CAT(-1) Cauchy surfaces in anti-de Sitter (2+1)-spacetimes]{Realization and global rigidity of $\CAT(-1)$ Cauchy surfaces in anti-de Sitter $(2+1)$-spacetimes}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$. Marked globally hyperbolic maximal compact anti-de Sitter $(2+1)$-spacetimes $\Omega(\rho_L,\rho_R)$ are parameterized by pairs $(\rho_L,\rho_R)$ of marked hyperbolic metrics on $S_g$. We prove realization and global rigidity for arbitrary $\CAT(-1)$ length metrics on $S_g$ as future-convex spacelike Cauchy surfaces with prescribed left holonomy $\rho_L$. For every $\rho_L$ and every $\CAT(-1)$ length metric $d$ on $S_g$, there exist a unique right holonomy $\rho_R$ and a unique future-convex Cauchy surface $\Sigma\subset\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d)$, and the map $\rho_L\mapsto\rho_R$ is a global homeomorphism of Teichm\"uller space. As consequences, we prove Prosanov's polyhedral uniqueness conjecture for all concave hyperbolic cone-metrics and obtain a realization theorem for polar duals, with a necessary and sufficient criterion for interior Cauchy surfaces. We also prove existence for pairs of $\CAT(-1)$ metrics on future- and past-convex Cauchy surfaces. The proof of uniqueness rests on two distributional identities for invariant $1$-forms of bounded variation; existence is obtained by smooth approximation and simultaneous compactness.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Main results}\label{sec:intro-main}
Let $S_g$ be a closed oriented smooth surface of genus $g\ge 2$, with fundamental group $\Gamma:=\pi_1(S_g)$, universal cover $\widetilde S$, and Teichm\"uller space $\Teich(S_g)$ of marked hyperbolic metrics (equivalently, conjugacy classes of discrete faithful orientation-preserving Fuchsian representations $\rho\colon\Gamma\to\PSL_2(\R)$). By Mess's parameterization~\cite{Mes07}, every marked globally hyperbolic maximal compact (GHMC) anti-de Sitter $(2+1)$-spacetime $\Omega$ homeomorphic to $S_g\times\R$ is uniquely determined up to marked isometry in $\Isom_0(\AdS^3)=\PSL_2(\R)_L\times\PSL_2(\R)_R$ by its left and right holonomies $(\rho_L,\rho_R)\in\Teich(S_g)\times\Teich(S_g)$. It is realized as the quotient $\Omega(\rho_L,\rho_R):=\widetilde\Omega(\rho_L,\rho_R)/\theta_{\rho_L,\rho_R}(\Gamma)$ of the open maximal invisible domain $\widetilde\Omega(\rho_L,\rho_R)\subset\AdS^3=\PSL_2(\R)$ of the limit curve $\Lambda_{\rho_L,\rho_R}\subset\partial_\infty\AdS^3$, where $\theta_{\rho_L,\rho_R}(\gamma)(X)=\rho_L(\gamma)X\rho_R(\gamma)^{-1}$.

By a \emph{$\CAT(-1)$ length metric} $d$ on $S_g$ we mean an intrinsic length metric inducing the topology of $S_g$ and of curvature at most $-1$ in the sense of Alexandrov; no smoothness, strict curvature bound, or polyhedral structure is assumed. Its lift $\tilde d$ to $\widetilde S$ is globally $\CAT(-1)$. A \emph{future-convex spacelike Cauchy surface} $\Sigma\subset\Omega(\rho_L,\rho_R)$ is the past boundary of a closed future-convex subset of $\Omega(\rho_L,\rho_R)$ intersecting every inextendible timelike curve once; equivalently, its lift $\widetilde\Sigma\subset\widetilde\Omega(\rho_L,\rho_R)$ is a $\theta_{\rho_L,\rho_R}$-invariant future-convex spacelike achronal boundary with $\cl(\widetilde\Sigma)=\widetilde\Sigma\cup\Lambda_{\rho_L,\rho_R}$. Past-convex spacelike Cauchy surfaces are defined symmetrically. Every Cauchy surface $\Sigma\subset\Omega(\rho_L,\rho_R)$ inherits a marking homotopy equivalence $S_g\to\Sigma$ from the holonomy identification $\pi_1(\Omega(\rho_L,\rho_R))\cong\Gamma$ and is oriented by its future-directed timelike normal. We say that $\Sigma$ is \emph{marked isometric} to $(S_g,d)$ if there is an orientation-preserving isometry $(S_g,d)\to(\Sigma,d_\Sigma)$ in the marking isotopy class.

Prescribing intrinsic metrics on convex spacelike Cauchy surfaces in $\Omega(\rho_L,\rho_R)$ is the anti-de Sitter counterpart of the Weyl and Alexandrov realization problems in $\R^3$ and $\Hy^3$. Mess's parameterization suggests two problems: fixing the left holonomy $\rho_L\in\Teich(S_g)$ and a $\CAT(-1)$ metric $d$ to find $\rho_R\in\Teich(S_g)$ and a future-convex Cauchy surface $\Sigma\subset\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d)$, or prescribing a pair $(d_+,d_-)$ of $\CAT(-1)$ metrics on future- and past-convex Cauchy surfaces simultaneously in a common spacetime $\Omega(\rho_L,\rho_R)$.

In the Fuchsian case ($\rho_L=\rho_R$), Labourie and Schlenker~\cite{LS00} treated smooth strictly curved ($K<-1$) metrics, Fillastre~\cite{Fil11} treated polyhedral metrics, Labeni~\cite{Lab22} proved existence for all $\CAT(-1)$ metrics, and Fuchsian uniqueness was proved in~\cite{Tom26}. When the holonomies are allowed to differ, prior results treat smooth strictly curved metrics, hyperbolic metrics, and polyhedral metrics separately. For smooth metrics with $K<-1$, Tamburelli~\cite{Tam18} proved existence for both the problem with prescribed left holonomy and the paired problem. Chen and Schlenker~\cite{CS25} proved uniqueness for the problem with prescribed left holonomy by an elliptic maximum principle and continuity. Prosanov, Schlenker, and Smith~\cite{PSS26} proved uniqueness for the paired problem (as well as Mess's Second Conjecture on bending laminations) using Pogorelov transforms and a Poincar\'e--Hopf degree argument. For hyperbolic metrics ($K\equiv -1$, corresponding to the convex-core boundary $\partial C(\Omega)$), existence and uniqueness with prescribed left holonomy follow from Mess's parameterization~\cite{Mes07} and Thurston's Earthquake Theorem. Paired existence was proved by Diallo~\cite{Dia13} (published as Appendix~A of~\cite{BDMS21}). Paired uniqueness is Mess's First Conjecture~\cite[Questions~3.3 and~3.4]{BBD12}. It is proved in~\cite[Theorem~1.2]{TomK}; another proof, which also covers spacetimes with particles, is in~\cite[Theorem~1.1]{TomR}. The hyperbolic $\Hy^3$ convex-core analogue was proved by Dular and Schlenker~\cite{DS26}. For concave hyperbolic cone-metrics with cone angles exceeding $2\pi$ on a finite non-empty vertex set $V\subset S_g$, Prosanov~\cite{Pro25} proved existence without smallness hypotheses for both problems, proved uniqueness in a strong neighborhood of zero coming from the geometric transition to Minkowski space, and conjectured~\cite[p.~4]{Pro25} that the intrinsic metric map $I_-^s\colon\mathcal{P}_-^s\to\mathcal{D}_-^s$ is a global homeomorphism; Prosanov and Schlenker~\cite{PS26} also proved local rigidity for strictly polyhedral boundaries in a neighborhood of the Fuchsian locus.

Our first main result establishes existence and uniqueness of realizations, with prescribed left holonomy, for all $\CAT(-1)$ length metrics, and shows that the realization map is a homeomorphism of $\Teich(S_g)$. For $\CAT(0)$ metrics in flat spacetimes existence and uniqueness are proved in~\cite{TomG}, and our proof of uniqueness uses the method of that paper. Theorems~\ref{thm:main1} and~\ref{thm:main2} are extended to spacetimes with massive particles in~\cite{TomP}.

\begin{theoremone}\headlabel{1}{thm:main1}
Let $S_g$ ($g\ge 2$) be a closed oriented surface, let $\rho_L\in\Teich(S_g)$, and let $d$ be a $\CAT(-1)$ length metric on $S_g$.
\begin{enumerate}[label=(\arabic*)]
\item There exists a unique right holonomy $\rho_R\in\Teich(S_g)$ such that $\Omega(\rho_L,\rho_R)$ contains a future-convex spacelike Cauchy surface $\Sigma$ marked isometric to $(S_g,d)$, and $\Sigma$ is unique inside $\Omega(\rho_L,\rho_R)$. Fixing a lift $\rho_L\colon\Gamma\to\SL_2(\R)$ in the double cover $\SL_2(\R)$, any two marked $(\rho_L,\rho_{R,i})$-equivariant future-convex isometric embeddings $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\SL_2(\R)$ satisfy $\varphi_2(x)=\varphi_1(x)R_0$ for a constant $R_0\in\SL_2(\R)$ and $\rho_{R,2}(\gamma)=R_0^{-1}\rho_{R,1}(\gamma)R_0$ for all $\gamma\in\Gamma$; if $\rho_{R,1}=\rho_{R,2}$ in $\PSL_2(\R)$, then $R_0=\pm I$ and $\varphi_1=\varphi_2$ in $\AdS^3=\PSL_2(\R)$.
\item The realization map
\[
\Psi_d^+\colon\Teich(S_g)\longrightarrow\Teich(S_g), \qquad \rho_L\longmapsto\rho_R,
\]
is a global homeomorphism, with continuous two-sided inverse given by the past-convex realization map
\[
\bigl(\Psi_d^+\bigr)^{-1}=\Psi_d^-=r^*\circ\Psi_{r^*d}^+\circ r^*,
\]
where $r\colon S_g\to S_g$ is any fixed orientation-reversing involutive diffeomorphism.
\item For any unmarked hyperbolic metric $h_L$ and unmarked $\CAT(-1)$ metric $d$ on $S_g$, the groups $\Isom^\pm(S_g,h_L)$ and $\Isom^\pm(S_g,d)$ inject into $\Mod^\pm(S_g)$, and the oriented unmarked realization pairs $(\Omega,\Sigma)$ of $(h_L,d)$ as a future-convex spacelike Cauchy surface in a GHMC $\AdS^3$ spacetime with left metric $h_L$, up to orientation- and time-orientation-preserving isometries $(\Omega_1,\Sigma_1)\to(\Omega_2,\Sigma_2)$ (lifting to $\Isom_0(\AdS^3)=\PSL_2(\R)_L\times\PSL_2(\R)_R$), correspond bijectively to the double-coset space
\[
\Isom^+(S_g,h_L)\backslash\Mod^+(S_g)/\Isom^+(S_g,d).
\]
\end{enumerate}
\end{theoremone}

Theorem~\ref{thm:main1} implies Prosanov's polyhedral uniqueness conjecture and a realization theorem for polar duals of $\CAT(-1)$ metrics.

\begin{corollary}\label{cor:prosanov}
Let $S_g$ ($g\ge 2$), let $V\subset S_g$ be a finite non-empty set, and fix $\rho_L\in\Teich(S_g)$. Let $\mathcal{P}_-^s=\mathcal{P}_-^s(\rho_L,V)$ be Prosanov's space of future-convex bent surfaces in GHMC $\AdS^3$ spacetimes with left holonomy $\rho_L$ and vertices marked by $V$ in strictly convex position, and let $\mathcal{D}_-^s=\mathcal{D}_-^s(S_g,V)$ be the space of concave hyperbolic cone-metrics on $(S_g,V)$ with cone angles exceeding $2\pi$ at every $v\in V$, modulo self-homeomorphisms fixing $V$ pointwise and isotopic to $\id_{S_g}$~\cite[\S1.3, \S3.2, \S3.4.5]{Pro25}. Then the intrinsic metric map
\[
I_-^s\colon\mathcal{P}_-^s\longrightarrow\mathcal{D}_-^s
\]
is a global homeomorphism. Moreover, every future-convex spacelike Cauchy surface $\Sigma\subset\Omega(\rho_L,\rho_R)$ marked isometric to a concave hyperbolic cone-metric $d\in\mathcal{D}_-^s$ is bent with vertex set $V$ and coincides with $(I_-^s)^{-1}(d)$.
\end{corollary}

\begin{remark*}
Corollary~\ref{cor:prosanov} covers all cone angles above $2\pi$ as well as bent realizations that meet the future-convex boundary $\partial_f C(\Omega)$ of the convex core, and rules out non-bent or non-polyhedral realizations of concave hyperbolic cone-metrics.
\end{remark*}

\begin{corollary}\label{cor:dual}
Let $S_g$ ($g\ge 2$), let $\rho_L\in\Teich(S_g)$, and let $d^*$ be a $\CAT(-1)$ length metric on $S_g$.
\begin{enumerate}[label=(\arabic*)]
\item There exist a unique right holonomy $\rho_R\in\Teich(S_g)$ and a unique closed $\theta_{\rho_L,\rho_R}$-invariant convex subset $K$ with $\cl(\widetilde C(\rho_L,\rho_R))\subset K\subset\cl(\widetilde\Omega(\rho_L,\rho_R))$ whose future boundary is $\partial_p\widetilde C(\rho_L,\rho_R)$ such that the polar-dual past-convex boundary $\widetilde\Sigma^*:=\partial_p(K^*)\cap\widetilde\Omega(\rho_L,\rho_R)$ is a past-convex spacelike Cauchy surface in $\widetilde\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d^*)$.
\item The dual past boundary $\Sigma:=(\partial_f K\cap\widetilde\Omega(\rho_L,\rho_R))/\theta_{\rho_L,\rho_R}(\Gamma)$ is a future-convex spacelike Cauchy surface contained strictly inside the open spacetime $\Omega(\rho_L,\rho_R)$ (equivalently $\Sigma\subset\Omega(\rho_L,\rho_R)\setminus C(\Omega)$, with $\partial_f K\cap\AdS^3=\widetilde\Sigma$ and $(\Sigma^*)^*=\Sigma$) if and only if the unique past-convex realization $\Sigma^*$ of $(\rho_L,d^*)$ is disjoint from the convex core $C(\Omega)$, or equivalently $\Sigma^*$ contains no complete ambient spacelike geodesic of $\AdS^3$. In particular, $\Sigma\subset\Omega(\rho_L,\rho_R)$ is a future-convex spacelike Cauchy surface whenever:
\begin{itemize}
\item[(a)] $d^*$ is smooth with Gaussian curvature $K^*<-1$;
\item[(b)] $\Sigma^*$ is strictly polyhedral (in which case $\Sigma$ is strictly polyhedral with dual metric $d^*$); or
\item[(c)] $\rho_R=\rho_L$ and $d^*$ is not hyperbolic ($K^*\not\equiv -1$).
\end{itemize}
Conversely, whenever $\Sigma^*$ meets $\partial_p C(\Omega)$, the spacelike dual $(\Sigma^*)^*$ meets the past initial singularity $\partial_{\mathrm{past}}\Omega$ and no future-convex Cauchy surface strictly inside $\Omega(\rho_L,\rho_R)$ has dual metric $d^*$.
\end{enumerate}
\end{corollary}

\begin{remark*}
In case~(a) of Corollary~\ref{cor:dual}(2), the induced metric $I_{\Sigma^*}$ equals the third fundamental form $\III_\Sigma$, recovering the dual theorem of Chen and Schlenker~\cite{CS25}. In the converse case, where $\Sigma^*$ meets $\partial_p C(\Omega)$, taking $K^*\equiv -1$ gives $\Sigma^*=\partial_p C(\Omega)$ and $(\Sigma^*)^*=\partial_{\mathrm{past}}\Omega$.
\end{remark*}

Our second main result gives existence for the paired realization problem for all pairs of $\CAT(-1)$ metrics.

\begin{theoremtwo}\headlabel{2}{thm:main2}
Let $S_g$ ($g\ge 2$) be a closed oriented surface, and let $d_+$ and $d_-$ be any two $\CAT(-1)$ length metrics on $S_g$. Then there exists a marked GHMC $\AdS^3$ spacetime $\Omega(\rho_L,\rho_R)$ with $(\rho_L,\rho_R)\in\Teich(S_g)\times\Teich(S_g)$ containing a future-convex spacelike Cauchy surface $\Sigma_+$ marked isometric to $(S_g,d_+)$ and a past-convex spacelike Cauchy surface $\Sigma_-$ marked isometric to $(S_g,d_-)$.
\end{theoremtwo}

\begin{remark*}
Uniqueness for pairs $(d_+,d_-)$ of general $\CAT(-1)$ metrics in Theorem~\ref{thm:main2} remains open. For hyperbolic metrics $K_{d_\pm}\equiv -1$ on $\partial C(\Omega)$ it is Mess's First Conjecture~\cite[Questions~3.3 and~3.4]{BBD12}, which is proved in~\cite[Theorem~1.2]{TomK}. For pairs of hyperbolic metrics with finitely many cone points of angles greater than $2\pi$, uniqueness is proved in~\cite[Theorem~1.1]{TomK}, also if only one of the metrics has cone points; for polyhedral pairs it is asked in~\cite[Question~3.6]{BBD12}.
\end{remark*}

\subsection{Overview of the proof}\label{sec:intro-overview}
Since $d$ is only assumed $\CAT(-1)$, proving Theorem~\ref{thm:main1} requires a rigidity argument valid for all convex spacelike surfaces, together with a compactness theorem passing intrinsic distances to the limit as both holonomies vary. The rigidity proof in Sections~\ref{sec:klein}--\ref{sec:ext} uses neither compactness nor earthquake theory. Combining it with smooth approximation and precompactness in Section~\ref{sec:compact} yields Theorems~\ref{thm:main1} and~\ref{thm:main2} and Corollaries~\ref{cor:prosanov} and~\ref{cor:dual}.

In Section~\ref{sec:klein}, we set up the Lorentzian calculus on $\SL_2(\R)$ and in affine Klein charts. For a smooth future-convex immersion $\varphi$, the right Maurer--Cartan $1$-form $\alpha=d\varphi\cdot\varphi^{-1}$ and the right-translated Gauss map $G^R=n\cdot\varphi^{-1}$ obey the Maurer--Cartan equation, the ambient connection formula, and the derivative identity $\partial_v G^R=\alpha((A-J)v)$ (Lemma~\ref{lem:mc-gauss}). In all cases, including the Fuchsian one, every supporting plane to a future-convex Cauchy surface in $\widetilde\Omega_\rho$ is strictly spacelike (Lemma~\ref{lem:strict-sp}). In local affine Klein charts, convex Cauchy surfaces become Euclidean convex graphs. Completing the square gives a local speed lower bound for curves on such graphs (Lemma~\ref{lem:speed-lsc}). Proposition~\ref{prop:klein-id} collects the Klein-chart identities used later: the formula for the second fundamental form, the vanishing of the explicit spatial divergence of the coordinate density $W_1^a$, the distributional divergence of $W_1^a$ on convex graphs, and the distributional Maurer--Cartan equation showing that the jump and Cantor parts of $\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1)$ vanish.

In Section~\ref{sec:div}, we take two marked isometric future-convex embeddings $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\SL_2(\R)$ sharing the left holonomy $\rho_L$, with possibly distinct right holonomies $\rho_{R,1},\rho_{R,2}$. Both right holonomies cancel in $\alpha_i=d\varphi_i\cdot\varphi_i^{-1}$ and $G_i^R=n_i\cdot\varphi_i^{-1}$, so the $L^\infty$ $1$-forms $\omega_{12}=-\langle\alpha_1,G_2^R\rangle_{\sltwo}$, $\omega_{21}=-\langle\alpha_2,G_1^R\rangle_{\sltwo}$, and $\omega=\omega_{12}+\omega_{21}$ are $\Gamma$-invariant and descend to $S_g$. The distributional divergence $\mu=d(*_d\omega)$ is a chart-independent signed Radon measure with $\mu(S_g)=0$ (Lemma~\ref{lem:mu-mass}), and its absolutely continuous, jump, and Cantor parts are each non-negative (Lemma~\ref{lem:mu-pos}). In the absolutely continuous part the $\AdS^3$ Lie-bracket terms $C_{12}$ and $C_{21}$ cancel. In the jump part it is the boost cross-terms that cancel. For the Cantor part we blow up the transition map to a linear isometry $L$; a $\BV$ mollification estimate shows that the factor $\sqrt{\det g_2(y_0)}\,\lambda_2(y_0)$ cancels. Hence $\mu^\ac=\mu^\jump=\mu^\Cantor=0$, which imposes alignment constraints on all three parts.

To eliminate the remaining freedom, we turn in Section~\ref{sec:ext} to the distributional exterior derivative $\nu_1=-d\omega_{12}$, which is likewise a chart-independent signed Radon measure with $\nu_1(S_g)=0$ (Lemma~\ref{lem:nu-mass}). Under $\mu=0$, we show in Proposition~\ref{prop:nu-decomp} that the alignment constraints of Lemma~\ref{lem:mu-pos} and the distributional Maurer--Cartan identity of Proposition~\ref{prop:klein-id} give $\nu_1^\jump=0$, $\nu_1^\Cantor=0$, and
\[
\frac{d\nu_1^\ac}{dA_d}=(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0.
\]
Consequently, $\delta=0$ and $\alpha_1=\alpha_2$ almost everywhere, so $d(\varphi_1^{-1}\varphi_2)=0$ weakly and $\varphi_2=\varphi_1 R_0$ on $\widetilde S$ (Theorem~\ref{thm:rigidity}).

In Section~\ref{sec:compact}, we record the ambient symmetries of $\AdS^3$ and prove a criterion for the polar dual to lie in the interior (Lemma~\ref{lem:polar}) using the reverse cosmological time $\ct_\rho^+=\ct_{\sigma(\rho)}\circ\sigma$. Proposition~\ref{prop:compact} proves simultaneous compactness and marked metric convergence along a convergent sequence of representation pairs $\rho_n\to\rho$. Lower bounds on the cosmological time keep the surfaces away from the past singularity, and Lemma~\ref{lem:speed-lsc} yields lower semicontinuity of curve lengths. We then construct equivariant homeomorphisms onto the limit along gradient lines of the cosmological time; since shortest paths stay in finitely many translates of a fundamental domain, the convergence passes to the quotient distances. We also obtain a uniform lower bound on the length spectrum without curvature lower bounds (Lemma~\ref{lem:len-lb}) and approximate any $\CAT(-1)$ metric on $S_g$ by smooth $K<-1$ metrics on the same smooth structure (Lemma~\ref{lem:smooth-approx}). The main results then follow from these statements, Theorem~\ref{thm:rigidity}, Tamburelli's smooth existence theorems~\cite{Tam18}, and the earthquake bounds of Bonsante--Schlenker~\cite{BS09} and Diallo~\cite{Dia13}. Finally, in Section~\ref{sec:smooth}, the arguments of Sections~\ref{sec:div} and~\ref{sec:ext} specialize to a direct proof of rigidity for smooth surfaces with $K\le -1$, and, for $K\equiv -1$, an independent proof of uniqueness in the earthquake parameterization.

\section{Affine Klein charts in \texorpdfstring{$\AdS^3$}{AdS3}}\label{sec:klein}

\subsection{Lorentzian conventions on \texorpdfstring{$\SL_2(\R)$}{SL2(R)}}\label{sec:klein-sl2}
Identify $\Mtwo\cong\R^{2,2}$ with the symmetric bilinear form of signature $(2,2)$ given by
\[
\langle X,Y\rangle_{2,2}:=-\tfrac{1}{2}\tr\bigl(X\adj(Y)\bigr),
\qquad
\langle X,X\rangle_{2,2}=-\det(X),
\]
where $\adj\bigl(\begin{smallmatrix}a & b \\ c & d\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}d & -b \\ -c & a\end{smallmatrix}\bigr)$ satisfies $X\adj(X)=(\det X)I$ and $\adj(X)=X^{-1}$ for $X\in\SL_2(\R)$. Then
\[
\SL_2(\R)=\bigl\{X\in\Mtwo:\langle X,X\rangle_{2,2}=-1\bigr\}
\]
is the double cover of $\AdS^3=\PSL_2(\R)=\SL_2(\R)/\{\pm I\}$ with constant sectional curvature $K_\amb=-1$. The identity component of its isometry group, $\Isom_0(\SL_2(\R))=(\SL_2(\R)_L\times\SL_2(\R)_R)/\{\pm(I,I)\}$, acts by $(g_L,g_R)\cdot X=g_L X g_R^{-1}$.

On the Lie algebra $\sltwo=T_I\SL_2(\R)=I^\perp=\{\xi\in\Mtwo:\tr\xi=0\}$, we have $\adj(\xi)=-\xi$, so the induced Lorentzian inner product of signature $(-,+,+)$ is
\[
\langle\xi,\eta\rangle_{\sltwo}=\langle\xi,\eta\rangle_{2,2}=\tfrac{1}{2}\tr(\xi\eta) \qquad (\xi,\eta\in\sltwo).
\]
Fix the orthonormal basis of $\sltwo$ given by
\[
E_0:=\begin{pmatrix}0 & 1 \\ -1 & 0\end{pmatrix},
\qquad
E_1:=\begin{pmatrix}0 & 1 \\ 1 & 0\end{pmatrix},
\qquad
E_2:=\begin{pmatrix}1 & 0 \\ 0 & -1\end{pmatrix},
\]
which satisfies $\langle E_0,E_0\rangle_{\sltwo}=-1$, $\langle E_1,E_1\rangle_{\sltwo}=\langle E_2,E_2\rangle_{\sltwo}=1$, and $\langle E_i,E_j\rangle_{\sltwo}=0$ for $i\neq j$. Their matrix products are $E_0^2=-I$, $E_1^2=E_2^2=I$, $E_0E_1=-E_1E_0=E_2$, $E_1E_2=-E_2E_1=-E_0$, and $E_2E_0=-E_0E_2=E_1$. Orient $\sltwo$ by $\det(E_0,E_1,E_2)=+1$, and define the Minkowski cross product $\times_{2,1}$ on $\sltwo$ by $\langle A\times_{2,1} B,C\rangle_{\sltwo}=\det(A,B,C)$. Checking on the basis gives $E_0\times_{2,1}E_1=E_2$, $E_1\times_{2,1}E_2=-E_0$, and $E_2\times_{2,1}E_0=E_1$, matching $\frac{1}{2}[E_i,E_j]$ in every entry. Hence, for all $A,B\in\sltwo$,
\begin{equation}\label{eq:sl2-prod}
\tfrac{1}{2}[A,B]=A\times_{2,1} B,
\qquad
AB=(A\times_{2,1} B)+\langle A,B\rangle_{\sltwo}\,I.
\end{equation}
We fix the future time-orientation on $\SL_2(\R)$ by declaring the nowhere-vanishing unit timelike vector field $V_+(X):=E_0 X$ to be future-directed. On connected $\SL_2(\R)$, we have $\langle E_0 X,XE_0\rangle_{2,2}=\langle E_0,\Ad(X)E_0\rangle_{\sltwo}\le -1<0$, so $XE_0$ is also future-directed, and both left and right translations preserve time-orientation. Denote the upper hyperboloid of future unit timelike vectors in $\sltwo$ by
\[
\Hy^2:=\bigl\{n\in\sltwo:\langle n,n\rangle_{\sltwo}=-1,\ -\langle n,E_0\rangle_{\sltwo}>0\bigr\}.
\]

\subsection{The right Maurer--Cartan form}\label{sec:klein-mc}
For a smooth map $\varphi\colon U\to\SL_2(\R)$ on an open domain $U\subset\R^2$, its \emph{right Maurer--Cartan $1$-form} is $\alpha:=d\varphi\cdot\varphi^{-1}\in\Omega^1(U,\sltwo)$.

\begin{lemma}\label{lem:mc-gauss}
Let $\varphi\colon U\to\SL_2(\R)$ be a smooth map on an open domain $U\subset\R^2$.
\begin{enumerate}[label=(\arabic*)]
\item For all smooth commuting vector fields $u,v$ on $U$,
\begin{equation}\label{eq:mc}
d\alpha(u,v)=u\bigl(\alpha(v)\bigr)-v\bigl(\alpha(u)\bigr)=[\alpha(u),\alpha(v)]=2\bigl(\alpha(u)\times_{2,1}\alpha(v)\bigr).
\end{equation}
\item For any smooth tangent vector field $W=\xi\varphi$ along $\varphi$, where $\xi\colon U\to\sltwo$, the ambient Levi-Civita connection $\bar\nabla$ satisfies
\begin{equation}\label{eq:amb-conn}
\bigl(\bar\nabla_v(\xi\varphi)\bigr)\cdot\varphi^{-1}=\partial_v\xi+\xi\times_{2,1}\alpha(v).
\end{equation}
\item Suppose $\varphi\colon U\to\SL_2(\R)$ is a smooth future-convex spacelike immersion with future unit timelike normal $n(x)\in T_{\varphi(x)}\SL_2(\R)$, right-translated Gauss map $G^R:=n\cdot\varphi^{-1}\colon U\to\Hy^2\subset\sltwo$, and shape operator $A\ge 0$ defined by $\bar\nabla_v n=d\varphi(Av)$, so that $\II(u,v):=\langle d\varphi(Au),d\varphi(v)\rangle=-\langle\bar\nabla_u d\varphi(v),n\rangle\ge 0$ and the Gaussian curvature is $K_d=-1-\det A\le -1$. Orient $U$ so that $\det(G^R,\alpha(e_1),\alpha(e_2))=+1$ for every positively oriented $d$-orthonormal frame $(e_1,e_2)$, and let $J$ be the $90^\circ$ rotation ($Je_1=e_2$, $Je_2=-e_1$). Then
\begin{equation}\label{eq:gauss-deriv}
G^R\times_{2,1}\alpha(v)=\alpha(Jv),
\qquad
\partial_v G^R=\alpha\bigl((A-J)v\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), differentiating $\varphi\varphi^{-1}=I$ gives $\partial_u(\varphi^{-1})=-\varphi^{-1}(\partial_u\varphi)\varphi^{-1}=-\varphi^{-1}\alpha(u)$. Therefore
\[
u\bigl(\alpha(v)\bigr)-v\bigl(\alpha(u)\bigr)
=(\partial_u\partial_v\varphi)\varphi^{-1}-\alpha(v)\alpha(u)-(\partial_v\partial_u\varphi)\varphi^{-1}+\alpha(u)\alpha(v)
=[\alpha(u),\alpha(v)],
\]
and applying~\eqref{eq:sl2-prod} yields~\eqref{eq:mc}.

For (2), $\SL_2(\R)=\{\langle X,X\rangle_{2,2}=-1\}$ is an umbilical hypersurface of $\Mtwo\cong\R^{2,2}$ with unit timelike position normal $X$, so $\bar\nabla_v W$ is the orthogonal projection of $\partial_v W$ onto $T_\varphi\SL_2(\R)=\varphi^\perp$, namely $\bar\nabla_v W=\partial_v W+\langle\partial_v W,\varphi\rangle_{2,2}\varphi$. Right-multiplying by $\varphi^{-1}$ projects $\partial_v(\xi\varphi)\cdot\varphi^{-1}=\partial_v\xi+\xi\alpha(v)$ onto $I^\perp=\sltwo$. By~\eqref{eq:sl2-prod}, the $\sltwo$-component of $\xi\alpha(v)$ is $\xi\times_{2,1}\alpha(v)$, which proves~\eqref{eq:amb-conn}.

For (3), in any positively oriented $d$-orthonormal frame $(e_1,e_2)$, the triple $(G^R,\alpha(e_1),\alpha(e_2))$ is a positively oriented orthonormal basis of $\sltwo$. Pairing against this basis shows that $G^R\times_{2,1}\alpha(e_1)=\alpha(e_2)=\alpha(Je_1)$ and $G^R\times_{2,1}\alpha(e_2)=-\alpha(e_1)=\alpha(Je_2)$, so $G^R\times_{2,1}\alpha(v)=\alpha(Jv)$ by linearity. From~\eqref{eq:amb-conn} applied to $n=G^R\varphi$, we obtain
\[
\alpha(Av)=(\bar\nabla_v n)\cdot\varphi^{-1}=\partial_v G^R+G^R\times_{2,1}\alpha(v)=\partial_v G^R+\alpha(Jv),
\]
which rearranges to~\eqref{eq:gauss-deriv}. To confirm the sign $A\ge 0$ for future-convexity, test at $\varphi=I$ and $n=E_0$ on $\varphi(u,v)=\exp(uE_1+vE_2+\frac{1}{2}(\kappa_1 u^2+\kappa_2 v^2)E_0)$ bending toward the future $+E_0$ with $\kappa_i>0$: we have $\partial_u^2\varphi|_0=\kappa_1 E_0+I$, so $\II(e_1,e_1)=-\langle\partial_u^2\varphi,n\rangle=-\kappa_1\langle E_0,E_0\rangle=+\kappa_1>0$.
\end{proof}

\subsection{Strict spacelikeness of supporting planes}\label{sec:klein-strict}

\begin{lemma}\label{lem:strict-sp}
Let $\rho=(\rho_L,\rho_R)\in\Teich(S_g)\times\Teich(S_g)$ and let $\widetilde\Sigma\subset\widetilde\Omega_\rho$ be a $\theta_\rho$-invariant future-convex spacelike Cauchy surface, so $\widetilde\Sigma=\partial_f K_+\cap\widetilde\Omega_\rho$ with $K_+=\conv(\widetilde\Sigma\cup\Lambda_\rho)\subset\cl(\widetilde\Omega_\rho)$. Then every supporting plane $\Pi$ to $K_+$ at any point $p\in\widetilde\Sigma$ is strictly spacelike.
\end{lemma}

\begin{proof}
The argument does not distinguish the Fuchsian case $\rho_L=\rho_R$, where $\cl(\widetilde\Omega_\rho)$ does not fit in one affine chart and $\widetilde\Sigma$ may equal $\widetilde C_\rho$. In the projective quadric model $\AdS^3\subset\RP^3$, every totally geodesic plane in $\AdS^3$ is the polar dual $q^*\cap\AdS^3$ of a point $q\in\RP^3$; it is spacelike if $q\in\AdS^3$, lightlike if $q\in\partial_\infty\AdS^3$, and timelike if $q\in\dS^3$ ($\langle q,q\rangle_{2,2}>0$). For $p\in\widetilde\Sigma\subset\widetilde\Omega_\rho$, we have $p^*\cap\cl(\widetilde C_\rho)=\emptyset$, and achronality of $\widetilde\Sigma$ implies $p^*\cap\widetilde\Sigma=\emptyset$ because every point of $p^*\cap\AdS^3$ lies at timelike distance $\pi/2$ from $p$. Hence $\cl(K_+)$ lies inside the single affine chart $\RP^3\setminus p^*$.

No supporting plane $\Pi=q^*$ to $K_+$ at $p$ can be timelike. Indeed, if $q\in\dS^3$, then $\det(q)=-\langle q,q\rangle_{2,2}<0$. On rank-$1$ matrices $z=vw^T\in\Lambda_\rho\subset\cl(K_+)$, where $[w]=h_\rho([v])$ for an orientation-preserving homeomorphism $h_\rho\colon\RP^1\to\RP^1$, we have $\langle z,q\rangle_{2,2}=-\frac{1}{2}w^T\adj(q)v$. Its zero locus on $\RP^1\times\RP^1$ is the graph of the orientation-reversing projective diffeomorphism $g_q([v]):=[E_0\adj(q)v]$, which satisfies $\det(E_0\adj(q))=\det(q)<0$. Since $h_\rho$ has degree $+1$ and $g_q$ has degree $-1$, the $(1,-1)$-curve $q^*\cap\partial_\infty\AdS^3$ crosses the $(1,+1)$-curve $\Lambda_\rho$ twice with strict sign changes of $\langle\cdot,q\rangle_{2,2}$. As $\langle\cdot,p\rangle_{2,2}$ has constant sign on $\Lambda_\rho$, the affine coordinate $\langle\cdot,q\rangle_{2,2}/\langle\cdot,p\rangle_{2,2}$ takes both strictly positive and strictly negative values on $\Lambda_\rho\subset\cl(K_+)$. Thus $q^*$ cannot support $K_+$.

Nor can a supporting plane $\Pi=q^*$ at $p$ be lightlike. If $q\in\partial_\infty\AdS^3\cong\RP^1\times\RP^1$, then $q^*$ is tangent to $\partial_\infty\AdS^3$ at $q$. Since $\Lambda_\rho\subset\cl(K_+)$ is the graph of an orientation-preserving homeomorphism $h_\rho\colon\RP^1\to\RP^1$, the plane $q^*$ supports $\Lambda_\rho$ in $\RP^3\setminus p^*$ only if $q\in\Lambda_\rho$. For every $q\in\Lambda_\rho$, the dual plane $q^*$ supports $\cl(\widetilde\Omega_\rho)=(\conv(\Lambda_\rho))^*$ and therefore misses the open domain $\widetilde\Omega_\rho$, so it cannot pass through $p\in\widetilde\Sigma\subset\widetilde\Omega_\rho$. Every supporting plane at $p$ is therefore strictly spacelike.
\end{proof}

\subsection{Klein-chart identities}\label{sec:klein-id}
Given $p_0\in\widetilde\Sigma$ and a strictly spacelike supporting plane $\Pi_0$ to $\widetilde\Sigma$ at $p_0$, apply an ambient isometry $(g_L,g_R)\in\SL_2(\R)_L\times\SL_2(\R)_R$ sending $p_0\mapsto I$ and $\Pi_0\mapsto H_0=\{X\in\SL_2(\R):\langle X,E_0\rangle_{2,2}=0\}$ with future normal $E_0$. On the open projective hemisphere $\{x_0:=\frac{1}{2}\tr X>0\}\subset\SL_2(\R)$, define \emph{affine Klein coordinates} $(z_1,z_2,z_3)$ on $\{1+z_3^2-z_1^2-z_2^2>0\}$ by
\begin{equation}\label{eq:klein-coords}
X(z_1,z_2,z_3):=\rho(z)Z(z),
\qquad
Z(z):=I+z_1E_1+z_2E_2+z_3E_0,
\qquad
\rho(z):=(1+z_3^2-z_1^2-z_2^2)^{-1/2}.
\end{equation}
Since $Z(z)$ is affine in $(z_1,z_2,z_3)$, totally geodesic planes of $\AdS^3$ correspond in Klein coordinates to Euclidean affine planes $\{a_0+a_1z_1+a_2z_2+a_3z_3=0\}$.

Write $v_z:=z_1E_1+z_2E_2+z_3E_0\in\sltwo$, so $X^{-1}=\rho(I-v_z)$. On $B_{1/2}(0)\times\R\subset\R^2\times\R$, differentiating $X=\rho(I+v_z)$ with respect to $z_3$ at fixed $z=(z_1,z_2)$ gives $(\partial_{z_3}X)X^{-1}=\rho^2(E_0-E_0\times_{2,1}v_z)=\rho^2(E_0-z_1E_2+z_2E_1)$, whose squared norm is
\[
\bigl\langle(\partial_{z_3}X)X^{-1},(\partial_{z_3}X)X^{-1}\bigr\rangle_{\sltwo}=\rho^4(-1+z_1^2+z_2^2)\le -\tfrac{3}{4}\rho^4<0,
\]
with positive $E_0$-component $+\rho^2>0$. The vertical lines $s\mapsto X(z_1,z_2,s)$ are therefore strictly future-directed timelike throughout $B_{1/2}(0)\times\R$. Choose $r_0\in(0,1/6)$ small enough that every vertical line over $B_{3r_0}(0)\subset B_{1/2}(0)$ meets the achronal future-convex surface $\widetilde\Sigma$ in a unique point $z_3=f_1(z_1,z_2)$, and set $D:=B_{r_0}(0)$. Then $f_1\colon B_{3r_0}(0)\to\R$ is Euclidean convex with $f_1(0)=0$ and $0\in\partial f_1(0)$, because supporting planes are affine planes lying below $\widetilde\Sigma$ along the future timelike direction $\partial_{z_3}$.

At any $(z,z_3,p)\in B_{1/2}(0)\times\R\times\R^2$, set $u_a:=E_a+p_aE_0$ for $a\in\{1,2\}$ and define the linear map $T(v):=\rho^2(v-v\times_{2,1}v_z)$ on $\sltwo$. Since $\partial_a Z=u_a$, $\partial_a\rho=\rho^3(z_a-z_3p_a)=\rho^3\langle u_a,v_z\rangle_{\sltwo}$, and $u_a(I-v_z)=u_a-(u_a\times_{2,1}v_z)-\langle u_a,v_z\rangle_{\sltwo}I$, the $I$-terms cancel and the right Maurer--Cartan vectors are smooth algebraic functions of $(z,z_3,p)$:
\begin{equation}\label{eq:alpha-klein}
\alpha_a(z,z_3,p):=(\partial_a X)X^{-1}=T(u_a)=\rho^2(u_a-u_a\times_{2,1}v_z)\in\sltwo \qquad (a=1,2).
\end{equation}
Define the symmetric bilinear form $(g_1)_{ab}(z,z_3,p):=\langle\alpha_a,\alpha_b\rangle_{\sltwo}$ and the open strictly spacelike jet domain
\[
U_\spdom:=\bigl\{(z,z_3,p)\in B_{1/2}(0)\times\R\times\R^2:g_1(z,z_3,p)\text{ is positive definite}\bigr\}.
\]
Because $\overline{B_{2r_0}(0)}\subset B_{3r_0}(0)$ is compact, \cite[Theorem~24.7]{Roc70} and Lemma~\ref{lem:strict-sp} imply that $\{(z,f_1(z),p):z\in\overline{B_{2r_0}(0)},\ p\in\partial f_1(z)\}$ lies in a compact subset $K_\spdom\subset U_\spdom$. Hence $f_1$ is Lipschitz on $B_{2r_0}(0)$, its gradient $p=(p_1,p_2):=\nabla f_1$ belongs to $\BV_{\mathrm{loc}}(D,\R^2)\cap L^\infty$, and there exist constants $0<c_0\le C_0<\infty$ such that $c_0\|v\|_\Euc\le\|v\|_{g_1}\le C_0\|v\|_\Euc$ on $B_{2r_0}(0)$. It follows that the local chart map $\chi_1\colon(D,\|\cdot\|_\Euc)\to(\chi_1(D),\tilde d)$, $\chi_1(z):=X(z,f_1(z))$, is uniformly bi-Lipschitz: the segment between $z,z'\in D$ gives $\tilde d(\chi_1(z),\chi_1(z'))\le C_0\|z-z'\|_\Euc$, while any curve in $\widetilde\Sigma$ joining $\chi_1(z)$ and $\chi_1(z')$ that stays inside $\chi_1(B_{2r_0}(0))$ has length at least $c_0\|z-z'\|_\Euc$, and any curve exiting $\chi_1(B_{2r_0}(0))$ covers Euclidean distance at least $2r_0$ inside $B_{2r_0}(0)$ and therefore has length at least $2c_0r_0\ge c_0\|z-z'\|_\Euc$.

On $U_\spdom$, define the future unit right-translated normal $G_1^R(z,z_3,p):=-(\alpha_1\times_{2,1}\alpha_2)/\sqrt{\det g_1}$, so that $\det(G_1^R,\alpha_1,\alpha_2)=\sqrt{\det g_1}>0$. In the basis $(E_0,E_1,E_2)$, the matrix of $T$ is
\[
T=\rho^2\begin{pmatrix}1 & z_2 & -z_1 \\ z_2 & 1 & -z_3 \\ -z_1 & z_3 & 1\end{pmatrix},
\]
which satisfies $\det T=\rho^6(1+z_3^2-z_1^2-z_2^2)=\rho^4>0$. Hence
\begin{align*}
\bigl\langle(\partial_{z_3}X)X^{-1},G_1^R\bigr\rangle_{\sltwo}
&=\Bigl\langle T(E_0),-\frac{T(u_1)\times_{2,1}T(u_2)}{\sqrt{\det g_1}}\Bigr\rangle_{\sltwo} \\
&=-\frac{\det(T)\det(E_0,u_1,u_2)}{\sqrt{\det g_1}}
=-\frac{\rho^4}{\sqrt{\det g_1}}<0.
\end{align*}
Since $(\partial_{z_3}X)X^{-1}$ is future-directed timelike on $B_{1/2}(0)\times\R$, we have $G_1^R(z,z_3,p)\in\Hy^2$ throughout $U_\spdom$. Define $n_1:=G_1^R\cdot X$, the positive scalar
\begin{equation}\label{eq:lambda-def}
\lambda_1(z,z_3,p):=-\rho(z,z_3)\langle E_0,n_1(z,z_3,p)\rangle_{2,2},
\end{equation}
and the $\sltwo$-valued coordinate vector densities
\begin{equation}\label{eq:W-def}
W_1^a(z,z_3,p):=\sqrt{\det g_1}\sum_{b=1}^2(g_1^{-1})^{ab}\alpha_b(z,z_3,p) \qquad (a=1,2).
\end{equation}
Together with~\eqref{eq:lambda-pos} below, the preceding calculation shows $\sqrt{\det g_1}\,\lambda_1=\rho^4$ on $U_\spdom$.

Before proving the Klein-chart divergence identities, we record a local speed lower bound for convex Klein graphs that will be used both along jump sets in Proposition~\ref{prop:klein-id} and for length lower semicontinuity in Proposition~\ref{prop:compact}.

\begin{lemma}\label{lem:speed-lsc}
Let $f_n,f\colon B_{r_1}(0)\to\R$ ($n\ge 1$) be Euclidean convex functions on $B_{r_1}(0)\subset B_{1/2}(0)$ such that $f_n\to f$ uniformly on $B_{r_1}(0)$, $f(0)=0$, and $\|q\|_\Euc\le 1-\tilde\eps$ for a constant $\tilde\eps\in(0,1)$ and all $z\in B_{r_1}(0)$, $n\ge 1$, and $q\in\partial f_n(z)\cup\partial f(z)$. Assume that $c_0\|v\|_\Euc\le\|v\|_{g_1(z,f_n(z),q)}\le C_0\|v\|_\Euc$ for all such $(z,q)$ and $v\in\R^2$, and that $q_2=0$ for every $q=(q_1,q_2)\in\partial f(0)$. Then there exists a constant $C_1>0$ depending only on $c_0,r_1,\tilde\eps$ with the following property: for every $\eta\in(0,\sqrt{2\tilde\eps-\tilde\eps^2})$, there exists $r_*(\eta)\in(0,r_1/2)$ such that for every $r\in(0,r_*(\eta))$ there exists $M(r,\eta)$ such that for all $n\ge M(r,\eta)$ and every Lipschitz curve $c=(c_1,c_2)\colon[a,b]\to B_r(0)$, the lifted curve $\gamma_n(t):=X(c(t),f_n(c(t)))$ satisfies
\begin{equation}\label{eq:speed-lsc}
(1+C_1r)\|\gamma_n'(t)\|_{\AdS^3}^2\ge\Bigl(1-\frac{\eta^2}{2\tilde\eps-\tilde\eps^2}\Bigr)\bigl(c_2'(t)\bigr)^2
\qquad\text{for }\Leb^1\text{-a.e. }t\in[a,b].
\end{equation}
\end{lemma}

\begin{proof}
Each $f_n$ is $(1-\tilde\eps)$-Lipschitz on $B_{r_1}(0)$. By upper semicontinuity of subdifferentials under uniform convergence $f_n\to f$ of convex functions and the hypothesis $q_2=0$ on $\partial f(0)$, for any $\eta\in(0,\sqrt{2\tilde\eps-\tilde\eps^2})$ there exist $r_*(\eta)\in(0,r_1/2)$ and $M_0(\eta)$ such that $|q_2|\le\eta$ for all $n\ge M_0(\eta)$, $z\in B_{r_*(\eta)}(0)$, and $q\in\partial f_n(z)$. Given $r\in(0,r_*(\eta))$, choose $M(r,\eta)\ge M_0(\eta)$ so that $|f_n(0)|\le r$ for all $n\ge M(r,\eta)$; then $|f_n(z)|\le 2r$ on $B_r(0)$.

At $(z,z_3)=(0,0)$, we have $\rho(0)=1$ and $\alpha_a(0,0,q)=E_a+q_aE_0$, so $g_1(0,0,q)_{ab}=\delta_{ab}-q_aq_b$. Since $g_1(z,z_3,q)$ is smooth on the compact set $\overline{B_{r_1/2}(0)}\times[-2r_1,2r_1]\times\overline{B_{1-\tilde\eps}(0)}$, there is a constant $C'>0$ such that $|g_1(z,z_3,q)_{ab}-(\delta_{ab}-q_aq_b)|\le C'r$ whenever $z\in B_r(0)$ and $|z_3|\le 2r$. At $\Leb^1$-a.e.\ $t\in[a,b]$, both $c$ and $f_n\circ c$ are differentiable, and convexity of $f_n$ implies $(f_n\circ c)'(t)=q\cdot c'(t)$ for every $q\in\partial f_n(c(t))$. Writing $c'(t)=(u_1,u_2)$ and using $u_1^2+u_2^2\le c_0^{-2}\|\gamma_n'(t)\|_{\AdS^3}^2$, we obtain with $C_1:=2C'c_0^{-2}$:
\[
\|\gamma_n'(t)\|_{\AdS^3}^2
\ge u_1^2+u_2^2-(q_1u_1+q_2u_2)^2-C_1r\|\gamma_n'(t)\|_{\AdS^3}^2.
\]
Moving the error term to the left and completing the square in $u_1$ gives
\[
(1+C_1r)\|\gamma_n'(t)\|_{\AdS^3}^2
\ge (1-q_1^2)\Bigl(u_1-\frac{q_1q_2u_2}{1-q_1^2}\Bigr)^2+\Bigl(1-\frac{q_2^2}{1-q_1^2}\Bigr)u_2^2.
\]
Since $1-q_1^2\ge 1-(1-\tilde\eps)^2=2\tilde\eps-\tilde\eps^2>0$ and $|q_2|\le\eta$, this implies~\eqref{eq:speed-lsc}.
\end{proof}

\begin{proposition}\label{prop:klein-id}
Let $U_\spdom\subset B_{1/2}(0)\times\R\times\R^2$ be the strictly spacelike jet domain.
\begin{enumerate}[label=(\arabic*)]
\item Throughout $U_\spdom$,
\begin{equation}\label{eq:lambda-pos}
\lambda_1(z,z_3,p)=-\langle\partial_{z_3}X,n_1\rangle_{2,2}\ge\rho(z,z_3)^2\sqrt{1-z_1^2-z_2^2}>0.
\end{equation}
For any smooth strictly spacelike graph $z_3=f_1(z_1,z_2)$, the second fundamental form is
\begin{equation}\label{eq:II-klein}
\II_1(\partial_a,\partial_b)=\lambda_1(z,f_1,p)\,\partial_a\partial_b f_1 \qquad (a,b\in\{1,2\}).
\end{equation}
\item Throughout $U_\spdom$,
\begin{equation}\label{eq:W-expl-div}
(\partial_{z_1}+p_1\partial_{z_3})W_1^1+(\partial_{z_2}+p_2\partial_{z_3})W_1^2=0.
\end{equation}
\item For any strictly spacelike convex graph $\chi_1(z)=X(z,f_1(z))$ on $D=B_{r_0}(0)\subset B_{1/2}(0)$, extending $W_1^a$ smoothly with compact support outside a neighborhood of $K_\spdom$ gives $W_1^a(z,f_1(z),p(z))\in\BV_{\mathrm{loc}}(D,\sltwo)\cap L^\infty$, and as $\sltwo$-valued Radon measures on $D$,
\begin{equation}\label{eq:W-dist-div}
\partial_1 W_1^1+\partial_2 W_1^2=G_1^R H_1^\diff+2\sinh\Bigl(\frac{\theta_1}{2}\Bigr)\bar n_1^R\,d\Haus^1_d\llcorner J_1,
\end{equation}
where $H_1^\diff:=\sqrt{\det g_1}\,\lambda_1\tr(g_1^{-1}\widetilde D^2 f_1)\ge 0$ is a non-negative diffuse Radon measure ($\widetilde D=D^\ac+D^c$), $J_1:=J_{\nabla f_1}$ is the countably $1$-rectifiable jump set of $p=\nabla f_1$, $\theta_1:=d_{\Hy^2}(n_1^+,n_1^-)>0$ is the exterior hyperbolic dihedral angle across $J_1$, and $\bar n_1^R:=(n_1^++n_1^-)/(2\cosh(\theta_1/2))\in\Hy^2$ is the midpoint right-translated normal.
\item
\begin{itemize}
\item[(4a)] In an affine Klein chart $E\subset B_{1/2}(0)$ for a second graph $y_3=f_2(y_1,y_2)$, the smooth function $\widetilde G_2^R(y,y_3,q)$ satisfies on all of $U_\spdom$:
\begin{equation}\label{eq:G2-deriv}
(\partial_{y_b}+q_b\partial_{y_3})\widetilde G_2^R=-\widetilde G_2^R\times_{2,1}\alpha_2(\partial_{y_b}),
\qquad
\frac{\partial\widetilde G_2^R}{\partial q_d}=\lambda_2(y,y_3,q)\sum_{c=1}^2(g_2^{-1})^{cd}\alpha_2(\partial_{y_c}).
\end{equation}
\item[(4b)] For any strictly spacelike convex graph $\chi_1\colon D\to\SL_2(\R)$, the components $\alpha_1(\partial_b)=(\partial_b\chi_1)\chi_1^{-1}$ belong to $\BV_{\mathrm{loc}}(D,\sltwo)\cap L^\infty$, and their distributional exterior derivative satisfies
\begin{equation}\label{eq:mc-dist}
\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1)=\bigl[\alpha_1(\partial_1),\alpha_1(\partial_2)\bigr]\Leb^2\in L^\infty_{\mathrm{loc}}(D,\sltwo)\cdot\Leb^2.
\end{equation}
In particular, $(\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1))^j=0$ and $(\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1))^c=0$ on $D$.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
We prove (4a) before (3), since the proof of (3) uses it.

\emph{Proof of (1).} Differentiating $X=\rho Z$ in $z_3$ gives $\partial_{z_3}X=(\partial_{z_3}\rho)Z+\rho E_0$. Since $\langle Z,n_1\rangle_{2,2}=\rho^{-1}\langle X,n_1\rangle_{2,2}=0$, we obtain $-\langle\partial_{z_3}X,n_1\rangle_{2,2}=-\rho\langle E_0,n_1\rangle_{2,2}=\lambda_1$. Both $\partial_{z_3}X$ and $n_1$ are future-directed timelike in $T_X\SL_2(\R)$ with $\langle n_1,n_1\rangle_{2,2}=-1$ and $-\langle\partial_{z_3}X,\partial_{z_3}X\rangle_{2,2}=\rho^4(1-z_1^2-z_2^2)>0$, so the reverse Cauchy--Schwarz inequality yields~\eqref{eq:lambda-pos}. For a smooth graph $\chi_1(z)=\rho(z,f_1(z))Z(z,f_1(z))$, projecting $\partial_a\partial_b\chi_1$ onto $T_{\chi_1}\SL_2(\R)$ adds a multiple of $\chi_1$, which is orthogonal to $n_1$; hence $\II_1(\partial_a,\partial_b)=-\langle\partial_a\partial_b\chi_1,n_1\rangle_{2,2}$. Expanding $\partial_a\partial_b(\rho Z)$ and observing that $Z=\rho^{-1}\chi_1$ and $\partial_c Z=\rho^{-1}(\partial_c\chi_1-(\partial_c\rho)Z)$ are orthogonal to $n_1$, only the term $\rho\partial_a\partial_b Z=\rho(\partial_a\partial_b f_1)E_0$ survives pairing with $-n_1$, which proves~\eqref{eq:II-klein}.

\emph{Proof of (2).} For any smooth spacelike immersion $\varphi\colon D\to\SL_2(\R)$, the intrinsic divergence of $d\varphi$ is
\[
\frac{1}{\sqrt{\det g}}\sum_{a=1}^2\bar\nabla_{\partial_a}\Bigl(\sqrt{\det g}\sum_{b=1}^2 g^{ab}\partial_b\varphi\Bigr)
=\sum_{a,b=1}^2 g^{ab}\bigl(\bar\nabla_{\partial_a}\partial_b\varphi-\Gamma_{ab}^c\partial_c\varphi\bigr)
=\sum_{a,b=1}^2 g^{ab}\II(\partial_a,\partial_b)\,n=Hn.
\]
Right-multiplying by $\varphi^{-1}$ and applying~\eqref{eq:amb-conn} to $\xi=W^a=\sqrt{\det g}\sum_b g^{ab}\alpha_b$, we obtain
\[
\sum_{a=1}^2\bigl(\partial_a W^a+W^a\times_{2,1}\alpha_a\bigr)=\sqrt{\det g}\,HG^R.
\]
Since $g^{ab}$ is symmetric in $(a,b)$ whereas $\alpha_b\times_{2,1}\alpha_a$ is skew-symmetric, $\sum_{a=1}^2 W^a\times_{2,1}\alpha_a=0$. Thus, for every smooth spacelike immersion $\varphi\colon D\to\SL_2(\R)$,
\begin{equation}\label{eq:W-smooth-div}
\partial_1 W^1+\partial_2 W^2=\sqrt{\det g}\,HG^R.
\end{equation}
Fix $(z_0,z_{3,0},p_0)\in U_\spdom$ and consider the affine graph $f_\aff(z):=z_{3,0}+p_0\cdot(z-z_0)$, which has constant gradient $p_0$ and lies in a totally geodesic spacelike plane ($H_\aff=0$). Evaluating~\eqref{eq:W-smooth-div} at $z_0$ proves~\eqref{eq:W-expl-div}.

\emph{Proof of (4a).} Along a smooth strictly spacelike graph $y_3=f_2(y_1,y_2)$ in $E$, comparing~\eqref{eq:gauss-deriv} with~\eqref{eq:II-klein} and the chain rule for $\widetilde G_2^R(y,f_2(y),q)$ shows that, for $b=1,2$,
\[
(\partial_{y_b}+q_b\partial_{y_3})\widetilde G_2^R+\sum_{d=1}^2\frac{\partial\widetilde G_2^R}{\partial q_d}\,(\partial_{y_b}q_d)
=-\widetilde G_2^R\times_{2,1}\alpha_2(\partial_{y_b})+\lambda_2(y,f_2,q)\sum_{c,d=1}^2(g_2^{-1})^{cd}\alpha_2(\partial_{y_c})\,(\partial_{y_b}q_d).
\]
Fix $(y_0,y_{3,0},q_0)\in U_\spdom$. On the affine graph $f_2(y)=y_{3,0}+q_0\cdot(y-y_0)$, all second derivatives vanish, so we obtain the first identity in~\eqref{eq:G2-deriv}. On $f_2(y)=y_{3,0}+q_0\cdot(y-y_0)+\frac{1}{2}(y_d-y_{0,d})^2$ evaluated at $b=d$, we obtain the second identity in~\eqref{eq:G2-deriv}.

\emph{Proof of (3).} For the diffuse part, comparing~\eqref{eq:II-klein}, \eqref{eq:W-expl-div}, \eqref{eq:W-smooth-div}, and the chain rule on smooth graphs with any symmetric Hessian $S=(S_{ab})$ at $z_0$ yields the algebraic identity on $U_\spdom$:
\begin{equation}\label{eq:dW-dp}
\sum_{a,b=1}^2\frac{\partial W_1^a}{\partial p_b}(z,z_3,p)\,S_{ab}
=\sqrt{\det g_1}\,\lambda_1\Bigl(\sum_{a,b=1}^2(g_1^{-1})^{ab}S_{ab}\Bigr)G_1^R(z,z_3,p)
\qquad(S=S^T\in\R^{2\times 2}).
\end{equation}
For a convex graph $f_1$, the map $z\mapsto(z_1,z_2,f_1(z))$ is Lipschitz and thus has zero jump and Cantor derivatives, while $p=\nabla f_1\in\BV_{\mathrm{loc}}(D,\R^2)\cap L^\infty$ has vanishing distributional curl $\partial_1 p_2-\partial_2 p_1=0$. By uniqueness of the Lebesgue decomposition, its diffuse derivative $\widetilde Dp=\widetilde D^2 f_1$ is a symmetric positive-semidefinite matrix-valued Radon measure. We apply Vol'pert's chain rule~\cite[Theorem~3.96]{AFP00} to $(z,f_1(z),p(z))\mapsto W_1^a$ and eliminate the explicit $(z,z_3)$-terms by~\eqref{eq:W-expl-div}. Contracting $\partial W_1^a/\partial p_b$ against $\widetilde D^2 f_1$ by means of~\eqref{eq:dW-dp}, we obtain
\[
\tilde\partial_1 W_1^1+\tilde\partial_2 W_1^2=G_1^R\sqrt{\det g_1}\,\lambda_1\tr\bigl(g_1^{-1}\widetilde D^2 f_1\bigr)=G_1^R H_1^\diff,
\qquad H_1^\diff\ge 0.
\]

For the jump part, at $\Haus^1$-a.e.\ $x_0\in J_1$, rotate Euclidean coordinates $(z_1,z_2)$ on $\R^2$ by an element of $\SO(2)$ so that the unit Euclidean normal to $J_1$ pointing from the $-$ side to the $+$ side is $\nu_J=(1,0)$ and the oriented unit tangent is $T_E=(0,1)$. Continuity of $f_1$ across $J_1$ gives $p_2^+=p_2^-$, so $\alpha_1(\partial_2)^+=\alpha_1(\partial_2)^-$ at $x_0$. Both sides agree on $\lambda_J:=\sqrt{(g_1^+)_{22}}=\sqrt{(g_1^-)_{22}}>0$ and on the single-valued intrinsic unit tangent $t_1:=\lambda_J^{-1}\alpha_1(\partial_2)^\pm\in\sltwo$.

We verify that $d\Haus^1_d=\lambda_J\,d\Haus^1_E$ along $J_1$. Cover the countably $1$-rectifiable set $J_1$ up to an $\Haus^1$-null set by a countable family of $C^1$ Euclidean unit-speed curves $\sigma\colon(-\delta,\delta)\to D$. At $\Haus^1$-a.e.\ $x_0=\sigma(0)\in J_1$ with $\sigma'(0)=T_E$, the subdifferential $\partial f_1(x_0)$ is a $1$-dimensional segment orthogonal to $T_E$, since points where $\partial f_1$ has non-empty interior are countable. Hence $q\cdot T_E=p_2$ is constant on $\partial f_1(x_0)$. By upper semicontinuity of $\partial f_1$, any selection $q_\tau\in\partial f_1(\sigma(\tau))$ satisfies $(f_1\circ\sigma)'(\tau)=q_\tau\cdot\sigma'(\tau)\to p_2$ uniformly over $\Leb^1$-a.e.\ $\tau\to 0$, and in particular $f_1\circ\sigma$ is differentiable at $0$ with derivative $p_2$. Since $X$ is smooth, $\|(\chi_1\circ\sigma)'(\tau)\|_{\AdS^3}\to\lambda_J(x_0)$ as $\tau\to 0$, which bounds the metric derivative of $\chi_1\circ\sigma$ at $0$ from above by $\lambda_J(x_0)$. For the reverse bound, apply an ambient isometry sending $(\chi_1(x_0),\bar n_1^R\chi_1(x_0),t_1\chi_1(x_0))\mapsto(I,E_0,E_2)$. In the resulting Klein chart near $0$, the surface is a convex graph $\tilde f_1$ on $B_{r_1}(0)$ with $\tilde f_1(0)=0$, uniform lower $g_1$-ellipticity constant $\tilde c_0>0$, and (after shrinking $r_1>0$) $\|q\|_\Euc\le 1-\tilde\eps<1$ on $B_{r_1}(0)$, while the coordinate curve $c_\sigma$ satisfies $c_\sigma(0)=0$ and $c_\sigma'(0)=(0,\lambda_J)$. Every supporting normal $N(q)=(E_0+q_1E_1+q_2E_2)/\sqrt{1-\|q\|_\Euc^2}$ ($q\in\partial\tilde f_1(0)$) is orthogonal to the tangent vector $\lambda_J E_2$, so $q_2=0$ for all $q\in\partial\tilde f_1(0)$. For small $h\neq 0$, any near-minimizing curve in $\widetilde\Sigma$ from $\chi_1(\sigma(0))$ to $\chi_1(\sigma(h))$ stays inside the chart image of $B_r(0)$ (exiting costs length at least $\tilde c_0 r$); we apply Lemma~\ref{lem:speed-lsc} to the constant sequence $\tilde f_1$ along such a curve and integrate; dividing by $|h|$ and letting $h\to 0$, then $r,\eta\downarrow 0$, we see that the metric derivative at $0$ is at least $\lambda_J(x_0)$. By the metric area formula, $d\Haus^1_d=\lambda_J\,d\Haus^1_E$ on $J_1$.

On each side $\pm$ at $x_0$, the vector $v_\pm^b:=[(g_1^\pm)^{-1}]^{1b}$ satisfies $g_1^\pm(v_\pm,\partial_2)=0$, $v_\pm^1=(g_1^\pm)_{22}/\det g_1^\pm>0$, and $g_1^\pm(v_\pm,v_\pm)=\lambda_J^2/\det g_1^\pm$. Hence $\nu_d^\pm:=(\sqrt{\det g_1^\pm}/\lambda_J)v_\pm$ is the intrinsic $g_1^\pm$-unit conormal pointing from $-$ to $+$. Setting $u_\perp^\pm:=\alpha_1(\nu_d^\pm)\in\sltwo$, we obtain
\begin{equation}\label{eq:W-jump-frame}
\frac{W_1^1(x_0^\pm)}{\lambda_J}=\frac{\sqrt{\det g_1^\pm}}{\lambda_J}\sum_{b=1}^2[(g_1^\pm)^{-1}]^{1b}\alpha_1(\partial_b)^\pm=u_\perp^\pm.
\end{equation}
Both $(n_1^+,u_\perp^+,t_1)$ and $(n_1^-,u_\perp^-,t_1)$, where $n_1^\pm:=G_1^R(x_0^\pm)\in\Hy^2$, are positively oriented orthonormal frames of $\sltwo$ sharing $t_1$, so $n_1^\pm$ and $u_\perp^\pm$ lie in the $(1,1)$-plane $t_1^\perp$. Convexity of $f_1$ gives $p_1^+>p_1^-$, and the second formula in~\eqref{eq:G2-deriv} (proved in (4a)) gives $\partial G_1^R/\partial p_1=\lambda_1\sum_{c=1}^2(g_1^{-1})^{c1}\alpha_1(\partial_c)=(\lambda_1\lambda_J/\sqrt{\det g_1})u_\perp$ with $\lambda_1>0$. Increasing $p_1$ from $p_1^-$ to $p_1^+$ therefore boosts $G_1^R$ in the $+u_\perp$ direction by hyperbolic angle $\theta_1=d_{\Hy^2}(n_1^+,n_1^-)>0$. Setting $\bar n_1^R:=(n_1^++n_1^-)/(2\cosh(\theta_1/2))$ and $\bar u_\perp:=(u_\perp^++u_\perp^-)/(2\cosh(\theta_1/2))$, so $\det(\bar n_1^R,\bar u_\perp,t_1)=+1$, we have
\begin{equation}\label{eq:jump-boost}
n_1^\pm=\cosh\frac{\theta_1}{2}\,\bar n_1^R\pm\sinh\frac{\theta_1}{2}\,\bar u_\perp,
\qquad
u_\perp^\pm=\pm\sinh\frac{\theta_1}{2}\,\bar n_1^R+\cosh\frac{\theta_1}{2}\,\bar u_\perp.
\end{equation}
By the $\BV$ jump formula~\cite[Theorem~3.77]{AFP00} and~\eqref{eq:W-jump-frame}--\eqref{eq:jump-boost},
\[
\bigl(W_1^1(x_0^+)-W_1^1(x_0^-)\bigr)\,d\Haus^1_E\llcorner J_1
=\lambda_J(u_\perp^+-u_\perp^-)\,d\Haus^1_E\llcorner J_1
=2\sinh\Bigl(\frac{\theta_1}{2}\Bigr)\bar n_1^R\,d\Haus^1_d\llcorner J_1,
\]
which completes the proof of~\eqref{eq:W-dist-div}.

\emph{Proof of (4b).} Fix a precompact open subset $U\Subset D$, let $\rho_\eps\in C^\infty_c(B_\eps(0))$ be standard mollifiers, and set $\chi_1^\eps:=\chi_1*\rho_\eps\in C^\infty(\overline U,\Mtwo)$. Since $\chi_1$ is Lipschitz on $D$ with $\det(\chi_1)=1$, we have $\chi_1^\eps\to\chi_1$ uniformly on $\overline U$, so $\det(\chi_1^\eps)\ge\frac{1}{2}$ for small $\eps>0$ and $(\chi_1^\eps)^{-1}\to\chi_1^{-1}$ uniformly on $\overline U$. Moreover, $\partial_b\chi_1^\eps=(\partial_b\chi_1)*\rho_\eps$ is uniformly bounded in $L^\infty(U)$ and converges to $\partial_b\chi_1$ in $L^2(U)$. Hence $\alpha_b^\eps:=(\partial_b\chi_1^\eps)(\chi_1^\eps)^{-1}\to\alpha_1(\partial_b)$ in $L^2(U)$ with uniform $L^\infty$ bounds, and $[\alpha_1^\eps,\alpha_2^\eps]\to[\alpha_1(\partial_1),\alpha_1(\partial_2)]$ in $L^1(U)$. For each smooth map $\chi_1^\eps\colon U\to\GL_2(\R)$, identity~\eqref{eq:mc} reads $\partial_1\alpha_2^\eps-\partial_2\alpha_1^\eps=[\alpha_1^\eps,\alpha_2^\eps]$, so for every $\eta\in C^\infty_c(U)$,
\[
-\int_U\bigl((\partial_1\eta)\alpha_2^\eps-(\partial_2\eta)\alpha_1^\eps\bigr)\,dz=\int_U\eta[\alpha_1^\eps,\alpha_2^\eps]\,dz.
\]
Passing to the limit $\eps\to 0$ proves~\eqref{eq:mc-dist}. By uniqueness of the Lebesgue decomposition of $\BV$ derivatives, the jump and Cantor parts of $\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1)$ vanish on $D$.
\end{proof}
\space
\section{The Hodge divergence identity}\label{sec:div}

This section adapts the divergence identity of~\cite[Section~4]{TomG} from flat spacetimes to anti-de Sitter space: Lemmas~\ref{lem:mu-mass} and~\ref{lem:mu-pos} correspond to~\cite[Lemmas~4.1(2) and~4.2]{TomG}, the $1$-forms are defined in the same way, with the right Maurer--Cartan form in place of the differential of the embedding, and the decomposition into three parts is the same.

Throughout Sections~\ref{sec:div} and~\ref{sec:ext}, let $\Sigma_1\subset\Omega(\rho_L,\rho_{R,1})$ and $\Sigma_2\subset\Omega(\rho_L,\rho_{R,2})$ be two future-convex spacelike Cauchy surfaces sharing the same left holonomy $\rho_L\in\Teich(S_g)$, with right holonomies $\rho_{R,1},\rho_{R,2}\in\Teich(S_g)$, and carrying the same marked induced $\CAT(-1)$ metric $(S_g,d)$.

\subsection{Invariant \texorpdfstring{$1$}{1}-forms and vanishing total mass}\label{sec:div-mass}
Fix a lift $\rho_L\colon\Gamma\to\SL_2(\R)$ of the Fuchsian representation $\bar\rho_L\colon\Gamma\to\PSL_2(\R)$~\cite{Cul86}, and choose continuous lifts $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\SL_2(\R)$ of the marked orientation-preserving isometric embeddings on the simply connected universal cover $\widetilde S$. For each $\gamma\in\Gamma$ and $i\in\{1,2\}$, the continuous map $x\mapsto\varphi_i(\gamma x)^{-1}\rho_L(\gamma)\varphi_i(x)$ into $\SL_2(\R)$ projects to the constant $\bar\rho_{R,i}(\gamma)\in\PSL_2(\R)$ on connected $\widetilde S$ and is therefore constant. Denoting this constant by $\rho_{R,i}(\gamma)\in\SL_2(\R)$ gives the equivariance
\begin{equation}\label{eq:sl2-equiv}
\varphi_i(\gamma x)=\rho_L(\gamma)\varphi_i(x)\rho_{R,i}(\gamma)^{-1}
\qquad(\gamma\in\Gamma,\ x\in\widetilde S,\ i=1,2).
\end{equation}
Since $\rho_L$ is a homomorphism, \eqref{eq:sl2-equiv} implies $\rho_{R,i}(\gamma_1\gamma_2)=\rho_{R,i}(\gamma_1)\rho_{R,i}(\gamma_2)$, so $\rho_{R,i}$ is a homomorphism into $\SL_2(\R)$.

At $\Haus^2_d$-a.e.\ $x\in\widetilde S$, where $\varphi_1,\varphi_2$ are differentiable and $G_1^R,G_2^R$ are single-valued, define the $L^\infty$ $1$-forms
\begin{equation}\label{eq:omega-def}
\omega_{12}(v):=-\langle\alpha_1(v),G_2^R(x)\rangle_{\sltwo},
\qquad
\omega_{21}(v):=-\langle\alpha_2(v),G_1^R(x)\rangle_{\sltwo},
\qquad
\omega:=\omega_{12}+\omega_{21}.
\end{equation}
Differentiating~\eqref{eq:sl2-equiv} under $\gamma\in\Gamma$ gives
\[
\alpha_i(\gamma_*v)
=\bigl(\rho_L(\gamma)\,d\varphi_i(v)\,\rho_{R,i}(\gamma)^{-1}\bigr)\bigl(\rho_{R,i}(\gamma)\varphi_i(x)^{-1}\rho_L(\gamma)^{-1}\bigr)
=\Ad(\rho_L(\gamma))\alpha_i(v),
\]
and likewise $G_j^R(\gamma x)=\Ad(\rho_L(\gamma))G_j^R(x)$. Both $\rho_{R,1}(\gamma)$ and $\rho_{R,2}(\gamma)$ cancel. Since $\Ad(\rho_L(\gamma))\in\SO_0(\sltwo)$ preserves $\langle\cdot,\cdot\rangle_{\sltwo}$, the $1$-forms $\omega_{12}$, $\omega_{21}$, and $\omega$ are $\Gamma$-invariant and descend to $L^\infty$ $1$-forms on $(S_g,d)$.

Work in local affine Klein charts $\chi_1\colon D\to\widetilde\Sigma_1$ ($D\subset B_{1/2}(0)$, graph $z_3=f_1(z_1,z_2)$, centered by $(g_{L,1},g_{R,1})\in\SL_2(\R)_L\times\SL_2(\R)_R$) and $\chi_2\colon E\to\widetilde\Sigma_2$ ($E\subset B_{1/2}(0)$, graph $y_3=f_2(y_1,y_2)$, centered by $(g_{L,2},g_{R,2})$), shrinking $D$ so that $\varphi_2(\varphi_1^{-1}(\chi_1(D)))\subset\chi_2(E)$. The transition map
\[
\psi:=\chi_2^{-1}\circ\varphi_2\circ\varphi_1^{-1}\circ\chi_1\colon D\longrightarrow E
\]
is an orientation-preserving intrinsic isometry. Writing $\chi_i(z)=g_{L,i}^{-1}X(z,f_i(z))g_{R,i}$, the uncentered right Maurer--Cartan vectors, Gauss maps, and vector densities satisfy $\alpha_i(\partial_a)=\Ad(g_{L,i}^{-1})\widehat\alpha_a$, $G_i^R=\Ad(g_{L,i}^{-1})\widehat G_i^R$, and $W_i^a=\Ad(g_{L,i}^{-1})\widehat W_i^a$, because $g_{R,i}$ cancels. Since $\Ad(g_{L,i}^{-1})\in\SO_0(\sltwo)$ is a constant linear isometry preserving $\langle\cdot,\cdot\rangle_{\sltwo}$, $\times_{2,1}$, $\Hy^2$, and $\det$, every identity of Proposition~\ref{prop:klein-id} commutes with $\Ad(g_{L,i}^{-1})$ and holds for these $\sltwo$-valued fields.

Since both Klein charts are uniformly bi-Lipschitz to $\tilde d$, the map $\psi$ is bi-Lipschitz with $\Lip(\psi),\Lip(\psi^{-1})\le L_\psi$. Define the coordinate vector density dual to $*_d\omega_{12}=X_{12}^1\,dz_2-X_{12}^2\,dz_1$ by
\begin{equation}\label{eq:X12-def}
X_{12}^a:=\sqrt{\det g_1}\sum_{b=1}^2(g_1^{-1})^{ab}(\omega_{12})_b=-\langle W_1^a(z,f_1(z),p(z)),G_2^R(z)\rangle_{\sltwo} \qquad (a=1,2).
\end{equation}
By Proposition~\ref{prop:klein-id}(3), $W_1^a\in\BV_{\mathrm{loc}}(D,\sltwo)\cap L^\infty$. Similarly, Vol'pert's chain rule~\cite[Theorem~3.96]{AFP00} implies $\widetilde G_2^R(y,f_2(y),q(y))\in\BV_{\mathrm{loc}}(E,\sltwo)\cap L^\infty$, and bi-Lipschitz invariance of $\BV$~\cite[Theorem~3.16]{AFP00} ensures that $G_2^R:=\widetilde G_2^R\circ\psi\in\BV_{\mathrm{loc}}(D,\sltwo)\cap L^\infty$. As $\BV_{\mathrm{loc}}\cap L^\infty$ is an algebra~\cite[Example~3.97]{AFP00}, we have $X_{12}^a\in\BV_{\mathrm{loc}}(D)\cap L^\infty$. Its distributional divergence $\mu_{12}:=\partial_1 X_{12}^1+\partial_2 X_{12}^2$ is therefore a finite signed Radon measure on every precompact $U\Subset D$, and symmetrically $\mu_{21}$ is defined on $E$ and pulled back to $D$ by $\psi^{-1}_*$.

\begin{lemma}\label{lem:mu-mass}
The measures $\mu_{12}$, $\mu_{21}$, and $\mu:=\mu_{12}+\mu_{21}=d(*_d\omega)$ are chart-independent finite signed Radon measures on $S_g$ vanishing on every $\Haus^1_d$-null set, and satisfy
\begin{equation}\label{eq:mu-zero}
\mu_{12}(S_g)=0, \qquad \mu_{21}(S_g)=0, \qquad \mu(S_g)=0.
\end{equation}
\end{lemma}

\begin{proof}
For any $\eta\in\Lip_c(D)$, mollifying $\eta$ gives $\int_D\eta\,d\mu_{12}=-\int_D\langle\nabla\eta,X_{12}\rangle_{\R^2}\,dz_1\,dz_2$. At $\Leb^2$-a.e.\ $z\in D$, we have $\langle\nabla\eta,X_{12}\rangle_{\R^2}\,dz_1\,dz_2=g_1(\nabla_{g_1}\eta,\omega_{12}^\sharp)\,dA_d$. On the overlap $U$ of two Klein charts $D,D'$, the transition map $\Phi\colon(D_U,g_1)\to(D'_U,g'_1)$ is an orientation-preserving bi-Lipschitz isometry. By Rademacher's theorem and the Lipschitz Area Formula~\cite[Theorem~2.71]{AFP00}, $\Phi^*g'_1=g_1$ and $\Jac_\Phi=\sqrt{\det g_1}/\sqrt{\det g'_1}$ almost everywhere, so $\int_U\eta\,d\mu_{12}$ agrees in $D$ and $D'$ for every $\eta\in\Lip_c(U)$. By density of $\Lip_c(U)$ in $C^0_c(U)$, $\mu_{12}$ and $\mu_{21}$ are chart-independent. Since $X_{12}^a\in\BV_{\mathrm{loc}}\cap L^\infty$, \cite[Lemma~3.76]{AFP00} implies $|\mu|(B)=0$ for every $\Haus^1_d$-null Borel set $B$.

Cover compact $(S_g,d)$ by finitely many Klein-chart open sets $\{U_k\}$, shrink to an open cover $\{V_k\}$ with $\overline V_k\subset U_k$, and form the $d$-Lipschitz partition of unity $\vartheta_k(x):=d(x,S_g\setminus V_k)/\sum_j d(x,S_g\setminus V_j)\in\Lip_c(U_k)$. Then $\sum_k\vartheta_k=1$, so
\begin{align*}
\mu_{12}(S_g)&=\sum_k\int_{U_k}\vartheta_k\,d\mu_{12}
=-\sum_k\int_{U_k}g_1(\nabla_{g_1}\vartheta_k,\omega_{12}^\sharp)\,dA_d \\
&=-\int_{S_g}g_1\Bigl(\nabla_{g_1}\Bigl(\sum_k\vartheta_k\Bigr),\omega_{12}^\sharp\Bigr)\,dA_d=0,
\end{align*}
and symmetrically $\mu_{21}(S_g)=0$. This proves~\eqref{eq:mu-zero}.
\end{proof}

\subsection{Positivity of the divergence measure}\label{sec:div-pos}
By the Lebesgue--Radon--Nikodym decomposition and Vol'pert's product rule, the measure $\mu=\mu_{12}+\mu_{21}$ decomposes into three mutually singular Radon measures $\mu=\mu^\ac+\mu^\jump+\mu^\Cantor$ on $S_g$.

\begin{lemma}\label{lem:mu-pos}
All three mutually singular parts of $\mu=\mu_{12}+\mu_{21}$ are non-negative Radon measures on $S_g$:
\begin{equation}\label{eq:mu-pos}
\mu^\ac\ge 0, \qquad \mu^\jump\ge 0, \qquad \mu^\Cantor\ge 0.
\end{equation}
Together with~\eqref{eq:mu-zero}, this implies $\mu^\ac=\mu^\jump=\mu^\Cantor=0$ on $S_g$. Moreover, vanishing of $\mu$ implies the following alignment properties, where $\delta:=d_{\Hy^2}(G_1^R,G_2^R)$ and $e_\axis:=(G_1^R\times_{2,1}G_2^R)/\sinh\delta$ when $\delta>0$:
\begin{enumerate}[label=(\arabic*)]
\item At $\Leb^2$-a.e.\ $x\in S_g$, in an oriented $d$-orthonormal principal frame $(e_1,e_2)$ of $A_2$ with eigenvalues $\kappa_{2,1},\kappa_{2,2}\ge 0$ and images $u_i:=\alpha_1(e_i)$, $v_i:=\alpha_2(e_i)$: if $\delta=0$ and $A_2\neq 0$, then $u_1=v_1$ and $u_2=v_2$; if $\delta>0$ and $A_2\neq 0$, then $\det A_2=0$ (say $\kappa_{2,1}>0$, $\kappa_{2,2}=0$), with $u_1=se_a$, $v_1=sf_a$, and $u_2=v_2=se_\axis$ for a common sign $s\in\{\pm 1\}$ in the boost frames $(e_a,e_\axis)$ and $(f_a,e_\axis)$ defined below. The symmetric statement holds for $A_1$.
\item At $\Haus^1_d$-a.e.\ $x\in J:=J_1\cup J_2$, we have $t_1(x)=t_2(x)$, where $t_i:=\alpha_i(T_J)$ is the single-valued unit tangent in $\sltwo$ along $J$.
\item Setting $\sigma:=\psi^{-1}_* H_2^c$ on $D$, we have $|D^c G_2^R|\le C_2\sigma$. At $\sigma$-a.e.\ $x_0\in D$ with $y_0:=\psi(x_0)$, along a doubling sequence $r_k\to 0^+$ with radial cutoffs $\zeta_k(x):=\zeta((x-x_0)/r_k)$, there exist oriented $g_1(x_0)$-orthonormal frames $(e'_{1,k},e'_{2,k})$ with duals $(e'_{1,k}{}^*,e'_{2,k}{}^*)$, images $u'_{i,k}=\alpha_1(e'_{i,k})$ and $v'_{i,k}=\alpha_2(Le'_{i,k})$, and eigenvalues $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$ with $\lambda_{1,k}+\lambda_{2,k}=\tr(A_k)>0$ such that
\begin{equation}\label{eq:cantor-blowup}
\begin{aligned}
\frac{\int_{B_{r_k}(x_0)}\zeta_k\,d(\partial_a^c G_2^R)}{\int_{B_{r_k}(x_0)}\zeta_k\,d\sigma}
&=\frac{1}{\sqrt{\det g_1(x_0)}}\biggl[(e'_{1,k}{}^*)_a\,\frac{\lambda_{1,k}}{\tr(A_k)}\,v'_{1,k} \\
&\qquad\qquad\qquad+(e'_{2,k}{}^*)_a\,\frac{\lambda_{2,k}}{\tr(A_k)}\,v'_{2,k}\biggr]+o(1)
\qquad(a=1,2).
\end{aligned}
\end{equation}
If $\delta(x_0)>0$, then $\lambda_{2,k}/\tr(A_k)\to 0$, $\lambda_{1,k}/\tr(A_k)\to 1$, and there exist signs $s_k\in\{\pm 1\}$ with $v'_{1,k}=s_kf_a+o(1)$ and $u'_{2,k}=s_ke_\axis+o(1)$. If $\delta(x_0)=0$, then the in-plane rotation angle $\theta_k$ between $(u'_{1,k},u'_{2,k})$ and $(v'_{1,k},v'_{2,k})$ satisfies $1-\cos\theta_k\to 0$, so $v'_{i,k}-u'_{i,k}\to 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part 1: Absolutely continuous part.} At $\Leb^2$-a.e.\ $x\in D$, $f_1$ at $x$ and $f_2$ at $y=\psi(x)$ are twice differentiable by Alexandrov's theorem, and $\psi$ is differentiable by Rademacher's theorem. By Calder\'on--Zygmund approximate differentiability~\cite[Theorem~3.83]{AFP00}, the absolutely continuous derivative of $\widetilde G_2^R\in\BV_{\mathrm{loc}}(E)$ coincides $\Leb^2$-a.e.\ with its approximate differential, so $\partial_v^\ac(\widetilde G_2^R\circ\psi)=(\partial_{D\psi(v)}^\ac\widetilde G_2^R)\circ\psi=\alpha_2((A_2-J)v)$ holds $\Leb^2$-a.e.\ on $D$. Combining Proposition~\ref{prop:klein-id}(3), Vol'pert's product rule, and~\eqref{eq:gauss-deriv}, in any positively oriented $d$-orthonormal frame $(e_1,e_2)$ at $x$ we obtain
\[
\frac{d\mu_{12}^\ac}{dA_d}=H_1\cosh\delta-\sum_{a=1}^2\langle\alpha_1(e_a),\partial_{e_a}G_2^R\rangle_{\sltwo}
=H_1\cosh\delta-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}+C_{12},
\]
where the $\AdS^3$ Lie-bracket term is
\[
C_{12}:=\sum_{a=1}^2\langle\alpha_1(e_a),\alpha_2(Je_a)\rangle_{\sltwo}=\langle u_1,v_2\rangle_{\sltwo}-\langle u_2,v_1\rangle_{\sltwo}.
\]
Symmetrically,
\[
\frac{d\mu_{21}^\ac}{dA_d}=H_2\cosh\delta-\tr_d\langle\alpha_2,\alpha_1\circ A_1\rangle_{\sltwo}+C_{21},
\qquad
C_{21}:=\langle v_1,u_2\rangle_{\sltwo}-\langle v_2,u_1\rangle_{\sltwo}=-C_{12}.
\]
Thus $C_{12}+C_{21}=0$. Adding $\mu_{12}^\ac+\mu_{21}^\ac$ and pairing $H_2\cosh\delta$ with $-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}$, work in a positively oriented $d$-orthonormal principal frame $(e_1,e_2)$ of $A_2$ with $A_2e_i=\kappa_{2,i}e_i$, $\kappa_{2,i}\ge 0$, and $H_2=\kappa_{2,1}+\kappa_{2,2}$.

If $\delta=0$, then $G_1^R=G_2^R=:n$, so $(u_1,u_2)$ and $(v_1,v_2)$ are positively oriented orthonormal bases of the Euclidean plane $n^\perp$ differing by an angle $\alpha-\beta$. Hence $\langle u_i,v_i\rangle_{\sltwo}=\cos(\alpha-\beta)$ and
\[
H_2-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}=(\kappa_{2,1}+\kappa_{2,2})\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0.
\]
If $\delta>0$, define positively oriented orthonormal boost frames $(e_a,e_b)$ of $(G_1^R)^\perp$ and $(f_a,f_b)$ of $(G_2^R)^\perp$ by $e_b=f_b=e_\axis:=(G_1^R\times_{2,1}G_2^R)/\sinh\delta$, $e_a:=(G_2^R-\cosh\delta\,G_1^R)/\sinh\delta$, and $f_a:=\sinh\delta\,G_1^R+\cosh\delta\,e_a\in\Span(G_1^R,G_2^R)$. They satisfy $\langle e_a,f_a\rangle_{\sltwo}=\cosh\delta$, $\langle e_a,f_b\rangle_{\sltwo}=\langle e_b,f_a\rangle_{\sltwo}=0$, and $\langle e_b,f_b\rangle_{\sltwo}=1$. Writing $u_1=\cos\alpha\,e_a+\sin\alpha\,e_b$, $u_2=-\sin\alpha\,e_a+\cos\alpha\,e_b$, $v_1=\cos\beta\,f_a+\sin\beta\,f_b$, and $v_2=-\sin\beta\,f_a+\cos\beta\,f_b$ gives $\langle u_1,v_1\rangle_{\sltwo}=\cosh\delta\cos\alpha\cos\beta+\sin\alpha\sin\beta$ and $\langle u_2,v_2\rangle_{\sltwo}=\cosh\delta\sin\alpha\sin\beta+\cos\alpha\cos\beta$. Consequently,
\begin{equation}\label{eq:mu-ac}
\begin{aligned}
H_2\cosh\delta-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}
&=(\cosh\delta-1)\bigl[\kappa_{2,1}(1-\cos\alpha\cos\beta)+\kappa_{2,2}(1-\sin\alpha\sin\beta)\bigr] \\
&\quad+(\kappa_{2,1}+\kappa_{2,2})\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0.
\end{aligned}
\end{equation}
In these frames we also have $C_{12}=-C_{21}=(\cosh\delta+1)\sin(\alpha-\beta)$. Adding the symmetric non-negative term for $A_1$ proves $\mu^\ac\ge 0$. When $\mu^\ac=0$ and $A_2\neq 0$: if $\delta=0$, then $\cos(\alpha-\beta)=1$, so $u_i=v_i$; if $\delta>0$, then $\cos(\alpha-\beta)=1$ ($\alpha\equiv\beta\pmod{2\pi}$) and $\kappa_{2,1}\sin^2\alpha+\kappa_{2,2}\cos^2\alpha=0$, so one eigenvalue vanishes (say $\kappa_{2,2}=0$ and $\kappa_{2,1}>0$), $\sin\alpha=0$, and hence $u_1=se_a$, $v_1=sf_a$, and $u_2=v_2=se_\axis$ for a common sign $s=\cos\alpha\in\{\pm 1\}$. This proves (1).

\emph{Part 2: Jump part.} Set $J:=J_1\cup J_2$, where $J_2:=\psi^{-1}(J_{\nabla f_2})$ is countably $1$-rectifiable because $\psi$ is bi-Lipschitz. By Federer--Vol'pert~\cite[Theorem~3.77]{AFP00}, $\Haus^1(S_{\nabla f_i}\setminus J_{\nabla f_i})=0$ for $i=1,2$. For a convex Lipschitz function $f_i$, every approximate continuity point of $\nabla f_i$ is a differentiability point of $f_i$, since the blow-up $(f_i(x+rw)-f_i(x))/r$ has gradients converging in $L^1$ to a constant. Hence $f_1$ is differentiable at $\Haus^1$-a.e.\ point of $J_2\setminus J_1$ (with $\theta_1=0$), where the argument of Proposition~\ref{prop:klein-id}(3) likewise gives $d\Haus^1_d=\lambda_J\,d\Haus^1_E$, and symmetrically $f_2$ is differentiable at $\Haus^1$-a.e.\ point of $\psi(J_1\setminus J_2)$ (with $\theta_2=0$). As in the proof of Proposition~\ref{prop:klein-id}(3), rotate coordinates in $D$ at $\Haus^1_d$-a.e.\ $x_0\in J$ so that $\nu_J=(1,0)$ and $T_E=(0,1)$. By~\eqref{eq:W-jump-frame} and~\eqref{eq:jump-boost}, valid also for $\theta_1=0$, we have
\[
W_1^1(x_0^\pm)=\lambda_J\Bigl(\pm\sinh\frac{\theta_1}{2}\,\bar n_1^R+\cosh\frac{\theta_1}{2}\,\bar u_\perp\Bigr),
\qquad
n_1^\pm=\cosh\frac{\theta_1}{2}\,\bar n_1^R\pm\sinh\frac{\theta_1}{2}\,\bar u_\perp,
\]
with $\theta_1\ge 0$ and $\det(\bar n_1^R,\bar u_\perp,t_1)=+1$. Since $\psi$ is an orientation-preserving intrinsic isometry carrying the $+$ side of $J$ to the $+$ side of $\psi(J)$, the same formulas hold on $\widetilde\Sigma_2$ with $(\bar n_2^R,\bar v_\perp,t_2,\theta_2)$, where $\theta_2\ge 0$, $\theta_1+\theta_2>0$ on $J$, and $\det(\bar n_2^R,\bar v_\perp,t_2)=+1$. By the $\BV$ jump formula and $d\Haus^1_d=\lambda_J\,d\Haus^1_E$,
\[
\frac{d\mu_{12}^j}{d\Haus^1_d\llcorner J}
=\lambda_J^{-1}\bigl(X_{12}^1(x_0^+)-X_{12}^1(x_0^-)\bigr)
=2\sinh\frac{\theta_1}{2}\cosh\frac{\theta_2}{2}\cosh\bar\delta
-2\cosh\frac{\theta_1}{2}\sinh\frac{\theta_2}{2}\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo},
\]
where $\bar\delta:=d_{\Hy^2}(\bar n_1^R,\bar n_2^R)$ and the cross-terms involving $\langle\bar n_1^R,\bar v_\perp\rangle_{\sltwo}$ and $\langle\bar u_\perp,\bar n_2^R\rangle_{\sltwo}$ cancel. Adding the symmetric formula for $\mu_{21}^j$ gives
\begin{equation}\label{eq:mu-jump}
\frac{d\mu^j}{d\Haus^1_d\llcorner J}
=2\sinh\Bigl(\frac{\theta_1+\theta_2}{2}\Bigr)\bigl(\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}\bigr)\ge 0.
\end{equation}
Expressing $\bar u_\perp,\bar v_\perp$ in the boost frames $(e_a,e_b)$ and $(f_a,f_b)$ for $\bar n_1^R,\bar n_2^R$ shows that $\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}=(\cosh\bar\delta-1)(1-\cos\alpha\cos\beta)+(1-\cos(\alpha-\beta))\ge 0$. Since $\theta_1+\theta_2>0$ on $J$, vanishing of~\eqref{eq:mu-jump} implies $\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}=\cosh\bar\delta$. If $\bar\delta>0$, then $\cos\alpha\cos\beta=1$ and $\cos(\alpha-\beta)=1$, so $\bar u_\perp=se_a$ and $\bar v_\perp=sf_a$ for a common sign $s\in\{\pm 1\}$; hence $t_1=\bar n_1^R\times_{2,1}\bar u_\perp=se_b=\bar n_2^R\times_{2,1}\bar v_\perp=t_2$. If $\bar\delta=0$, then $\bar n_1^R=\bar n_2^R=:\bar n$ and $\langle\bar u_\perp,\bar v_\perp\rangle_{\sltwo}=1$ in $\bar n^\perp$ implies $\bar u_\perp=\bar v_\perp$, so again $t_1=t_2$. This proves $\mu^\jump\ge 0$ and (2).

\emph{Part 3: Cantor part.} By Proposition~\ref{prop:klein-id}(3) and Vol'pert's product rule, on $D$ we have $\mu^c=\mu_{12}^c+\mu_{21}^c=\nu_{12}^c+\psi^{-1}_*\nu_{21}^c$, where
\[
\nu_{12}^c:=(\cosh\delta)\,\psi^{-1}_* H_2^c-\sum_{a=1}^2\langle W_1^a,\partial_a^c G_2^R\rangle_{\sltwo}
\]
and $\nu_{21}^c$ is the symmetric measure on $E$. By symmetry, it suffices to prove $\nu_{12}^c\ge 0$ together with~\eqref{eq:cantor-blowup} and the equality characterization.

\emph{Step 3.1: Absolute continuity bound and good points.} Since $y\mapsto(y_1,y_2,f_2(y))$ is Lipschitz on $E$, its Cantor derivative vanishes. From Vol'pert's chain rule and~\eqref{eq:G2-deriv} applied to $\widetilde G_2^R(y,f_2(y),q(y))$, we obtain
\begin{equation}\label{eq:G2-cantor}
\partial_{y_b}^c\widetilde G_2^R=\lambda_2(y,f_2,q)\sum_{c,d=1}^2(g_2^{-1})^{cd}\alpha_2(\partial_{y_c})\,(\partial_{y_b}^c q_d) \qquad (b=1,2),
\end{equation}
as the explicit spatial derivative $-\widetilde G_2^R\times_{2,1}\alpha_2(\partial_{y_b})$ lies in $L^\infty\cdot\Leb^2$ and carries zero Cantor mass. Since $H_2^c=\sqrt{\det g_2}\,\lambda_2\tr(g_2^{-1}D^c q)$ with $D^c q\ge 0$ and the coefficients $g_2^{-1}$, $\sqrt{\det g_2}$, $\lambda_2$ are uniformly bounded above and away from $0$ on $E$, there exists $C_0>0$ such that $|D^c\widetilde G_2^R|\le C_0 H_2^c$. Set $\sigma:=\psi^{-1}_* H_2^c$ on $D$. Choose an $\Leb^2$-null Borel set $B_c\subset D\setminus S_{G_2^R}$ carrying $|D^c G_2^R|$. The bi-Lipschitz map $\psi$ preserves $\Leb^2$-null sets and approximate discontinuity sets, so $\psi(B\cap B_c)\subset E\setminus S_{\widetilde G_2^R}$ is $\Leb^2$-null and $|D\widetilde G_2^R|(\psi(B\cap B_c))=|D^c\widetilde G_2^R|(\psi(B\cap B_c))$. By the bi-Lipschitz change of variables for $\BV$ functions, where $\|D\psi\|_\op|\det D\psi^{-1}|=\|(D\psi)^{-1}\|_\op\le L_\psi$, for every Borel set $B\subset D$ we obtain
\begin{equation}\label{eq:DcG2-bound}
|D^c G_2^R|(B)=|DG_2^R|(B\cap B_c)\le L_\psi|D\widetilde G_2^R|(\psi(B\cap B_c))\le L_\psi C_0\,\sigma(B)=:C_2\,\sigma(B).
\end{equation}

By Zaj\'i\v{c}ek's theorem~\cite{Zaj79}, the non-differentiability sets $N_1\subset D$ of $f_1$ and $N_2\subset E$ of $f_2$ are $\Haus^1$-$\sigma$-finite, so $N_1\cup\psi^{-1}(N_2)$ is $\Haus^1$-$\sigma$-finite and hence $\sigma(N_1\cup\psi^{-1}(N_2))=0$ by~\cite[Proposition~3.92(c)]{AFP00}. By the Besicovitch differentiation and Lebesgue-point theorems~\cite[Theorem~2.22 and Corollary~2.23]{AFP00} and~\cite[Theorem~25.5]{Roc70}, at $\sigma$-a.e.\ $x_0\in D$ (writing $y_0:=\psi(x_0)$, $p_0:=p(x_0)$, $q_0:=q(y_0)$) the following four properties hold:
\begin{itemize}
\item[(a)] $f_1$ is differentiable at $x_0$ and $f_2$ is differentiable at $y_0$, so $p,\alpha_1,W_1^a,G_1^R$ are continuous at $x_0$ and $q,\alpha_2,\widetilde G_2^R,\lambda_2,g_2$ are continuous at $y_0$;
\item[(b)] $x_0$ is a $\sigma$-Lebesgue point of $d\nu_{12}^c/d\sigma\in L^1_{\mathrm{loc}}(\sigma)$ and of $d(D^c G_2^R)/d\sigma\in L^1_{\mathrm{loc}}(\sigma;\sltwo^2)$;
\item[(c)] $\lim_{r\to 0}|D^\ac G_2^R+D^j G_2^R|(B_r(x_0))/\sigma(B_r(x_0))=0$;
\item[(d)] $\lim_{r\to 0}\sigma(B_r(x_0))/r^2=+\infty$, because $\sigma\perp\Leb^2$.
\end{itemize}
From (d), there exists a doubling sequence $r_k\to 0^+$ with $\sigma(B_{4r_k}(x_0))\le C_d\sigma(B_{r_k/2}(x_0))$ for $C_d=65$: otherwise $\sigma(B_{8s}(x_0))>65\sigma(B_s(x_0))$ for all $s\in(0,s_0]$, for some $s_0>0$ with $B_{8s_0}(x_0)\subset D$, would imply $\sigma(B_{8^{-k}s_0}(x_0))/(8^{-k}s_0)^2<(64/65)^k\sigma(B_{s_0}(x_0))/s_0^2\to 0$, contradicting (d). Along any doubling sequence $r_k\to 0^+$, property (c) implies $|D^\ac G_2^R+D^j G_2^R|(B_{4r_k}(x_0))/\sigma(B_{r_k/2}(x_0))\to 0$.

\emph{Step 3.2: Blow-up to a linear isometry.} At the differentiability point $x_0$ of convex $f_1$, \cite[Theorem~25.5]{Roc70} and upper semicontinuity of $\partial f_1$ imply $g_1(z,f_1(z),p)=(1+o(1))g_1(x_0)$ uniformly for $z\in B_R(x_0)$ and $p\in\partial f_1(z)$. Uniform ellipticity $g_1\ge c_0^2 I$ keeps near-minimizing curves between points of $B_{4r}(x_0)$ inside $B_R(x_0)$ for small $r$, and along any Lipschitz curve $\gamma$ in $B_R(x_0)$ convexity gives $(f_1\circ\gamma)'(t)=p\cdot\gamma'(t)$ for every $p\in\partial f_1(\gamma(t))$ almost everywhere. Consequently $\tilde d_1(x_0+rv,x_0+rv')/r\to\|v'-v\|_{g_1(x_0)}$ uniformly on $\overline B_4(0)^2$, and symmetrically $\tilde d_2(y_0+rw,y_0+rw')/r\to\|w'-w\|_{g_2(y_0)}$ uniformly on $\overline B_{4L_\psi}(0)^2$. Along the doubling sequence $r_k\to 0^+$, the uniformly $L_\psi$-bi-Lipschitz maps $\psi_k(v):=(\psi(x_0+r_kv)-y_0)/r_k$ ($\psi_k(0)=0$) subconverge uniformly on $\overline B_4(0)$ to a map $L$ satisfying $L(0)=0$ and $\|L(v')-L(v)\|_{g_2(y_0)}=\|v'-v\|_{g_1(x_0)}$. Polarization implies that $L$ is linear with $L^T g_2(y_0)L=g_1(x_0)$, and Brouwer degree invariance gives $\det(L)>0$. Taking determinants yields
\begin{equation}\label{eq:detL}
\det(L)=\frac{\sqrt{\det g_1(x_0)}}{\sqrt{\det g_2(y_0)}}>0.
\end{equation}

\emph{Step 3.3: Mollification estimate.} Fix a smooth radial cutoff $\zeta\in C^\infty_c(B_1(0))$ with $0\le\zeta\le 1$ and $\zeta=1$ on $B_{1/2}(0)$, and set $\zeta_k(x):=\zeta((x-x_0)/r_k)$. Define $h_k(v):=\widetilde G_2^R(y_0+r_kLv)$ and $\Phi_k(v):=L^{-1}(\psi_k(v))$ on $B_2(0)$, so $h_k(\Phi_k(v))=G_2^R(x_0+r_kv)$, $\delta_k:=\sup_{B_2(0)}\|\Phi_k(v)-v\|\to 0$, and $\Phi_k,\Phi_k^{-1}$ are uniformly $L_\Phi$-Lipschitz.

If $\delta_k=0$, then $\Phi_k=\id$ and $G_2^R(x_0+r_kv)=h_k(v)$ on $B_1(0)$. For $\delta_k\in(0,1/8)$, take a standard mollifier $\eta\in C^\infty_c(B_1(0))$ ($\eta\ge 0$, $\int\eta=1$), $\eta_{\delta_k}(z):=\delta_k^{-2}\eta(z/\delta_k)$, and $h_{k,\delta_k}:=h_k*\eta_{\delta_k}$. By strict smooth approximation in $\BV$~\cite[Theorem~3.9]{AFP00}, $\int_{B_1}|h_{k,\delta_k}-h_k|\,dv\le\delta_k|Dh_k|(\overline{B_{1+\delta_k}})$. Changing variables $w=\Phi_k(v)$ (where $|\det D(\Phi_k^{-1})|\le L_\Phi^2$ and $\Phi_k(B_1)\subset B_{1+\delta_k}$) implies $\int_{B_1}|h_{k,\delta_k}\circ\Phi_k-h_k\circ\Phi_k|\,dv\le L_\Phi^2\delta_k|Dh_k|(\overline{B_{1+2\delta_k}})$. For every $z'\in B_{\delta_k}(v)$, we have $|\nabla h_{k,\delta_k}(z')|\le(\|\eta\|_\infty/\delta_k^2)|Dh_k|(B_{2\delta_k}(v))$, so by Tonelli's theorem,
\begin{align*}
\int_{B_1}\bigl|h_{k,\delta_k}(\Phi_k(v))-h_{k,\delta_k}(v)\bigr|\,dv
&\le\frac{\|\eta\|_\infty}{\delta_k}\int_{B_{1+2\delta_k}}\Leb^2(B_{2\delta_k}(z))\,d|Dh_k|(z) \\
&=4\pi\|\eta\|_\infty\delta_k|Dh_k|(B_{1+2\delta_k}).
\end{align*}
Since $\overline{B_{1+\delta_k}}\subset\overline{B_{1+2\delta_k}}\subset B_{3/2}(0)$ for $\delta_k<1/8$, combining these three bounds yields
\begin{equation}\label{eq:moll-est}
\int_{B_1}\bigl|G_2^R(x_0+r_kv)-h_k(v)\bigr|\,dv\le\bigl(1+L_\Phi^2+4\pi\|\eta\|_\infty\bigr)\delta_k|Dh_k|(B_{3/2}(0)).
\end{equation}
Since $\Phi_k$ is a homeomorphism onto its image with $\Phi_k(0)=0$ and $|\Phi_k(v)|\ge 2-\delta_k>3/2$ on $\partial B_2(0)$, invariance of domain implies $B_{3/2}(0)\subset\Phi_k(B_2(0))$, so $\Phi_k^{-1}(B_{3/2}(0))\subset B_2(0)$. Applying the same bi-Lipschitz change of variables to $h_k(v)=G_2^R(x_0+r_k\Phi_k^{-1}(v))$, we obtain $|Dh_k|(B_{3/2}(0))\le L_\Phi r_k^{-1}|DG_2^R|(B_{2r_k}(x_0))$. Define
\begin{align*}
V_{k,a}&:=\int_{B_{r_k}(x_0)}\zeta_k\,d(\partial_a G_2^R)=-r_k\int_{B_1}(\partial_a\zeta)(v)\,G_2^R(x_0+r_kv)\,dv, \\
W_{k,a}&:=-r_k\int_{B_1}(\partial_a\zeta)(v)\,h_k(v)\,dv.
\end{align*}
Using~\eqref{eq:DcG2-bound}, \eqref{eq:moll-est}, property (c), and doubling $\sigma(B_{2r_k}(x_0))\le C_d\sigma(B_{r_k/2}(x_0))\le C_d\int\zeta_k\,d\sigma$, we deduce
\begin{equation}\label{eq:VW-diff}
\frac{|V_{k,a}-W_{k,a}|}{\int_{B_{r_k}(x_0)}\zeta_k\,d\sigma}=O(\delta_k)\longrightarrow 0 \qquad (a=1,2).
\end{equation}

\emph{Step 3.4: Pullback and cancellation.} Change variables $y=y_0+r_kLv$, setting $\tilde\zeta_k(y):=\zeta(r_k^{-1}L^{-1}(y-y_0))$ and $E_k:=y_0+r_kL(B_1(0))$. Since $B_1(0)\subset B_{3/2}(0)\subset\Phi_k(B_2(0))$ for $\delta_k<1/8$, applying $y_0+r_kL(\cdot)$ yields $E_k\subset\psi(B_{2r_k}(x_0))$, and
\[
W_{k,a}=(\det L)^{-1}\sum_{b=1}^2 L_{ba}\int_{E_k}\tilde\zeta_k(y)\,d(\partial_{y_b}\widetilde G_2^R)(y).
\]
Choose a Borel set $A_0\subset E$ with $H_2^c(A_0)=0$ carrying $|D^\ac\widetilde G_2^R+D^j\widetilde G_2^R|$. Then $\sigma(\psi^{-1}(A_0))=0$, so $|D^c G_2^R|(\psi^{-1}(A_0))=0$ by~\eqref{eq:DcG2-bound}. By the same bi-Lipschitz change of variables applied to $\widetilde G_2^R=G_2^R\circ\psi^{-1}$ on $E_k\subset\psi(B_{2r_k}(x_0))$,
\begin{align*}
|D^\ac\widetilde G_2^R+D^j\widetilde G_2^R|(E_k)
&\le L_\psi|DG_2^R|(\psi^{-1}(E_k\cap A_0)) \\
&\le L_\psi|D^\ac G_2^R+D^j G_2^R|(B_{2r_k}(x_0))
=o\Bigl(\int\zeta_k\,d\sigma\Bigr).
\end{align*}
Fix an oriented $g_1(x_0)$-orthonormal basis $(e_1,e_2)$ of $\R^2$ with dual $(e_i^*)_a:=(g_1(x_0))_{ac}(e_i)^c$. Then $\tilde e_i:=Le_i$ is an oriented $g_2(y_0)$-orthonormal basis with $L_{ba}=\sum_{i=1}^2(\tilde e_i)^b(e_i^*)_a$, and $u_i:=\alpha_1(e_i)(x_0)\in(G_1^R(x_0))^\perp$ and $v_i:=\alpha_2(\tilde e_i)(y_0)\in(G_2^R(y_0))^\perp$ are oriented orthonormal frames in $\sltwo$. On $D^c\widetilde G_2^R$ we substitute~\eqref{eq:G2-cantor} and, using property (a), freeze $(y,f_2,q)$ at $(y_0,f_2(y_0),q_0)$; applying $\sum_c(g_2(y_0)^{-1})^{cd}\alpha_2(\partial_{y_c})(y_0)=\sum_{j=1}^2(\tilde e_j)^dv_j$ and $(\det L)^{-1}=\sqrt{\det g_2(y_0)}/\sqrt{\det g_1(x_0)}$ from~\eqref{eq:detL}, we get
\begin{equation}\label{eq:Wk-exp}
W_{k,a}=\frac{\sqrt{\det g_2(y_0)}\,\lambda_2(y_0)}{\sqrt{\det g_1(x_0)}}\sum_{i,j=1}^2(e_i^*)_a(A_k)_{ij}v_j+o\Bigl(\int\zeta_k\,d\sigma\Bigr),
\end{equation}
where $A_k\ge 0$ is the symmetric positive-semidefinite $2\times 2$ matrix with entries $(A_k)_{ij}:=\sum_{b,d}(\tilde e_i)^b(\tilde e_j)^d\int_{E_k}\tilde\zeta_k\,d(\partial_{y_b}^c q_d)$. Its trace satisfies
\[
\tr(A_k)=\sum_{b,d=1}^2(g_2(y_0)^{-1})^{bd}\int_{E_k}\tilde\zeta_k\,d(\partial_{y_b}^c q_d)
=\frac{1+o(1)}{\sqrt{\det g_2(y_0)}\,\lambda_2(y_0)}\int_{E_k}\tilde\zeta_k\,dH_2^c.
\]
Since $|\zeta_k(\psi^{-1}(y))-\tilde\zeta_k(y)|=|\zeta(v)-\zeta(\Phi_k(v))|\le\|\nabla\zeta\|_\infty\delta_k$ on $\psi(B_{2r_k}(x_0))$, we have $\int_{E_k}\tilde\zeta_k\,dH_2^c=(1+O(\delta_k))\int_{B_{r_k}(x_0)}\zeta_k\,d\sigma$. Upon dividing~\eqref{eq:Wk-exp} by $\int_{B_{r_k}(x_0)}\zeta_k\,d\sigma$, the factor $\sqrt{\det g_2(y_0)}\,\lambda_2(y_0)$ cancels. Diagonalizing $A_k\ge 0$ by a common rotation of $(e_1,e_2)$ and $(\tilde e_1,\tilde e_2)$ into $(e'_{1,k},e'_{2,k})$ and $(\tilde e'_{1,k},\tilde e'_{2,k})$ with images $(u'_{1,k},u'_{2,k})$ and $(v'_{1,k},v'_{2,k})$ and eigenvalues $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$ ($\lambda_{1,k}+\lambda_{2,k}=\tr(A_k)$), and combining~\eqref{eq:VW-diff} with property (c) yields~\eqref{eq:cantor-blowup}.

We contract~\eqref{eq:cantor-blowup} with $-W_1^a(x_0)=-\sqrt{\det g_1(x_0)}\sum_{r=1}^2(e'_{r,k})^au'_{r,k}$ (canceling $\sqrt{\det g_1(x_0)}$ since $\sum_a(e'_{r,k})^a(e'_{i,k}{}^*)_a=\delta_{ri}$) and we freeze $W_1^a$ and $\cosh\delta$ at $x_0$ inside $\int\zeta_k\,d\nu_{12}^c$. If $\delta(x_0)=0$, then $\langle u'_{i,k},v'_{i,k}\rangle_{\sltwo}=\cos\theta_k$ and
\begin{equation}\label{eq:nu12-d0}
\frac{\int\zeta_k\,d\nu_{12}^c}{\int\zeta_k\,d\sigma}=(1-\cos\theta_k)+o(1)\ge o(1).
\end{equation}
If $\delta(x_0)>0$, expressing $(u'_{1,k},u'_{2,k})$ and $(v'_{1,k},v'_{2,k})$ in the boost frames $(e_a,e_b)$ and $(f_a,f_b)$ of Part 1 gives
\begin{equation}\label{eq:nu12-dpos}
\begin{aligned}
\frac{\int\zeta_k\,d\nu_{12}^c}{\int\zeta_k\,d\sigma}
&=\frac{1}{\tr(A_k)}\Bigl[(\cosh\delta(x_0)-1)\bigl(\lambda_{1,k}(1-\cos\alpha_k\cos\beta_k)+\lambda_{2,k}(1-\sin\alpha_k\sin\beta_k)\bigr) \\
&\qquad\qquad +(\lambda_{1,k}+\lambda_{2,k})\bigl(1-\cos(\alpha_k-\beta_k)\bigr)\Bigr]+o(1)\ge o(1).
\end{aligned}
\end{equation}
Since $x_0$ is a $\sigma$-Lebesgue point of $g_\nu:=d\nu_{12}^c/d\sigma$ and $\sigma(B_{r_k}(x_0))\le C_d\sigma(B_{r_k/2}(x_0))$, we have
\[
\frac{\bigl|\int\zeta_k(g_\nu-g_\nu(x_0))\,d\sigma\bigr|}{\int\zeta_k\,d\sigma}
\le\frac{C_d}{\sigma(B_{r_k}(x_0))}\int_{B_{r_k}(x_0)}|g_\nu-g_\nu(x_0)|\,d\sigma\longrightarrow 0.
\]
Hence $(d\nu_{12}^c/d\sigma)(x_0)=\lim_{k\to\infty}(\int\zeta_k\,d\nu_{12}^c)/(\int\zeta_k\,d\sigma)\ge 0$ for $\sigma$-a.e.\ $x_0$, so $\nu_{12}^c\ge 0$ and $\mu^\Cantor\ge 0$.

\emph{Step 3.5: Equality characterization.} Suppose $\nu_{12}^c=0$. If $\delta(x_0)=0$, then~\eqref{eq:nu12-d0} implies $1-\cos\theta_k\to 0$, so $v'_{i,k}-u'_{i,k}\to 0$. If $\delta(x_0)>0$, then~\eqref{eq:nu12-dpos} implies $\cos(\alpha_k-\beta_k)\to 1$ and $(\lambda_{1,k}/\tr(A_k))\sin^2\alpha_k+(\lambda_{2,k}/\tr(A_k))\cos^2\alpha_k\to 0$. Since $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$ implies $\lambda_{1,k}/\tr(A_k)\ge 1/2$, the first term implies $\sin^2\alpha_k\to 0$ and hence $\cos^2\alpha_k\to 1$; the second term then gives $\lambda_{2,k}/\tr(A_k)\to 0$ and $\lambda_{1,k}/\tr(A_k)\to 1$. Choosing $s_k\in\{\pm 1\}$ to be the sign of $\cos\alpha_k$ yields $v'_{1,k}=s_kf_a+o(1)$ and $u'_{2,k}=s_ke_\axis+o(1)$, completing the proof.
\end{proof}
\space
\section{The exterior derivative and rigidity}\label{sec:ext}

We keep the hypotheses of Section~\ref{sec:div}: $\Sigma_1\subset\Omega(\rho_L,\rho_{R,1})$ and $\Sigma_2\subset\Omega(\rho_L,\rho_{R,2})$ are future-convex spacelike Cauchy surfaces sharing the left holonomy $\rho_L\in\Teich(S_g)$ and the marked $\CAT(-1)$ metric $(S_g,d)$. By Lemmas~\ref{lem:mu-mass} and~\ref{lem:mu-pos}, we already have $\mu=\mu^\ac=\mu^\jump=\mu^\Cantor=0$ on $S_g$.

\subsection{Vanishing total mass of \texorpdfstring{$\nu_1$}{nu\_1}}\label{sec:ext-mass}
In a local affine Klein chart $D\subset B_{1/2}(0)$ for $\widetilde\Sigma_1$, the coordinate components of $\omega_{12}$ are
\[
(\omega_{12})_b(z):=-\langle\alpha_1(\partial_b)(z),G_2^R(z)\rangle_{\sltwo}\in\BV_{\mathrm{loc}}(D)\cap L^\infty(D)
\qquad(b=1,2).
\]
Define the distributional $2$-form, viewed as a finite signed Radon measure on every precompact $U\Subset D$, by
\begin{equation}\label{eq:nu1-def}
\begin{aligned}
\nu_1&:=-d\omega_{12}=\bigl(\partial_2(\omega_{12})_1-\partial_1(\omega_{12})_2\bigr)\,dz_1\wedge dz_2 \\
&=\Bigl(\partial_1\langle\alpha_1(\partial_2),G_2^R\rangle_{\sltwo}-\partial_2\langle\alpha_1(\partial_1),G_2^R\rangle_{\sltwo}\Bigr)\,dz_1\wedge dz_2.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:nu-mass}
The signed Radon measure $\nu_1=-d\omega_{12}$ is chart-independent on $S_g$, vanishes on every $\Haus^1_d$-null set, and satisfies
\begin{equation}\label{eq:nu1-zero}
\nu_1(S_g)=0.
\end{equation}
\end{lemma}

\begin{proof}
For any $\eta\in\Lip_c(D)$, mollifying $\eta$ and integrating by parts gives
\[
\int_D\eta\,d\nu_1=\int_D\bigl((\partial_1\eta)(\omega_{12})_2-(\partial_2\eta)(\omega_{12})_1\bigr)\,dz_1\,dz_2=\int_D d\eta\wedge\omega_{12}.
\]
On the overlap $U$ of two Klein charts $D,D'$, the transition map $\Phi\colon D_U\to D'_U$ is an orientation-preserving bi-Lipschitz homeomorphism. As in Lemma~\ref{lem:mu-mass}, by Rademacher's theorem and the area formula (with $\det D\Phi>0$ almost everywhere), we have $\Phi^*(d\eta'\wedge\omega'_{12})=d(\eta'\circ\Phi)\wedge\Phi^*\omega'_{12}=d\eta\wedge\omega_{12}$ almost everywhere, so $\int_U\eta\,d\nu_1$ agrees in $D$ and $D'$ for every $\eta\in\Lip_c(U)$. Density of $\Lip_c(U)$ in $C^0_c(U)$ implies that $\nu_1$ is chart-independent. Since $(\omega_{12})_b\in\BV_{\mathrm{loc}}\cap L^\infty$, we likewise have $|\nu_1|(B)=0$ for every $\Haus^1_d$-null set $B$. Summing over the $d$-Lipschitz partition of unity $\{\vartheta_k\}$ from Lemma~\ref{lem:mu-mass}, we obtain
\[
\nu_1(S_g)=\sum_k\int_{U_k}d\vartheta_k\wedge\omega_{12}=\int_{S_g}d\Bigl(\sum_k\vartheta_k\Bigr)\wedge\omega_{12}=0. \qedhere
\]
\end{proof}

\subsection{Decomposition of \texorpdfstring{$\nu_1$}{nu\_1} under \texorpdfstring{$\mu=0$}{mu=0}}\label{sec:ext-decomp}

\begin{proposition}\label{prop:nu-decomp}
Assuming $\mu=d(*_d\omega)=0$ on $S_g$, the Lebesgue--Radon--Nikodym decomposition $\nu_1=\nu_1^\ac+\nu_1^\jump+\nu_1^\Cantor$ satisfies:
\begin{enumerate}[label=(\arabic*)]
\item $\nu_1^\jump=0$ on $S_g$;
\item $\nu_1^\Cantor=0$ on $S_g$;
\item $\nu_1^\ac$ is a non-negative measure with density
\begin{equation}\label{eq:nu1-ac}
\frac{d\nu_1^\ac}{dA_d}=(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Proof of (1).} Since $(\omega_{12})_b\in\BV_{\mathrm{loc}}(D)\cap L^\infty$ and $\Haus^1(S_{\nabla f_i}\setminus J_{\nabla f_i})=0$ by the Federer--Vol'pert theorem, the jump set of $(\omega_{12})_b$ is contained in $J=J_1\cup J_2$ up to an $\Haus^1$-null set. As in the proof of Proposition~\ref{prop:klein-id}(3), rotate coordinates in $D$ at $\Haus^1_d$-a.e.\ $x_0\in J$ so that $\nu_J=(1,0)$, $T_E=(0,1)$, and $d\Haus^1_d=\lambda_J\,d\Haus^1_E$. By Proposition~\ref{prop:klein-id}(4b), $(\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1))^j=0$, so $\alpha_1(\partial_2)^+=\alpha_1(\partial_2)^-=\lambda_J t_1$ holds $\Haus^1$-a.e.\ across all of $J$ (on $J_1\setminus J_2$, $J_2\setminus J_1$, and $J_1\cap J_2$). Applying the $\BV$ jump formula to $\nu_1=(\partial_2(\omega_{12})_1-\partial_1(\omega_{12})_2)\,dz_1\,dz_2$, where $(\nu_J)_1=1$ and $(\nu_J)_2=0$, we obtain
\[
\frac{d\nu_1^j}{d\Haus^1_d\llcorner J}
=-\lambda_J^{-1}\bigl((\omega_{12})_2(x_0^+)-(\omega_{12})_2(x_0^-)\bigr)
=\langle t_1,n_2^+\rangle_{\sltwo}-\langle t_1,n_2^-\rangle_{\sltwo},
\]
where $n_2^\pm=G_2^R(x_0^\pm)$. By Lemma~\ref{lem:mu-pos}(2), $\mu^\jump=0$ implies $t_1=t_2$ at $\Haus^1_d$-a.e.\ $x_0\in J$. Since $t_2$ is tangent to $\widetilde\Sigma_2$ on both sides of $J$, we have $n_2^+\perp t_2$ and $n_2^-\perp t_2$, so $\langle t_1,n_2^+\rangle_{\sltwo}=\langle t_2,n_2^+\rangle_{\sltwo}=0$ and $\langle t_1,n_2^-\rangle_{\sltwo}=\langle t_2,n_2^-\rangle_{\sltwo}=0$. Hence $\nu_1^\jump=0$.

\emph{Proof of (2).} By Vol'pert's product rule applied to~\eqref{eq:nu1-def} on the Cantor part, we have
\begin{equation}\label{eq:nu1-cantor-raw}
\nu_1^c=\bigl\langle\partial_1^c\alpha_1(\partial_2)-\partial_2^c\alpha_1(\partial_1),\widetilde{G_2^R}\bigr\rangle_{\sltwo}
+\bigl\langle\widetilde{\alpha_1(\partial_2)},\partial_1^c G_2^R\bigr\rangle_{\sltwo}
-\bigl\langle\widetilde{\alpha_1(\partial_1)},\partial_2^c G_2^R\bigr\rangle_{\sltwo},
\end{equation}
where $\widetilde u$ denotes the precise representative. By Proposition~\ref{prop:klein-id}(4b), $(\partial_1\alpha_1(\partial_2)-\partial_2\alpha_1(\partial_1))^c=0$ as an $\sltwo$-valued Radon measure on $D$, so the first term of~\eqref{eq:nu1-cantor-raw} vanishes even on the support of $|D^c\alpha_1|$. Thus
\begin{equation}\label{eq:nu1-cantor-red}
\nu_1^c=\bigl\langle\widetilde{\alpha_1(\partial_2)},\partial_1^c G_2^R\bigr\rangle_{\sltwo}
-\bigl\langle\widetilde{\alpha_1(\partial_1)},\partial_2^c G_2^R\bigr\rangle_{\sltwo}.
\end{equation}
By~\eqref{eq:DcG2-bound}, $|D^c G_2^R|\le C_2\sigma$ where $\sigma=\psi^{-1}_* H_2^c$, so $\nu_1^c\ll\sigma$. Let $x_0\in D$ be a $\sigma$-good point satisfying properties (a)--(d) in Step 3.1 of Lemma~\ref{lem:mu-pos} that is also a $\sigma$-Lebesgue point of $d\nu_1^c/d\sigma$. Since $\alpha_1(\partial_b)$ is continuous at $x_0$, it follows from~\eqref{eq:nu1-cantor-red} that
\[
\frac{d\nu_1^c}{d\sigma}(x_0)=\lim_{k\to\infty}\frac{1}{\int\zeta_k\,d\sigma}\int_{B_{r_k}(x_0)}\zeta_k
\Bigl(\langle\alpha_1(\partial_2)(x_0),d(\partial_1^c G_2^R)\rangle_{\sltwo}-\langle\alpha_1(\partial_1)(x_0),d(\partial_2^c G_2^R)\rangle_{\sltwo}\Bigr).
\]
Expand $\partial_b$ in the oriented $g_1(x_0)$-orthonormal eigenbasis $(e'_{1,k},e'_{2,k})$ of $A_k$ with dual $(e'_{i,k}{}^*)_b=(g_1(x_0))_{bc}(e'_{i,k})^c$: since $\partial_b=\sum_{r=1}^2(e'_{r,k}{}^*)_b e'_{r,k}$, we have $\alpha_1(\partial_b)(x_0)=\sum_{r=1}^2(e'_{r,k}{}^*)_b u'_{r,k}$. Substituting this expansion and~\eqref{eq:cantor-blowup} into the limit gives
\[
\frac{d\nu_1^c}{d\sigma}(x_0)
=\lim_{k\to\infty}\frac{1}{\sqrt{\det g_1(x_0)}}\sum_{r,i=1}^2
\Bigl[(e'_{r,k}{}^*)_2(e'_{i,k}{}^*)_1-(e'_{r,k}{}^*)_1(e'_{i,k}{}^*)_2\Bigr]
\frac{\lambda_{i,k}}{\tr(A_k)}\langle u'_{r,k},v'_{i,k}\rangle_{\sltwo}.
\]
The bracket $B_{ri}:=(e'_{r,k}{}^*)_2(e'_{i,k}{}^*)_1-(e'_{r,k}{}^*)_1(e'_{i,k}{}^*)_2$ vanishes for $r=i$, while $B_{21}=-B_{12}=\det(E_k^*)$, where $E_k^*=g_1(x_0)E_k$ and $E_k=[e'_{1,k},e'_{2,k}]$ satisfies $E_k^T g_1(x_0)E_k=I_2$ and $\det(E_k)>0$. Hence $\det(E_k)=(\det g_1(x_0))^{-1/2}$ and $\det(E_k^*)=\sqrt{\det g_1(x_0)}$. The factor $\sqrt{\det g_1(x_0)}$ therefore cancels, and we obtain
\begin{equation}\label{eq:nu1-cantor-lim}
\frac{d\nu_1^c}{d\sigma}(x_0)=\lim_{k\to\infty}\biggl(\frac{\lambda_{1,k}}{\tr(A_k)}\langle u'_{2,k},v'_{1,k}\rangle_{\sltwo}-\frac{\lambda_{2,k}}{\tr(A_k)}\langle u'_{1,k},v'_{2,k}\rangle_{\sltwo}\biggr).
\end{equation}
If $\delta(x_0)>0$, Lemma~\ref{lem:mu-pos}(3) ensures that $\lambda_{2,k}/\tr(A_k)\to 0$, $\lambda_{1,k}/\tr(A_k)\to 1$, $u'_{2,k}=s_ke_\axis+o(1)$, and $v'_{1,k}=s_kf_a+o(1)$. Since $\langle e_\axis,f_a\rangle_{\sltwo}=0$ and $|\langle u'_{1,k},v'_{2,k}\rangle_{\sltwo}|\le\cosh\delta(x_0)$, both terms in~\eqref{eq:nu1-cantor-lim} tend to $0$. If $\delta(x_0)=0$, Lemma~\ref{lem:mu-pos}(3) implies $v'_{i,k}-u'_{i,k}\to 0$, so $\langle u'_{2,k},v'_{1,k}\rangle_{\sltwo}\to\langle u'_{2,k},u'_{1,k}\rangle_{\sltwo}=0$ and $\langle u'_{1,k},v'_{2,k}\rangle_{\sltwo}\to 0$; since $0\le\lambda_{i,k}/\tr(A_k)\le 1$, both terms again tend to $0$. Thus $(d\nu_1^c/d\sigma)(x_0)=0$ for $\sigma$-a.e.\ $x_0$, and because $\nu_1^c\ll\sigma$, we conclude that $\nu_1^\Cantor=0$.

\emph{Proof of (3).} At $\Leb^2$-a.e.\ $x\in S_g$, evaluate~\eqref{eq:nu1-def} in a positively oriented $d$-orthonormal principal frame $(e_1,e_2)$ of $A_2$ with $A_2e_i=\kappa_{2,i}e_i$, $\kappa_{2,i}\ge 0$, $u_i=\alpha_1(e_i)$, and $v_i=\alpha_2(e_i)$. Since $\det(G_1^R,u_1,u_2)=+1$, we have $\langle u_1\times_{2,1}u_2,G_1^R\rangle_{\sltwo}=\det(u_1,u_2,G_1^R)=+1=\langle -G_1^R,G_1^R\rangle_{\sltwo}$, so $u_1\times_{2,1}u_2=-G_1^R$. By~\eqref{eq:mc-dist} and~\eqref{eq:mc},
\[
d\alpha_1(e_1,e_2)=2(u_1\times_{2,1}u_2)=-2G_1^R,
\qquad
\langle d\alpha_1(e_1,e_2),G_2^R\rangle_{\sltwo}=-2\langle G_1^R,G_2^R\rangle_{\sltwo}=2\cosh\delta.
\]
Substitute $\partial_{e_a}G_2^R=\alpha_2(A_2e_a)-\alpha_2(Je_a)$ from~\eqref{eq:gauss-deriv} into the remaining terms $\langle u_2,\partial_{e_1}G_2^R\rangle_{\sltwo}-\langle u_1,\partial_{e_2}G_2^R\rangle_{\sltwo}$. For the $-J$ contribution, since $Je_1=e_2$ and $Je_2=-e_1$, we have
\[
\langle u_2,-v_2\rangle_{\sltwo}-\langle u_1,v_1\rangle_{\sltwo}
=-\bigl(\langle u_1,v_1\rangle_{\sltwo}+\langle u_2,v_2\rangle_{\sltwo}\bigr)
=-(\cosh\delta+1)\cos(\alpha-\beta),
\]
where the last equality holds in the frames of Lemma~\ref{lem:mu-pos}. For the $A_2$ contribution,
\[
\langle u_2,\alpha_2(A_2e_1)\rangle_{\sltwo}-\langle u_1,\alpha_2(A_2e_2)\rangle_{\sltwo}
=\kappa_{2,1}\langle u_2,v_1\rangle_{\sltwo}-\kappa_{2,2}\langle u_1,v_2\rangle_{\sltwo}.
\]
Wherever $A_2\neq 0$, Lemma~\ref{lem:mu-pos}(1) shows that $u_i=v_i$ when $\delta=0$, in which case $\langle u_2,v_1\rangle_{\sltwo}=\langle u_1,v_2\rangle_{\sltwo}=0$; when $\delta>0$, one eigenvalue vanishes (say $\kappa_{2,2}=0$) while $u_2=se_\axis\perp sf_a=v_1$, so again $\kappa_{2,1}\langle u_2,v_1\rangle_{\sltwo}-\kappa_{2,2}\langle u_1,v_2\rangle_{\sltwo}=0$. The shape-operator contribution therefore vanishes $\Leb^2$-a.e., and summing the remaining terms yields
\[
\frac{d\nu_1^\ac}{dA_d}=2\cosh\delta-(\cosh\delta+1)\cos(\alpha-\beta)=(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0,
\]
proving~\eqref{eq:nu1-ac}.
\end{proof}

\subsection{The rigidity theorem}\label{sec:ext-thm}

\begin{theorem}\label{thm:rigidity}
Let $\Sigma_1\subset\Omega(\rho_L,\rho_{R,1})$ and $\Sigma_2\subset\Omega(\rho_L,\rho_{R,2})$ be future-convex spacelike Cauchy surfaces sharing the left holonomy $\rho_L\in\Teich(S_g)$ and the marked $\CAT(-1)$ metric $(S_g,d)$, with compatible $\SL_2(\R)$ lifts $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\SL_2(\R)$ as in~\eqref{eq:sl2-equiv}. Then there exists a constant matrix $R_0\in\SL_2(\R)$ such that
\begin{equation}\label{eq:rig-phi}
\varphi_2(x)=\varphi_1(x)R_0 \qquad\text{for all }x\in\widetilde S,
\end{equation}
and
\begin{equation}\label{eq:rig-rho}
\rho_{R,2}(\gamma)=R_0^{-1}\rho_{R,1}(\gamma)R_0 \qquad\text{for all }\gamma\in\Gamma.
\end{equation}
In particular, $[\rho_{R,1}]=[\rho_{R,2}]$ in $\Teich(S_g)$, and if $\bar\rho_{R,1}=\bar\rho_{R,2}$ in $\PSL_2(\R)$, then $R_0=\pm I$, so $\varphi_1=\varphi_2$ in $\AdS^3=\PSL_2(\R)$ and $\Sigma_1=\Sigma_2$ inside $\Omega(\rho_L,\rho_R)$.
\end{theorem}

\begin{proof}
Combining~\eqref{eq:nu1-zero} and Proposition~\ref{prop:nu-decomp} gives
\[
0=\nu_1(S_g)=\int_{S_g}\Bigl[(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\Bigr]\,dA_d\ge 0.
\]
Since both terms in the integrand are non-negative, we obtain $\delta=0$ and $\alpha-\beta\equiv 0\pmod{2\pi}$ at $\Leb^2$-a.e.\ $x\in\widetilde S$, where $\alpha-\beta$ denotes the in-plane rotation angle between $(u_1,u_2)$ and $(v_1,v_2)$ in $(G_1^R)^\perp=(G_2^R)^\perp$. Therefore $G_1^R(x)=G_2^R(x)$ and $\alpha_1(x)=\alpha_2(x)$ at $\Leb^2$-a.e.\ $x\in\widetilde S$.

Consider the map $\Psi\colon\widetilde S\to\SL_2(\R)$ defined by $\Psi(x):=\varphi_1(x)^{-1}\varphi_2(x)$. In every local Klein-chart disk $D$, both $\varphi_1$ and $\varphi_2$ are Lipschitz into $\SL_2(\R)$, so $\Psi$ belongs to $W^{1,\infty}_{\mathrm{loc}}(D,\Mtwo)$; in particular, $\Psi$ is absolutely continuous along $\Leb^1$-a.e.\ horizontal and vertical coordinate line. By Rademacher's theorem, $\Psi$ is differentiable $\Leb^2$-a.e., and wherever $\varphi_1,\varphi_2$ are differentiable with $\alpha_1=\alpha_2$,
\[
d\Psi=-\varphi_1^{-1}(d\varphi_1)\varphi_1^{-1}\varphi_2+\varphi_1^{-1}\,d\varphi_2=\varphi_1^{-1}(\alpha_2-\alpha_1)\varphi_2=0.
\]
Thus the weak gradient $D\Psi$ vanishes on every connected Klein-chart disk $D$, so $\Psi$ is constant on each $D$. By connectedness of $\widetilde S$, there is a constant matrix $R_0\in\SL_2(\R)$ with $\Psi=R_0$ on $\widetilde S$, which proves~\eqref{eq:rig-phi}.

By~\eqref{eq:rig-phi} and~\eqref{eq:sl2-equiv}, for any $\gamma\in\Gamma$ we have
\[
\rho_L(\gamma)\varphi_1(x)R_0\rho_{R,2}(\gamma)^{-1}=\varphi_2(\gamma x)=\varphi_1(\gamma x)R_0=\rho_L(\gamma)\varphi_1(x)\rho_{R,1}(\gamma)^{-1}R_0.
\]
Canceling $\rho_L(\gamma)\varphi_1(x)\in\SL_2(\R)$ yields~\eqref{eq:rig-rho}. Hence $[\rho_{R,1}]=[\rho_{R,2}]$ in $\Teich(S_g)$, and the ambient isometry $(I,R_0^{-1})\in\PSL_2(\R)_L\times\PSL_2(\R)_R$ identifies $(\Omega(\rho_L,\rho_{R,1}),\Sigma_1)$ with $(\Omega(\rho_L,\rho_{R,2}),\Sigma_2)$. If $\bar\rho_{R,1}=\bar\rho_{R,2}$ as representations into $\PSL_2(\R)$, then $[R_0]$ centralizes the cocompact Fuchsian group $\bar\rho_{R,1}(\Gamma)\subset\PSL_2(\R)$. Any element of $\PSL_2(\R)$ commuting with two hyperbolic elements with distinct axes fixes all four endpoints on $\RP^1$ and is therefore the identity; hence $R_0=\pm I$, $\varphi_1=\varphi_2$ in $\AdS^3=\PSL_2(\R)$, and $\Sigma_1=\Sigma_2$ inside $\Omega(\rho_L,\rho_R)$.
\end{proof}
\space
\section{Compactness and proofs of the main results}\label{sec:compact}

Throughout this section, for a GHMC $\AdS^3$ spacetime $\Omega=\Omega(\rho_L,\rho_R)$ with convex core $C(\Omega)=\widetilde C(\rho_L,\rho_R)/\theta_{\rho_L,\rho_R}(\Gamma)$, we denote by $\partial_f C(\Omega)$ the future-convex (past/lower) boundary component of $C(\Omega)$, with induced hyperbolic metric $m_f\in\Teich(S_g)$ and measured bending lamination $\lambda_f\in\ML(S_g)$, and by $\partial_p C(\Omega)$ the past-convex (future/upper) boundary component, with induced hyperbolic metric $m_p\in\Teich(S_g)$ and measured bending lamination $\lambda_p\in\ML(S_g)$. Let $\partial_{\mathrm{past}}\widetilde\Omega_\rho$ and $\partial_{\mathrm{fut}}\widetilde\Omega_\rho$ denote the past and future spacelike singularities in $\partial\cl(\widetilde\Omega_\rho)\cap\AdS^3$, namely the spacelike parts of $\partial^-\cl(\widetilde\Omega_\rho)\cap\AdS^3$ and $\partial^+\cl(\widetilde\Omega_\rho)\cap\AdS^3$, dual to $\partial_p\widetilde C_\rho$ and $\partial_f\widetilde C_\rho$; on these boundaries, $\ct_\rho=0$ and the reverse cosmological time $\ct_\rho^+:=\ct_{\sigma(\rho)}\circ\sigma=0$ (with $\sigma$ from Section~\ref{sec:compact-sym}), respectively. Here $\ct_\rho\colon\widetilde\Omega_\rho\to(0,\pi)$ is the cosmological time function (the Lorentzian distance to $\partial_{\mathrm{past}}\widetilde\Omega_\rho$), which is $C^{1,1}$ on the past of $\partial_p\widetilde C_\rho=L_{\pi/2}(\rho):=\{\ct_\rho=\pi/2\}$~\cite{BB09,BS09,Pro25} (specifically~\cite[Lemma~4.3]{BS09} and~\cite[\S5.3]{Pro25}). Every future-convex spacelike Cauchy surface $\Sigma\subset\Omega(\rho_L,\rho_R)$ lies in the weak past of $\partial_f C(\Omega)$ and hence in $\{0<\ct_\rho\le\pi/2\}$, with $\ct_\rho<\pi/2$ strictly whenever $\rho_L\neq\rho_R$.

\subsection{Ambient symmetries and polar duality}\label{sec:compact-sym}
Set $R:=\operatorname{diag}(1,-1)=E_2$, so $\det R=-1$ and $R^2=I$. The four connected components of $\Isom(\AdS^3)=\OO(2,2)/\{\pm I\}$ act on $\SL_2(\R)$ as summarized in Table~\ref{tab:sym}.

\begin{table}[ht]
\centering
\caption{Connected components of $\Isom(\AdS^3)$ acting on $\SL_2(\R)$.}
\label{tab:sym}
\begin{tabular}{lllll}
\toprule
Isometry $T$ & Action on $(\rho_L,\rho_R)$ & Time ($E_0$) & Surface & Convexity \\
\midrule
$(g_L,g_R)(X)=g_LXg_R^{-1}$ & $(\rho_L,\rho_R)$ & Preserved & Preserved & Future to future \\
$\iota(X)=X^{-1}=\adj(X)$ & $(\rho_R,\rho_L)$ & Reversed & Preserved & Future to past \\
$\sigma(X)=RXR$ & $(R\rho_L R,R\rho_R R)$ & Reversed & Reversed & Future to past \\
$(\sigma\circ\iota)(X)=RX^{-1}R$ & $(R\rho_R R,R\rho_L R)$ & Preserved & Reversed & Future to future \\
\bottomrule
\end{tabular}
\end{table}

At $X=I$, the differentials are $d\iota_I(\xi)=-\xi$, $d\sigma_I(E_0,E_1,E_2)=(-E_0,-E_1,+E_2)$, and $d(\sigma\circ\iota)_I(E_0,E_1,E_2)=(+E_0,+E_1,-E_2)$; for $\varphi(\gamma x)=\rho_L(\gamma)\varphi(x)\rho_R(\gamma)^{-1}$, we have $\iota(\varphi(\gamma x))=\rho_R(\gamma)\iota(\varphi(x))\rho_L(\gamma)^{-1}$ and $\sigma(\varphi(\gamma x))=(R\rho_L(\gamma)R)\sigma(\varphi(x))(R\rho_R(\gamma)R)^{-1}$. Fix an orientation-reversing involutive diffeomorphism $r\colon S_g\to S_g$ ($r^2=\id$) fixing a basepoint $p_0$, for instance reflection across a plane of symmetry of $S_g\subset\R^3$, so that $r_*\colon\Gamma\to\Gamma$ is an involutive automorphism, and let $\tilde r\colon\widetilde S\to\widetilde S$ be the unique lift fixing a chosen lift of $p_0$, which satisfies $\tilde r(\gamma x)=r_*(\gamma)\tilde r(x)$ for all $\gamma\in\Gamma$. If $\rho\colon\Gamma\to\PSL_2(\R)$ represents $h\in\Teich(S_g)$, then $\gamma\mapsto R\rho(r_*\gamma)R$ represents $r^*h\in\Teich(S_g)$, and the induced map $r^*\colon\Teich(S_g)\to\Teich(S_g)$ is a continuous involution independent of $p_0$.

\begin{lemma}\label{lem:polar}
Let $\rho=(\rho_L,\rho_R)\in\Teich(S_g)\times\Teich(S_g)$. For any future-convex spacelike Cauchy surface $\widetilde\Sigma\subset\widetilde\Omega_\rho$, let $K_+(\widetilde\Sigma):=\conv(\widetilde\Sigma\cup\Lambda_\rho)\subset\cl(\widetilde\Omega_\rho)$, and let $K_+(\widetilde\Sigma)^*\subset\RP^3$ be its projective polar dual with respect to $\langle\cdot,\cdot\rangle_{2,2}$, defined by the closed convex cone $\R_{\ge 0}\cdot K_+(\widetilde\Sigma)\subset\R^{2,2}$ on the connected lift of $\widetilde\Omega_\rho$ to $\SL_2(\R)$ containing $\widetilde C_\rho$.
\begin{enumerate}[label=(\arabic*)]
\item The dual set satisfies $\cl(\widetilde C_\rho)\subset K_+(\widetilde\Sigma)^*\subset\cl(\widetilde\Omega_\rho)$, is $\theta_\rho$-invariant (preserving both $\rho_L$ and $\rho_R$), and obeys $(K_+(\widetilde\Sigma)^*)^*=K_+(\widetilde\Sigma)$. Moreover,
\[
\partial_p\bigl(K_+(\widetilde\Sigma)^*\bigr)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*\cap\widetilde\Omega_\rho,
\]
where $\widetilde\Sigma^*\subset\widetilde\Omega_\rho\cup\partial_{\mathrm{fut}}\widetilde\Omega_\rho$ is the set of future unit timelike supporting normals to $\widetilde\Sigma$ in $\SL_2(\R)/\{\pm I\}$; this set is disjoint from $\cl(\widetilde C_\rho)$.
\item At smooth strictly convex points ($A>0$), the duality map $\varphi\mapsto n$ preserves $(\rho_L,\rho_R)$ and surface orientation, with future unit timelike normal $n^*=-\varphi$ to $\widetilde\Sigma^*$ at $n$ satisfying $\det(n^*n^{-1},dn(e_1)n^{-1},dn(e_2)n^{-1})=\det A>0$. It swaps future-convexity for past-convexity ($A_*=-A^{-1}<0$), pulls back the induced metric on $\widetilde\Sigma^*$ to the third fundamental form $\III_\Sigma(u,v)=\langle d\varphi(Au),d\varphi(Av)\rangle$, and is an involution in $\AdS^3=\PSL_2(\R)$.
\item We have $\partial_p(K_+(\widetilde\Sigma)^*)\cap\AdS^3=\widetilde\Sigma^*\subset\widetilde\Omega_\rho$---meaning that $\widetilde\Sigma^*$ is a past-convex spacelike Cauchy surface strictly inside $\widetilde\Omega_\rho$ with $(\widetilde\Sigma^*)^*=\widetilde\Sigma$---if and only if $\widetilde\Sigma\cap\widetilde C_\rho=\emptyset$, or equivalently $\widetilde\Sigma$ contains no complete ambient spacelike geodesic of $\AdS^3$. Symmetrically, for any past-convex spacelike Cauchy surface $\widetilde\Sigma^*\subset\widetilde\Omega_\rho$ with $K_-^\full(\widetilde\Sigma^*):=\cl(I^-(\widetilde\Sigma^*)\cap\widetilde\Omega_\rho)$, we have $\partial_f((K_-^\full(\widetilde\Sigma^*))^*)\cap\AdS^3=(\widetilde\Sigma^*)^*\subset\widetilde\Omega_\rho$ if and only if $\widetilde\Sigma^*\cap\widetilde C_\rho=\emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of (1) and (2).} Identify $\widetilde\Omega_\rho$ with its connected lift in $\SL_2(\R)$ containing $\widetilde C_\rho$, on which $\langle X,Y\rangle_{2,2}<0$ for all $X\in\widetilde\Omega_\rho$ and $Y\in\cl(\widetilde C_\rho)$, since $X^*\cap\cl(\widetilde C_\rho)=\emptyset$ and $\langle Y,Y\rangle_{2,2}=-1<0$ on connected $\widetilde C_\rho$. For any closed cone $C\subset\R^{2,2}$, define $C^*:=\{X\in\R^{2,2}:\langle X,Y\rangle_{2,2}\le 0\text{ for all }Y\in C\}$. Then $(\R_{\ge 0}\cdot\cl(\widetilde C_\rho))^*=\R_{\ge 0}\cdot\cl(\widetilde\Omega_\rho)$, $(\R_{\ge 0}\cdot\cl(\widetilde\Omega_\rho))^*=\R_{\ge 0}\cdot\cl(\widetilde C_\rho)$, bipolarity $C^{**}=C$ holds for every closed convex cone $C$, inclusion reverses, and $(gC)^*=gC^*$ for every $g\in\Isom_0(\SL_2(\R))\subset\SO_0(2,2)$. This gives $\cl(\widetilde C_\rho)\subset K_+(\widetilde\Sigma)^*\subset\cl(\widetilde\Omega_\rho)$, $(K_+(\widetilde\Sigma)^*)^*=K_+(\widetilde\Sigma)$, and $\theta_\rho$-invariance.

A point $q\in\SL_2(\R)$ lies in $\widetilde\Omega_\rho$ if and only if its dual plane $q^*=\{Y:\langle Y,q\rangle_{2,2}=0\}$ misses $\cl(\widetilde C_\rho)$. For any future unit timelike supporting normal $n$ to $\widetilde\Sigma$ at $p\in\widetilde\Sigma$, we have $\langle n,p\rangle_{2,2}=0$, $\langle n,n\rangle_{2,2}=-1$, and $\langle n,Y\rangle_{2,2}\le 0$ for all $Y\in K_+(\widetilde\Sigma)$, so $n\in\partial_p(K_+(\widetilde\Sigma)^*)\cap(\widetilde\Omega_\rho\cup\partial_{\mathrm{fut}}\widetilde\Omega_\rho)$. Since $p\in n^*\cap\widetilde\Omega_\rho$, we cannot have $n\in\cl(\widetilde C_\rho)$, so $\widetilde\Sigma^*\cap\cl(\widetilde C_\rho)=\emptyset$. Conversely, if $x\in\partial_p(K_+(\widetilde\Sigma)^*)\cap\widetilde\Omega_\rho$, then $x^*$ misses $\cl(\widetilde C_\rho)\supset\Lambda_\rho$ and supports compact $\cl(K_+(\widetilde\Sigma))\subset\RP^3$, so $x^*$ meets $\cl(K_+(\widetilde\Sigma))\setminus\Lambda_\rho$ at a point $p\in\widetilde\Sigma$, showing $x\in\widetilde\Sigma^*$. Thus $\partial_p(K_+(\widetilde\Sigma)^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*\cap\widetilde\Omega_\rho$.

At smooth points with $A>0$ and oriented $d$-orthonormal principal frame $(e_1,e_2)$ ($\bar\nabla_{e_i}n=dn(e_i)=\kappa_i d\varphi(e_i)$), we have $\langle -\varphi,n\rangle_{2,2}=0$, $\langle -\varphi,dn(e_i)\rangle_{2,2}=0$, and $\langle -\varphi,E_0 n\rangle_{2,2}<0$; the last inequality follows on the connected family $\varphi=\cos t\,I-\sin t\,E_0$, $n=\sin t\,I+\cos t\,E_0$, where $E_0n=-\varphi$. Hence $n^*=-\varphi$ is the future unit timelike normal to $\widetilde\Sigma^*$ at $n$. Evaluating at $\varphi=I$ and $n=E_0$ (and hence at every point by $\Isom_0(\SL_2(\R))$-equivariance), we have $n^*n^{-1}=E_0$, $dn(e_1)n^{-1}=\kappa_1 E_2$, and $dn(e_2)n^{-1}=-\kappa_2 E_1$. Thus $\det(n^*n^{-1},dn(e_1)n^{-1},dn(e_2)n^{-1})=\kappa_1\kappa_2=\det A>0$, $\langle dn(e_i),dn(e_j)\rangle_{2,2}=\kappa_i^2\delta_{ij}=\III_\Sigma(e_i,e_j)$, and $\bar\nabla_{e_i}n^*=-d\varphi(e_i)=-\kappa_i^{-1}dn(e_i)$; hence $A_*=-A^{-1}<0$.

\emph{Proof of (3).} First we verify the equivalence of $\widetilde\Sigma\cap\widetilde C_\rho=\emptyset$ with the absence of complete ambient spacelike geodesics in $\widetilde\Sigma$. Any complete ambient spacelike geodesic $\ell\subset\widetilde\Sigma$ has both endpoints in $\cl(\widetilde\Sigma)\cap\partial_\infty\AdS^3=\Lambda_\rho$ and hence lies in $\conv(\Lambda_\rho)\cap\widetilde\Omega_\rho=\widetilde C_\rho$. Conversely, if $p\in\widetilde\Sigma\cap\widetilde C_\rho$, let $\Pi=n^*$ be a supporting plane to $K_+(\widetilde\Sigma)$ at $p$. By Lemma~\ref{lem:strict-sp}, $\Pi$ is strictly spacelike, and it also supports $\cl(\widetilde C_\rho)=\conv(\Lambda_\rho)\subset\cl(K_+(\widetilde\Sigma))$ at $p$. Hence $n\in\partial(\cl(\widetilde C_\rho)^*)=\partial\cl(\widetilde\Omega_\rho)$ misses $\widetilde\Omega_\rho$, showing $\widetilde\Sigma^*\not\subset\widetilde\Omega_\rho$. Moreover, in the affine chart $\RP^3\setminus p^*$, the point $p\in\Pi\cap\widetilde C_\rho$ lies in the convex hull of $\Pi\cap\Lambda_\rho$ and $p\notin\partial_\infty\AdS^3$, so $\Pi\cap\Lambda_\rho$ contains at least two distinct points $q_1,q_2$; the complete spacelike geodesic $(q_1,q_2)$ in $\Pi\cong\Hy^2$ then lies in $\Pi\cap\widetilde C_\rho\subset\partial_f K_+(\widetilde\Sigma)\cap\widetilde\Omega_\rho=\widetilde\Sigma$.

Conversely, suppose $\widetilde\Sigma\cap\widetilde C_\rho=\emptyset$. First we show $\widetilde\Sigma^*\subset\widetilde\Omega_\rho$. Assume for contradiction that some supporting plane $\Pi=n^*$ to $\widetilde\Sigma$ at $p\in\widetilde\Sigma$ has $n\notin\widetilde\Omega_\rho$, so $\Pi\cap\cl(\widetilde C_\rho)\neq\emptyset$. Pick $q\in\Pi\cap\cl(\widetilde C_\rho)$ and center an affine Klein chart at $p=I$ with $\Pi=\{z_3=0\}$ and $K_+(\widetilde\Sigma)\subset\{z_3\ge 0\}$. If $q\in\widetilde C_\rho\subset\widetilde\Omega_\rho$, convexity implies $z_3=0$ along the segment $[p,q]\subset K_+(\widetilde\Sigma)$, which puts $q\in\partial_f K_+(\widetilde\Sigma)\cap\widetilde\Omega_\rho=\widetilde\Sigma$ and contradicts $\widetilde\Sigma\cap\widetilde C_\rho=\emptyset$. If $q\in\Lambda_\rho=\cl(\widetilde C_\rho)\cap\partial_\infty\AdS^3$, then the geodesic ray $[p,q)\subset\Pi\cap\AdS^3$ lies in $\partial_f K_+(\widetilde\Sigma)\cap\AdS^3=\widetilde\Sigma$. Parameterize $[p,q)$ by unit $\AdS^3$-arclength $c\colon[0,\infty)\to\widetilde\Sigma$, choose a compact fundamental domain $F\subset\widetilde\Sigma$ for $\theta_\rho(\Gamma)$, and pick $t_k\to\infty$ and $\gamma_k\in\Gamma$ with $p_k:=\theta_\rho(\gamma_k)^{-1}c(t_k)\in F$. Each unit spacelike tangent vector $v_k:=d(\theta_\rho(\gamma_k)^{-1})c'(t_k)\in T_{p_k}\AdS^3$ is orthogonal to a supporting normal $N_k$ at $p_k$; by Lemma~\ref{lem:strict-sp} and compactness of $F$, the right-translated normals $N_k p_k^{-1}$ stay in a compact subset of $\Hy^2$, so $v_k$ stays in a compact subset of the unit spacelike tangent bundle over $F$. Passing to a subsequence gives $p_k\to p_*\in\widetilde\Sigma$ and $v_k\to v_*\in T_{p_*}\AdS^3$ with $\langle v_*,v_*\rangle=1$. For every $T>0$, the ambient geodesic segments $s\in[-T,T]\mapsto\theta_\rho(\gamma_k)^{-1}c(t_k+s)$ lie in $\widetilde\Sigma$ for large $k$ and converge to a complete ambient spacelike geodesic $\ell(s)=\exp_{p_*}(sv_*)\subset\widetilde\Sigma$. Its endpoints $\ell(\pm\infty)$ lie in $\cl(\widetilde\Sigma)\cap\partial_\infty\AdS^3=\Lambda_\rho$, so $\ell\subset\conv(\Lambda_\rho)\cap\widetilde\Omega_\rho=\widetilde C_\rho$ (compare~\cite[Lemma~5.6]{Tam18}), contradicting $\widetilde\Sigma\cap\widetilde C_\rho=\emptyset$. Hence $\widetilde\Sigma^*\subset\widetilde\Omega_\rho$.

Next we rule out extra lightlike points on $\partial^+\cl(\widetilde\Omega_\rho)\setminus\partial_{\mathrm{fut}}\widetilde\Omega_\rho$ and show $\partial_p(K_+(\widetilde\Sigma)^*)\cap\AdS^3=\widetilde\Sigma^*$. By part~(1), $\partial_p(K_+(\widetilde\Sigma)^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*\cap\widetilde\Omega_\rho=\widetilde\Sigma^*$. Consider the reverse (future) cosmological time $\ct_\rho^+:=\ct_{\sigma(\rho)}\circ\sigma\colon\widetilde\Omega_\rho\to(0,\pi)$, which is the Lorentzian distance to $\partial_{\mathrm{fut}}\widetilde\Omega_\rho$. By regularity of cosmological time in the time-reversed GHMC spacetime $\sigma(\widetilde\Omega_\rho)$~\cite{BB09} (see~\cite[Lemma~4.3]{BS09}), the function $\ct_\rho^+$ is $\theta_\rho$-invariant, strictly positive on $\widetilde\Omega_\rho$, and extends continuously to $\cl(\widetilde\Omega_\rho)\cap\AdS^3$ with $\ct_\rho^+=0$ precisely on $\partial^+\cl(\widetilde\Omega_\rho)\cap\AdS^3$; indeed, for every $x\in\partial^+\cl(\widetilde\Omega_\rho)\cap\AdS^3$, the causal future $J^+(x)\cap\cl(\widetilde\Omega_\rho)$ is a compact achronal subset of $\partial^+\cl(\widetilde\Omega_\rho)\cap\AdS^3$ disjoint from $\Lambda_\rho$. By upper semicontinuity of the supporting-normal correspondence on compact $\Sigma=\widetilde\Sigma/\theta_\rho(\Gamma)$ and Lemma~\ref{lem:strict-sp}, the quotient $\Sigma^*:=\widetilde\Sigma^*/\theta_\rho(\Gamma)$ is compact inside the open spacetime $\Omega_\rho$, so there exists $\eps_0>0$ such that $\ct_\rho^+\ge\eps_0$ on $\widetilde\Sigma^*$. On the connected achronal boundary $\partial_p(K_+(\widetilde\Sigma)^*)\cap\AdS^3$ (a continuous graph over $\R^2$ in Einstein cylinder coordinates), the non-empty subset $\partial_p(K_+(\widetilde\Sigma)^*)\cap\widetilde\Omega_\rho=\{\ct_\rho^+>0\}$ is both open and closed, as it coincides with $\widetilde\Sigma^*\subset\{\ct_\rho^+\ge\eps_0\}$. Connectedness implies $\partial_p(K_+(\widetilde\Sigma)^*)\cap\AdS^3=\widetilde\Sigma^*\subset\widetilde\Omega_\rho$, and bipolarity yields $(\widetilde\Sigma^*)^*=\partial_f((K_+(\widetilde\Sigma)^*)^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma$.

For the past-convex statement, apply the time-reversing isometry $\sigma(X)=RXR$, which preserves projective polar duality and maps $K_-^\full(\widetilde\Sigma^*)$ onto $K_+^\full(\sigma(\widetilde\Sigma^*)):=\cl(I^+(\sigma(\widetilde\Sigma^*))\cap\widetilde\Omega_{\sigma(\rho)})$. Since $K_+^\full(\sigma(\widetilde\Sigma^*))$ is the closed convex hull of $K_+(\sigma(\widetilde\Sigma^*))\cup\partial_{\mathrm{fut}}\widetilde\Omega_{\sigma(\rho)}$ and $(\partial_{\mathrm{fut}}\widetilde\Omega_{\sigma(\rho)})^*$ cuts out the closed future of $\partial_f\widetilde C_{\sigma(\rho)}$, we have
\[
\bigl(K_+^\full(\sigma(\widetilde\Sigma^*))\bigr)^*=\bigl(K_+(\sigma(\widetilde\Sigma^*))\bigr)^*\cap\cl\bigl(I^+(\partial_f\widetilde C_{\sigma(\rho)})\cap\widetilde\Omega_{\sigma(\rho)}\bigr),
\]
whose future boundary coincides with that of $(K_+(\sigma(\widetilde\Sigma^*)))^*$. Pulling back by $\sigma$ reduces the past-convex criterion to the future-convex statement just proved.
\end{proof}

\subsection{Simultaneous compactness}\label{sec:compact-prop}

\begin{proposition}\label{prop:compact}
Let $\rho_n=(\rho_{L,n},\rho_{R,n})\to\rho=(\rho_L,\rho_R)$ be a convergent sequence of normalized cocompact Fuchsian representation pairs in $\SL_2(\R)\times\SL_2(\R)$. Let $\Sigma_n\subset\Omega(\rho_{L,n},\rho_{R,n})$ be future-convex spacelike Cauchy surfaces whose marked induced $\CAT(-1)$ metrics $(S_g,d_n)$ converge uniformly on $S_g\times S_g$ to a $\CAT(-1)$ metric $(S_g,d)$:
\[
\sup_{x,y\in S_g}\bigl|d_n(x,y)-d(x,y)\bigr|\longrightarrow 0.
\]
Then, after passing to a subsequence:
\begin{enumerate}[label=(\arabic*)]
\item There exists $\alpha>0$ independent of $n$ such that $\alpha\le\ct_{\rho_n}(p)\le\pi/2$ for all $n$ and all $p\in\Sigma_n$.
\item The closures $\cl(K_+(\widetilde\Sigma_n))$ converge in the Hausdorff topology on $\RP^3$ to $\cl(K_+)$ for a $\theta_\rho$-invariant future-convex spacelike Cauchy surface $\widetilde\Sigma:=\partial_f K_+\cap\widetilde\Omega_\rho\subset\{\alpha\le\ct_\rho\le\pi/2\}$ with quotient $\Sigma:=\widetilde\Sigma/\theta_\rho(\Gamma)\subset\Omega(\rho_L,\rho_R)$.
\item There exist $\theta_{\rho_n}$-equivariant homeomorphisms $\widetilde\Psi_n\colon\widetilde\Sigma\to\widetilde\Sigma_n$ ($\widetilde\Psi_n\circ\theta_\rho(\gamma)=\theta_{\rho_n}(\gamma)\circ\widetilde\Psi_n$) converging locally uniformly to $\id_{\widetilde\Sigma}$ such that the quotients $\Psi_n\colon\Sigma\to\Sigma_n$ satisfy
\[
\sup_{p,q\in\Sigma}\bigl|d_{\Sigma_n}(\Psi_n(p),\Psi_n(q))-d_\Sigma(p,q)\bigr|\longrightarrow 0,
\]
and $(\Sigma,d_\Sigma)$ is marked isometric to $(S_g,d)$ by an orientation-preserving isometry isotopic to $\id_{S_g}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We begin by constructing gradient coordinates for the cosmological time on a neighborhood of $\rho$.

\emph{Step 0: Gradient coordinates for the cosmological time.} Pick a smooth $\theta_\rho$-invariant future-convex spacelike Cauchy surface $\widetilde\Sigma_0\subset\widetilde\Omega_\rho$ strictly in the past of $\partial_f\widetilde C_\rho$, such as a constant-curvature $K$-surface with $K<-1$~\cite{BBZ11,Pro25} (see~\cite[Theorem~3.24]{Pro25}). Since $\widetilde\Sigma_0/\theta_\rho(\Gamma)$ is compact inside $\{0<\ct_\rho<\pi/2\}$, we have $\ct_\rho(\widetilde\Sigma_0)\subset[a_0,b_0]\subset(0,\pi/2)$. Parameterize $\widetilde\Sigma_0$ by a smooth $\theta_\rho$-equivariant embedding $\phi(\rho,\cdot)\colon\widetilde S\to\SL_2(\R)$ into the connected lift of $\widetilde\Omega_\rho$ containing $\widetilde C_\rho$. By the Ehresmann--Thurston holonomy principle~\cite[Theorem~1.7.1]{CEG06}, there exist a neighborhood $U$ of $\rho$ in the representation variety and a smooth map $\phi\colon U\times\widetilde S\to\SL_2(\R)$ such that each $\phi(\rho',\cdot)$ is a $\theta_{\rho'}$-equivariant spacelike embedding into the connected lift of $\widetilde\Omega_{\rho'}$. Since $\Lambda_{\rho'}\to\Lambda_\rho$ continuously, Hausdorff convergence $\cl(\partial_{\mathrm{past}}\widetilde\Omega_{\rho'})\to\cl(\partial_{\mathrm{past}}\widetilde\Omega_\rho)$ implies continuity of $\ct_{\rho'}$ and of the footpoint $\eta_{\rho'}(p')\in\partial_{\mathrm{past}}\widetilde\Omega_{\rho'}$ as in~\cite[Lemma~5.11]{Pro25}; that argument uses only convergence of $\cl(\partial_{\mathrm{past}}\widetilde\Omega_{\rho'})$ and allows both $\rho'_L$ and $\rho'_R$ to vary. Shrinking $U$, compactness of $S_g$ implies $t(\rho',x):=\ct_{\rho'}(\phi(\rho',x))\in[a_0/2,(b_0+\pi/2)/2]\subset(0,\pi/2)$ on $U\times\widetilde S$. Let $\eta(\rho',x)\in\SL_2(\R)$ be the unique continuous lift of $\eta_{\rho'}(\phi(\rho',x))$ with $\langle\phi(\rho',x),\eta(\rho',x)\rangle_{2,2}=-\cos(t(\rho',x))<0$, set
\[
v(\rho',x):=\frac{\phi(\rho',x)-\cos(t(\rho',x))\eta(\rho',x)}{\sin(t(\rho',x))}\in\SL_2(\R),
\]
and define the continuous $\theta$-equivariant map $\Phi\colon U\times\widetilde S\times[0,\pi/2]\to\SL_2(\R)$ by
\[
\Phi(\rho',x,r):=\cos(r)\eta(\rho',x)+\sin(r)v(\rho',x).
\]
For every $\rho'\in U$ and $r\in(0,\pi/2)$, $\Phi(\rho',\cdot,r)\colon\widetilde S\to L_r(\rho')$ is a $\theta_{\rho'}$-equivariant homeomorphism onto $L_r(\rho')=\{\ct_{\rho'}=r\}$ as in~\cite[Lemma~5.12]{Pro25}, $r\mapsto\Phi(\rho',x,r)$ is the unit-speed future timelike gradient geodesic of $\ct_{\rho'}$ from $\eta(\rho',x)\in\partial_{\mathrm{past}}\widetilde\Omega_{\rho'}$ to $v(\rho',x)\in L_{\pi/2}(\rho')=\partial_p\widetilde C_{\rho'}$, and $\Phi(\rho',\cdot,\pi/2)=v(\rho',\cdot)\colon\widetilde S\to\partial_p\widetilde C_{\rho'}$ is a continuous surjection. Fixing a compact fundamental domain $D_0\subset\widetilde S$ for $\Gamma$, the compact sets $\cl(D_{\rho'}):=\Phi(\rho',D_0,[0,\pi/2])$ cover $\{0<\ct_{\rho'}\le\pi/2\}$ modulo $\theta_{\rho'}(\Gamma)$ and satisfy $\cl(D_{\rho_n})\to\cl(D_\rho)$ in the Hausdorff topology on $\SL_2(\R)$ and $\RP^3$, as in~\cite[Lemma~5.13]{Pro25}.

\emph{Step 1: Lower bound on the cosmological time.} Choose $n_1$ so that $\|d_n-d\|_\infty<\sys(d)/16$ for all $n\ge n_1$. We claim that $\sys(\Sigma_n)=\sys(d_n)\ge\frac{1}{2}\sys(d)$ for $n\ge n_1$. Otherwise, subdividing a non-contractible loop $\gamma_n$ of $d_n$-length $L<\frac{1}{2}\sys(d)$ into $N=4$ arcs of $d_n$-length $L/4<\sys(d)/8$ gives each arc $d$-diameter less than $\frac{3}{16}\sys(d)<\frac{1}{2}\sys(d)$, inside a contractible $d$-ball; replacing each arc by a $d$-geodesic gives a freely homotopic non-contractible loop of $d$-length at most $L+4\|d_n-d\|_\infty<\frac{3}{4}\sys(d)<\sys(d)$, a contradiction. Each $\Sigma_n$ lies in $\{0<\ct_{\rho_n}\le\pi/2\}$, and we bound $\inf_{\Sigma_n}\ct_{\rho_n}$ below in two cases.

\emph{Case 1 ($[\rho_L]\neq[\rho_R]$ in $\Teich(S_g)$).} The compact surfaces $\partial_f C(\Omega_\rho)$ and $\partial_p C(\Omega_\rho)=L_{\pi/2}(\rho)$ are disjoint: at any common point $p$, supporting planes $\Pi_f$ to $\partial_f\widetilde C_\rho$ and $\Pi_p$ to $\partial_p\widetilde C_\rho$ would trap $\widetilde C_\rho$ between them, requiring $\Pi_f=\Pi_p=\widetilde C_\rho$ since $\Lambda_\rho$ is a full achronal circle, contradicting $[\rho_L]\neq[\rho_R]$. Since $\ct_\rho<\pi/2$ on the strict past of $\partial_p C(\Omega_\rho)$, compactness of $\partial_f C(\Omega_\rho)$ gives $t_0:=\max_{\partial_f C(\Omega_\rho)}\ct_\rho<\pi/2$. Set $t:=\frac{1}{2}(t_0+\pi/2)\in(t_0,\pi/2)$. By Hausdorff convergence $\cl(\partial_f\widetilde C_{\rho_n})\to\cl(\partial_f\widetilde C_\rho)$~\cite[Lemma~3.11]{Pro25}, $\cl(D_{\rho_n})\to\cl(D_\rho)$, and continuity of $\ct_{\rho_n}$~\cite[Lemma~5.11]{Pro25}, we have $\ct_{\rho_n}\le t$ on $\partial_f C(\Omega_{\rho_n})$ for all large $n$. Thus $\Sigma_n$ lies in the weak past of $L_t(\rho_n)$. On a compact neighborhood of $[\rho]$ in $\Teich(S_g)\times\Teich(S_g)$, both $\diam(m_p(\rho'))$ and the area $A_t(\rho')=4\pi(g-1)\sin^2 t+l_{m_p(\rho')}(\lambda_p(\rho'))\sin t\cos t$~\cite[Lemma~5.19]{Pro25} are uniformly bounded. Applying~\cite[Lemma~5.18]{Pro25} at this fixed $t<\pi/2$ gives $\inf_{\Sigma_n}\ct_{\rho_n}\ge\alpha>0$ for all large $n$.

\emph{Case 2 ($[\rho_L]=[\rho_R]$ in $\Teich(S_g)$).} Suppose for contradiction that along a subsequence $\inf_{\Sigma_n}\ct_{\rho_n}\to 0$. If along a further subsequence $\sup_{\Sigma_n}\ct_{\rho_n}\ge\pi/4$, lift points achieving the infimum and supremum to $p_n,q_n\in\widetilde\Sigma_n\cap\cl(D_{\rho_n})$ on the connected lift of $\widetilde\Omega_{\rho_n}$ in $\SL_2(\R)$. For any two points $p,q\in\widetilde\Sigma_n$ on this lift, we have $\langle p,q\rangle_{2,2}\le -1$: if $-1<\langle p,q\rangle_{2,2}<1$, then with $\theta:=\arccos(-\langle p,q\rangle_{2,2})\in(0,\pi)$ the unit-speed timelike geodesic $s\in[0,\theta]\mapsto(\sin(\theta-s)/\sin\theta)p+(\sin s/\sin\theta)q$ has negative pairing with every $Y\in\cl(\widetilde C_{\rho_n})$ and thus stays inside $\widetilde\Omega_{\rho_n}$, contradicting achronality of $\widetilde\Sigma_n$; connectedness of $\widetilde\Sigma_n$ and $\langle p,p\rangle_{2,2}=-1$ then give $\langle p,q\rangle_{2,2}\le -1$ on $\widetilde\Sigma_n\times\widetilde\Sigma_n$. Passing to a convergent subsequence of $p_n,q_n\in\cl(D_{\rho_n})\to\cl(D_\rho)$ gives $p_n\to o\in\partial_{\mathrm{past}}\widetilde\Omega_\rho$ (the single past singularity point of Fuchsian $\widetilde\Omega_\rho$) and $q_n\to q\in\widetilde\Omega_\rho$ with $\ct_\rho(q)\ge\pi/4$. Then
\[
-1\ge\lim_{n\to\infty}\langle p_n,q_n\rangle_{2,2}=\langle o,q\rangle_{2,2}=-\cos(\ct_\rho(q))\ge -\cos(\pi/4)=-\frac{\sqrt{2}}{2}>-1,
\]
a contradiction. Thus $\sup_{\Sigma_n}\ct_{\rho_n}<\pi/4$ for all large $n$, so $\Sigma_n$ lies in the past of $L_{\pi/4}(\rho_n)$, and~\cite[Lemmas~5.18 and~5.19]{Pro25} at $t=\pi/4$ yield $\inf_{\Sigma_n}\ct_{\rho_n}\ge\alpha>0$, contradicting $\inf_{\Sigma_n}\ct_{\rho_n}\to 0$. This proves (1).

\emph{Step 2: Hausdorff convergence.} Fix a basepoint $y_0\in\widetilde C_\rho$, taking $y_0\in\Int(\widetilde C_\rho)$ when $[\rho_L]\neq[\rho_R]$ in $\Teich(S_g)$, and $y_0=I\in H_0=\widetilde C_\rho$ after conjugating so that $\widetilde C_\rho=H_0=\{\langle X,E_0\rangle_{2,2}=0\}$ when $[\rho_L]=[\rho_R]$ in $\Teich(S_g)$. When $[\rho_L]\neq[\rho_R]$, we have $y_0^*\cap\cl(\widetilde\Omega_\rho)=\emptyset$; when $[\rho_L]=[\rho_R]$, $\cl(\widetilde\Omega_\rho)\cap y_0^*=\{[E_0]\}=\partial_{\mathrm{past}}\widetilde\Omega_\rho$, whereas $\cl(K_+(\widetilde\Sigma_n))\subset\{\alpha\le\ct_{\rho_n}\le\pi/2\}$ stays bounded away from $[E_0]$ with $x_0\ge\sin\alpha>0$ in the limit. In both cases, $\cl(K_+(\widetilde\Sigma_n))$ lies in a fixed compact subset of the affine chart $\RP^3\setminus y_0^*$ for all large $n$. By Blaschke's selection theorem, after passing to a subsequence, $\cl(K_+(\widetilde\Sigma_n))$ converges in the Hausdorff metric on $\RP^3$ to a closed $\theta_\rho$-invariant convex set $\cl(K_+)\subset\cl(\widetilde\Omega_\rho)$ containing $\cl(\widetilde C_\rho)=\lim\cl(\widetilde C_{\rho_n})$. By~\cite[Lemma~5.11]{Pro25}, $\cl(K_+)$ lies in $\{\ct_\rho\ge\alpha\}$, and its past boundary $\widetilde\Sigma:=\partial_f K_+\cap\widetilde\Omega_\rho$ is a $\theta_\rho$-invariant future-convex spacelike Cauchy surface in $\{\alpha\le\ct_\rho\le\pi/2\}$ with $\cl(\widetilde\Sigma_n)\to\cl(\widetilde\Sigma)$. This proves (2).

At any $p_0\in\widetilde\Sigma$, center an affine Klein chart $D=B_{2r_0}(0)\subset B_{1/2}(0)$ at $p_0=I$ with supporting plane $\{z_3=0\}$. By Hausdorff convergence $\cl(\widetilde\Sigma_n)\to\cl(\widetilde\Sigma)$, for all large $n$ the surfaces $\widetilde\Sigma_n$ and $\widetilde\Sigma$ are convex graphs $z_3=f_n(z_1,z_2)$ and $z_3=f(z_1,z_2)$ over $\overline{B_{2r_0}(0)}$ with $f_n\to f$ uniformly. They are uniformly strictly spacelike on $\overline{B_{2r_0}(0)}$: otherwise supporting planes to $K_+(\widetilde\Sigma_n)$ at points $z_n\to z_*$ would subconverge to a non-spacelike supporting plane to $K_+$ at $(z_*,f(z_*))\in\widetilde\Sigma$, contradicting Lemma~\ref{lem:strict-sp}. Hence there exist constants $0<c_0\le C_0<\infty$ depending only on $D$ such that for all large $n$, all $z\in\overline{B_{2r_0}(0)}$, and all $p\in\partial f_n(z)\cup\partial f(z)$,
\begin{equation}\label{eq:unif-sp}
c_0\|v\|_\Euc\le\|v\|_{g_1(z,f_n(z),p)}\le C_0\|v\|_\Euc \qquad (v\in\R^2).
\end{equation}

\emph{Step 3: Semicontinuity of curve lengths.} For any Lipschitz curve $c\colon[a,b]\to B_{2r_0}(0)$, set $\gamma_n(t):=X(c(t),f_n(c(t)))\in\widetilde\Sigma_n$ and $\gamma(t):=X(c(t),f(c(t)))\in\widetilde\Sigma$. At $\Leb^1$-a.e.\ $t\in[a,b]$ where $c'(t)\neq 0$ and $(f\circ c)'(t)$ and all $(f_n\circ c)'(t)$ exist, uniform Lipschitzness of $f_n,f$ implies $(f_n(c(t+s))-f_n(c(t)))/s=(f_n(c(t)+sc'(t))-f_n(c(t)))/s+o(1)$ as $s\to 0$. As the convex $1$-variable functions $s\mapsto f_n(c(t)+sc'(t))$ converge pointwise to $s\mapsto f(c(t)+sc'(t))$, which is differentiable at $0$, monotonicity of convex difference quotients shows that $(f_n\circ c)'(t)\to(f\circ c)'(t)$ for a.e.\ $t$. Since $X(z,z_3)$ is smooth and $f_n(c(t))\to f(c(t))$, we have $\|\gamma_n'(t)\|_{\AdS^3}\to\|\gamma'(t)\|_{\AdS^3}$ a.e., dominated by $C_0\|c'(t)\|_\Euc\in L^1([a,b])$. Dominated convergence yields $\len_{\widetilde\Sigma_n}(\gamma_n)\to\len_{\widetilde\Sigma}(\gamma)$. Covering any Lipschitz curve in $\widetilde\Sigma$ by finitely many Klein charts and connecting endpoints by short segments controlled by~\eqref{eq:unif-sp}, we obtain
\begin{equation}\label{eq:dist-usc}
\limsup_{n\to\infty}d_{\widetilde\Sigma_n}(p_n,q_n)\le d_{\widetilde\Sigma}(p,q)
\qquad\text{whenever }p_n\to p,\ q_n\to q\text{ on }\widetilde\Sigma.
\end{equation}

For lower semicontinuity, let $\gamma_n\colon[0,1]\to\widetilde\Sigma_n$ be constant-speed Lipschitz curves, with $\|\gamma_n'(t)\|_{\AdS^3}=L_n\le L^*$ almost everywhere, converging uniformly in $\AdS^3$ to a Lipschitz curve $\gamma_\infty\colon[0,1]\to\widetilde\Sigma$. Pass to a subsequence so that the positive Radon measures $d\nu_n(t):=\|\gamma_n'(t)\|_{\AdS^3}\,dt$ converge weakly-* on $[0,1]$ to a finite Radon measure $\nu=g_\nu(t)\,dt+\nu^s$ ($\nu^s\ge 0$) with $\nu([0,1])=\liminf_n\len_{\widetilde\Sigma_n}(\gamma_n)$. Let $t_0\in(0,1)$ be a point (of full $\Leb^1$-measure by~\cite[Theorem~2.22]{AFP00}) that is both a Lebesgue point of $\nu$ and a differentiability point of $\gamma_\infty$, with $P_0:=\gamma_\infty(t_0)\in\widetilde\Sigma$ and $w:=\gamma_\infty'(t_0)\in T_{P_0}\SL_2(\R)$. If $w=0$, then $\|w\|_{\AdS^3}=0\le g_\nu(t_0)$. Assume $w\neq 0$. For every future unit timelike supporting normal $N$ to $\widetilde\Sigma$ at $P_0$, convexity implies $\langle\gamma_\infty(t_0+s),N\rangle_{2,2}\le 0=\langle P_0,N\rangle_{2,2}$ for small $s$ of both signs, so $\langle w,N\rangle_{2,2}=0$. Fix one supporting normal $N_0$ at $P_0$ and apply an ambient isometry sending $(P_0,N_0,w)\mapsto(I,E_0,\|w\|E_2)$. In the resulting affine Klein chart centered at $I$, $\widetilde\Sigma_n$ and $\widetilde\Sigma$ are uniformly strictly spacelike convex graphs $\tilde f_n\to\tilde f$ on $B_{r_1}(0)$ with $\tilde f(0)=0$. Since $\det g_1(0,0,q)=1-\|q\|_\Euc^2>0$ on compact $\partial\tilde f(0)$, upper semicontinuity of subdifferentials yields $\|q\|_\Euc\le 1-\tilde\eps<1$ for all $z\in B_{r_1}(0)$ and all $q\in\partial\tilde f_n(z)\cup\partial\tilde f(z)$ after shrinking $r_1>0$ and passing to sufficiently large $n$. At $z=0$, every supporting normal $N(q)=(E_0+q_1E_1+q_2E_2)/\sqrt{1-\|q\|_\Euc^2}$ ($q\in\partial\tilde f(0)$) satisfies $\langle w,N(q)\rangle_{2,2}=0$, so $q_2=0$ for every $q\in\partial\tilde f(0)$. Writing $\tilde c_n(t):=(z_1(\gamma_n(t)),z_2(\gamma_n(t)))$ and fixing $\eta\in(0,\sqrt{2\tilde\eps-\tilde\eps^2})$ and $r\in(0,r_*(\eta))$, choose $\delta_0>0$ small enough that $\tilde c_n([t_0-\delta_0,t_0+\delta_0])\subset B_r(0)$ for all large $n$. We take square roots in Lemma~\ref{lem:speed-lsc} and integrate over $[t_0-\delta_0,t_0+\delta_0]$; by weak-* upper semicontinuity on compact intervals we get
\begin{align*}
\nu([t_0-\delta_0,t_0+\delta_0])
&\ge\limsup_{n\to\infty}\nu_n([t_0-\delta_0,t_0+\delta_0]) \\
&\ge\sqrt{\frac{1-\eta^2/(2\tilde\eps-\tilde\eps^2)}{1+C_1r}}\,\bigl|(\tilde c_\infty(t_0+\delta_0))_2-(\tilde c_\infty(t_0-\delta_0))_2\bigr|.
\end{align*}
Dividing by $2\delta_0$ and letting $\delta_0\downarrow 0$ (where $(\tilde c_\infty'(t_0))_2=\|w\|$), then $r\downarrow 0$, and then $\eta\downarrow 0$, we obtain $g_\nu(t_0)\ge\|w\|=\|\gamma_\infty'(t_0)\|_{\AdS^3}$ for $\Leb^1$-a.e.\ $t_0\in(0,1)$. Integrating over $[0,1]$ shows that
\begin{equation}\label{eq:dist-lsc}
\len_{\widetilde\Sigma}(\gamma_\infty)\le\int_0^1 g_\nu(t)\,dt\le\nu([0,1])=\liminf_{n\to\infty}\len_{\widetilde\Sigma_n}(\gamma_n).
\end{equation}

\emph{Step 4: Equivariant homeomorphisms.} Let $\Phi\colon U\times\widetilde S\times[0,\pi/2]\to\SL_2(\R)$ be the map from Step~0, with $\rho_n\in U$ for large $n$. For each $x\in\widetilde S$ and each future-convex Cauchy surface $\widetilde\Sigma'$ trapped in $\{\alpha\le\ct_{\rho'}\le\pi/2\}$ ($\widetilde\Sigma_n$ for $\rho'=\rho_n$, and $\widetilde\Sigma$ for $\rho'=\rho$), the future timelike geodesic segment $r\in[\alpha/2,\pi/2]\mapsto\Phi(\rho',x,r)$ starts in the strict past of $\widetilde\Sigma'$ and ends in its weak future, so connectedness and achronality give a unique intersection time $r'(x)\in[\alpha,\pi/2]$. Set $\tilde\varphi_n(x):=\Phi(\rho_n,x,r_n(x))\in\widetilde\Sigma_n$ and $\tilde\varphi_\infty(x):=\Phi(\rho,x,r_\infty(x))\in\widetilde\Sigma$. By continuity of $\Phi$, Hausdorff convergence $\cl(\widetilde\Sigma_n)\to\cl(\widetilde\Sigma)$, and uniqueness of $r_\infty(x)$, the functions $r_n,r_\infty$ are continuous, $r_n\to r_\infty$ locally uniformly on $\widetilde S$, and $\tilde\varphi_n\to\tilde\varphi_\infty$ locally uniformly on $\widetilde S$.

To verify bijectivity of $\tilde\varphi'\colon\widetilde S\to\widetilde\Sigma'$, consider two cases. If $[\rho'_L]\neq[\rho'_R]$ in $\Teich(S_g)$, then as shown in Step~1, $\partial_f\widetilde C_{\rho'}$ is disjoint from $\partial_p\widetilde C_{\rho'}=L_{\pi/2}(\rho')$, so $r'(x)<\pi/2$ for all $x\in\widetilde S$. Since $\Phi(\rho',\cdot,\cdot)$ is injective on $\widetilde S\times(0,\pi/2)$ and every point of $\widetilde\Sigma'\subset\{0<\ct_{\rho'}<\pi/2\}$ lies on a unique $\ct_{\rho'}$-gradient line, $\tilde\varphi'\colon\widetilde S\to\widetilde\Sigma'$ is a continuous $\theta_{\rho'}$-equivariant bijection. If $[\rho'_L]=[\rho'_R]$ in $\Teich(S_g)$, then $\partial_{\mathrm{past}}\widetilde\Omega_{\rho'}=\{o'\}$ is a single point, so the radial timelike geodesics $r\in(0,\pi/2]\mapsto\cos(r)o'+\sin(r)v(\rho',x)$ are pairwise disjoint on all of $\widetilde S\times(0,\pi/2]$, and again $\tilde\varphi'\colon\widetilde S\to\widetilde\Sigma'$ is a continuous $\theta_{\rho'}$-equivariant bijection. In both cases, $\tilde\varphi_n$ and $\tilde\varphi_\infty$ descend to continuous bijections between compact Hausdorff surfaces and are therefore homeomorphisms. Lifting gives $\theta_{\rho_n}$-equivariant homeomorphisms $\widetilde\Psi_n:=\tilde\varphi_n\circ\tilde\varphi_\infty^{-1}\colon\widetilde\Sigma\to\widetilde\Sigma_n$ converging locally uniformly to $\id_{\widetilde\Sigma}$.

\emph{Step 5: Quotient metric convergence.} Choose a compact subset $C\subset\widetilde\Sigma$ projecting onto $\Sigma$ such that every pair $p,q\in\Sigma$ has lifts $x,y\in C$ with $d_\Sigma(p,q)=\tilde d_\Sigma(x,y)\le D_0:=\diam(\Sigma,d_\Sigma)+1$. Covering $C$ by finitely many Klein charts from Step~2 yields a compact neighborhood $N_1\subset\widetilde\Omega_\rho$ of $C$ and $\delta_1>0$ such that for all large $n$ and every $u\in\widetilde\Psi_n(C)$, every curve in $\widetilde\Sigma_n$ starting at $u$ of $\tilde d_{\Sigma_n}$-length at most $\delta_1$ stays inside $N_1$. By uniform strict spacelikeness on $N_1$, fixed compact sets $H_1,H_2\subset\Hy^2$ contain $G_{\widetilde\Sigma_n}^R(\widetilde\Psi_n(C))$ and $G_{\widetilde\Sigma_n}^R(\widetilde\Sigma_n\cap N_1)$ for all large $n$. By the Ehresmann--Thurston holonomy principle (or a smooth local trivialization over a neighborhood of $[\rho_L]\in\Teich(S_g)$), there exist equivariant diffeomorphisms $\tilde\phi_n\colon\Hy^2\to\Hy^2$ with $\tilde\phi_n\circ\rho_L(\mu)=\rho_{L,n}(\mu)\circ\tilde\phi_n$ and $\tilde\phi_n^{\pm 1}\to\id_{\Hy^2}$ uniformly on the compact set $H_1\cup H_2$. Thus $\rho_{L,n}(\mu)(H_1)\cap H_2\neq\emptyset$ implies $\rho_L(\mu)(\overline B_1(H_1))\cap\overline B_1(H_2)\neq\emptyset$ for $n\ge n_0$. Proper discontinuity of $\rho_L(\Gamma)$ on $\Hy^2$ implies that $F_1^*:=\{\mu\in\Gamma:\exists\,n\ge n_0,\ \theta_{\rho_n}(\mu)(\widetilde\Psi_n(C))\cap N_1\neq\emptyset\}$ is finite.

Subdividing any $\tilde d_{\Sigma_n}$-shortest path of length at most $2D_0$ from $\widetilde\Psi_n(x)$ ($x\in C$) to $\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y)$ ($y\in C$) into $N:=\lceil 2D_0/\delta_1\rceil$ arcs of length at most $\delta_1$ inductively restricts each step to $F_1^*$, so $\gamma$ belongs to the finite set $F_0:=(F_1^*)^{N+1}$. We now enlarge the bound so that it covers all of $F_0$ uniformly: set
\[
D_1:=\max\Bigl(2D_0,\ \max_{x,y\in C,\ \gamma\in F_0}d_{\widetilde\Sigma}(x,\theta_\rho(\gamma)y)+1\Bigr)<\infty,
\qquad
N'_1:=\lceil D_1/\delta_1\rceil,
\qquad
F'_0:=(F_1^*)^{N'_1+1},
\]
and choose a single compact neighborhood $K_1\subset\widetilde\Omega_\rho$ of $\bigcup_{\mu\in F'_0}\theta_\rho(\mu)N_1$. By~\eqref{eq:dist-usc}, for all large $n$ and all $(x,y,\gamma)\in C\times C\times F_0$, we have $d_{\widetilde\Sigma_n}(\widetilde\Psi_n(x),\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y))\le D_1$, so subdividing any $\tilde d_{\Sigma_n}$-shortest path $c_n$ from $\widetilde\Psi_n(x)$ to $\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y)$ into $N'_1$ arcs of length at most $\delta_1$ traps $c_n$ inside $K_1$.

On $C\times C\times F_0$, \eqref{eq:dist-usc} shows that $\limsup_n d_{\widetilde\Sigma_n}(\widetilde\Psi_n(x),\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y))\le d_{\widetilde\Sigma}(x,\theta_\rho(\gamma)y)$. Conversely, for any sequences $x_n\to x$ and $y_n\to y$ in $C$ and $\gamma\in F_0$, constant-speed shortest paths $c_n\colon[0,1]\to K_1\cap\widetilde\Sigma_n$ from $\widetilde\Psi_n(x_n)$ to $\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y_n)$ have $\tilde d_{\Sigma_n}$-length at most $D_1$; by~\eqref{eq:unif-sp} on a finite Klein-chart cover of $K_1$, they are uniformly Lipschitz with respect to a fixed ambient Riemannian metric on $K_1\subset\SL_2(\R)$. By Arzel\`a--Ascoli, $c_n$ subconverges uniformly to a Lipschitz curve $c_\infty\colon[0,1]\to\widetilde\Sigma$ from $x$ to $\theta_\rho(\gamma)y$, and~\eqref{eq:dist-lsc} implies $d_{\widetilde\Sigma}(x,\theta_\rho(\gamma)y)\le\len_{\widetilde\Sigma}(c_\infty)\le\liminf_n d_{\widetilde\Sigma_n}(\widetilde\Psi_n(x_n),\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y_n))$. Thus $d_{\widetilde\Sigma_n}(\widetilde\Psi_n(x),\theta_{\rho_n}(\gamma)\widetilde\Psi_n(y))\to d_{\widetilde\Sigma}(x,\theta_\rho(\gamma)y)$ uniformly on $C\times C\times F_0$. For large $n$, we have $d_{\Sigma_n}(\Psi_n(p),\Psi_n(q))\le d_{\widetilde\Sigma_n}(\widetilde\Psi_n(x),\widetilde\Psi_n(y))\to d_{\widetilde\Sigma}(x,y)\le D_0<2D_0$, so the minimum over $\gamma\in F_0$ realizes the quotient distance; taking this minimum proves $\sup_{p,q\in\Sigma}|d_{\Sigma_n}(\Psi_n(p),\Psi_n(q))-d_\Sigma(p,q)|\to 0$.

Finally, let $\iota_n\colon(S_g,d_n)\to(\Sigma_n,d_{\Sigma_n})$ be the marked orientation-preserving isometries, and set $\kappa_n:=\Psi_n^{-1}\circ\iota_n\colon S_g\to\Sigma$. Each $\kappa_n$ is isotopic to the marking and satisfies $|d_\Sigma(\kappa_n(x),\kappa_n(y))-d(x,y)|\to 0$ uniformly on $S_g\times S_g$; in particular, both $(\kappa_n)$ and $(\kappa_n^{-1})$ are uniformly equicontinuous. By Arzel\`a--Ascoli, $(\kappa_n)$ and $(\kappa_n^{-1})$ subconverge uniformly to an orientation-preserving isometry $\kappa\colon(S_g,d)\to(\Sigma,d_\Sigma)$ homotopic, and therefore isotopic by the Baer--Epstein theorem~\cite{FM12}, to the marking. This proves (3).
\end{proof}

\subsection{A uniform lower bound on the length spectrum}\label{sec:compact-len}

\begin{lemma}\label{lem:len-lb}
Let $d_n\to d$ be intrinsic length metrics on closed $S_g$ ($g\ge 2$) converging uniformly on $S_g\times S_g$ to a $\CAT(-1)$ metric $d$, and fix a reference hyperbolic metric $h_0\in\Teich(S_g)$. Then there exist constants $C_0>0$ and $n_0\in\N$ such that for all $n\ge n_0$ and every non-trivial $\gamma\in\Gamma=\pi_1(S_g)$,
\begin{equation}\label{eq:len-lb}
l_{h_0}(\gamma)\le C_0\,l_{d_n}(\gamma).
\end{equation}
\end{lemma}

\begin{proof}
Set $r_0:=\frac{1}{4}\sys(d)>0$, so every $d$-ball of radius less than $2r_0$ is contractible in $S_g$. Choose $n_0$ so that $\|d_n-d\|_\infty<r_0/8$ and $\sys(d_n)\ge 2r_0$ for all $n\ge n_0$. Cover compact $S_g$ by finitely many $d$-balls $B_d(p_j,r_0/4)$ ($j=1,\dots,M$). For each ordered pair $(i,j)$ with $d(p_i,p_j)<r_0$, let $\sigma_{ij}^d$ be the unique $d$-shortest geodesic from $p_i$ to $p_j$ inside the contractible ball $B_d(p_i,2r_0)$. Lifting $\sigma_{ij}^d$ to $\widetilde S$ and projecting the $\tilde h_0$-geodesic between its lifted endpoints determines the unique $h_0$-geodesic segment $\sigma_{ij}^{h_0}$ from $p_i$ to $p_j$ homotopic relative to endpoints to $\sigma_{ij}^d$. Define
\[
D_0:=\max\bigl\{\len_{h_0}(\sigma_{ij}^{h_0}):1\le i,j\le M,\ d(p_i,p_j)<r_0\bigr\}<\infty.
\]
Given $n\ge n_0$, a non-trivial $\gamma\in\Gamma$, and $\eps>0$, let $c$ be a loop freely homotopic to $\gamma$ of $d_n$-length $L:=\len_{d_n}(c)\le l_{d_n}(\gamma)+\eps$ (with $L\ge 2r_0$). Subdivide $c$ into $N:=\lceil 4L/r_0\rceil$ subarcs $[x_k,x_{k+1}]$ of $d_n$-length at most $r_0/4$ ($x_N=x_0$), and for each $k$ pick a center $p_{j_k}$ with $d(x_k,p_{j_k})<r_0/4$. Then
\[
d(p_{j_k},p_{j_{k+1}})\le d(p_{j_k},x_k)+d_n(x_k,x_{k+1})+\|d_n-d\|_\infty+d(x_{k+1},p_{j_{k+1}})<\tfrac{7}{8}r_0<r_0.
\]
Every point $z$ on $[x_k,x_{k+1}]$ satisfies $d(x_k,z)\le d_n(x_k,z)+\|d_n-d\|_\infty<\frac{3}{8}r_0$, and $\sigma_{j_k,j_{k+1}}^d$ has $d$-length less than $\frac{7}{8}r_0$ starting at $p_{j_k}$. Since $\frac{1}{4}r_0+\frac{7}{8}r_0=\frac{9}{8}r_0<2r_0$, the subarc $[x_k,x_{k+1}]$, the radial segments $[x_k,p_{j_k}]_d$ and $[p_{j_{k+1}},x_{k+1}]_d$, and $\sigma_{j_k,j_{k+1}}^d$ all lie inside the contractible ball $B_d(x_k,2r_0)$. Hence $[x_k,x_{k+1}]$ is homotopic relative to endpoints to $[x_k,p_{j_k}]_d*\sigma_{j_k,j_{k+1}}^d*[p_{j_{k+1}},x_{k+1}]_d$, and therefore to $[x_k,p_{j_k}]_d*\sigma_{j_k,j_{k+1}}^{h_0}*[p_{j_{k+1}},x_{k+1}]_d$. When we concatenate over $k=0,\dots,N-1$, the radial spurs cancel and we obtain a loop freely homotopic to $\gamma$ of $h_0$-length at most $ND_0\le(4L/r_0+1)D_0\le(5D_0/r_0)L$, using $L\ge 2r_0$. Letting $\eps\downarrow 0$ and setting $C_0:=5D_0/r_0$ proves~\eqref{eq:len-lb}.
\end{proof}

\subsection{Smooth approximation}\label{sec:compact-approx}

\begin{lemma}\label{lem:smooth-approx}
Every $\CAT(-1)$ length metric $d$ on the closed oriented smooth surface $S_g$ ($g\ge 2$) is the marked uniform limit $\sup_{x,y\in S_g}|d_n(x,y)-d(x,y)|\to 0$ of smooth Riemannian metrics $d_n$ on the fixed smooth structure of $S_g$ with Gaussian curvature $K_{d_n}<-1$.
\end{lemma}

\begin{proof}
By Labeni~\cite[Theorems~4.2 and~5.9, Lemma~5.10, and Fact~5.15]{Lab22}, triangulating $(S_g,d)$ into simple geodesic triangles of diameter less than $\eps$ and replacing each triangle by its hyperbolic comparison triangle gives a hyperbolic cone-surface $(\bar S_\eps,\bar d_\eps)$ with cone angles at least $2\pi$ at every vertex and an orientation-preserving homeomorphism $h_\eps\colon S_g\to\bar S_\eps$ such that $d_\eps^{(1)}:=h_\eps^*\bar d_\eps$ satisfies $-2\eps\le d_\eps^{(1)}(x,y)-d(x,y)\le 2\eps-2\pi\chi(S_g)\sinh\eps$ on $S_g\times S_g$.

Any vertex of $(\bar S_\eps,\bar d_\eps)$ with cone angle $2\pi$ is already a smooth hyperbolic point ($K=-1$). Smoothing each genuine cone point (cone angle exceeding $2\pi$) inside a disjoint small disk $U_p$ by smooth convex graphs in $\AdS^3$ matching the cone outside $U_p$~\cite[Proposition~5.16]{Lab22} gives smooth Riemannian metrics $\tilde g_{\eps,k}$ of curvature $K_{\tilde g_{\eps,k}}\le -1$ on $\bar S_\eps$ and orientation-preserving homeomorphisms $f_{\eps,k}\colon\bar S_\eps\to\bar S_\eps$ (equal to the identity outside $\bigcup_p U_p$) whose pulled-back distances converge uniformly to $\bar d_\eps$ as $k\to\infty$. Scaling by constants $\lambda_k\in(0,1)$ with $\lambda_k\uparrow 1$, we obtain smooth Riemannian metrics $g_{\eps,k}:=\lambda_k\tilde g_{\eps,k}$ on $\bar S_\eps$ with strictly negative curvature
\[
K_{g_{\eps,k}}=\frac{1}{\lambda_k}K_{\tilde g_{\eps,k}}\le -\frac{1}{\lambda_k}<-1
\]
whose induced distances $d_{g_{\eps,k}}=\sqrt{\lambda_k}\,d_{\tilde g_{\eps,k}}$ still converge uniformly to $\bar d_\eps$.

Since $f_{\eps,k}\circ h_\eps\colon S_g\to\bar S_\eps$ is an orientation-preserving homeomorphism between closed oriented smooth surfaces, Munkres' approximation theorem~\cite{Mun60} gives an orientation-preserving diffeomorphism $\varphi_{\eps,k}\colon S_g\to\bar S_\eps$ with $\sup_{x\in S_g}d_{g_{\eps,k}}(\varphi_{\eps,k}(x),(f_{\eps,k}\circ h_\eps)(x))<1/k$. Pulling back $g_{\eps,k}$ by $\varphi_{\eps,k}$ yields smooth Riemannian metrics on the fixed smooth structure of $S_g$ with $K<-1$ whose induced distances converge uniformly to $d_\eps^{(1)}$ as $k\to\infty$. Extracting a diagonal sequence completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main1}}\label{sec:compact-thm1}

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
\emph{Part~(1).} Uniqueness is Theorem~\ref{thm:rigidity}. For existence, fix $\rho_L\in\Teich(S_g)$ and a $\CAT(-1)$ length metric $d$ on $S_g$, and choose smooth $K<-1$ approximations $d_n\to d$ uniformly on $S_g\times S_g$ by Lemma~\ref{lem:smooth-approx}. Let $r\colon S_g\to S_g$ be the orientation-reversing involutive diffeomorphism from Section~\ref{sec:compact-sym}. For each $n$, Tamburelli's smooth existence theorem~\cite[Proposition~6.1]{Tam18} applied to $(r^*\rho_L,r^*d_n)$ yields a GHMC spacetime $\Omega(r^*\rho_L,\rho'_{R,n})$ containing a smooth past-convex spacelike Cauchy surface $\Sigma'_n$ marked isometric to $(S_g,r^*d_n)$. Applying the isometry $\sigma(X)=RXR$ from Table~\ref{tab:sym} and precomposing with $\tilde r$ gives a smooth future-convex spacelike Cauchy surface $\Sigma_n\subset\Omega(\rho_L,\rho_{R,n})$ with $\rho_{R,n}:=r^*\rho'_{R,n}$, marked isometric to $(S_g,d_n)$.

Let $m_{f,n}\in\Teich(S_g)$ and $\lambda_{f,n}\in\ML(S_g)$ be the induced hyperbolic metric and measured bending lamination on $\partial_f C(\Omega(\rho_L,\rho_{R,n}))$. By the Busemann--Feller inequality~\cite[Lemma~5.5]{Pro25} and Lemma~\ref{lem:len-lb}, for all $n\ge n_0$ and all non-trivial $\gamma\in\Gamma$,
\[
l_{h_0}(\gamma)\le C_0\,l_{d_n}(\gamma)\le C_0\,l_{m_{f,n}}(\gamma).
\]
Hence Thurston's asymmetric distance satisfies $d_\Th(h_0,m_{f,n}):=\sup_{\gamma\neq 1}\ln(l_{h_0}(\gamma)/l_{m_{f,n}}(\gamma))\le\ln C_0$, which keeps $\{m_{f,n}\}$ in a compact subset of $\Teich(S_g)$~\cite{PT07,Thu98,Tam18} (see~\cite[Lemma~5.11]{Tam18}). By Mess's earthquake relations~\cite{Mes07}, $\rho_L=E^l_{\lambda_{f,n}}(m_{f,n})$ and $\rho_{R,n}=E^r_{\lambda_{f,n}}(m_{f,n})$; these $E^l/E^r$ signs are fixed by our Sections~\ref{sec:klein-sl2}--\ref{sec:klein-mc} conventions, since~\eqref{eq:gauss-deriv} gives $(G^R)^*g_{\Hy^2}=I((\id+JA)\cdot,(\id+JA)\cdot)$ with $A\ge 0$. By Bonsante and Schlenker~\cite[Lemma~7.1]{BS09} (also~\cite[Lemma~6.2]{Tam18}), every simple closed curve $\gamma$ satisfies $\lambda_{f,n}(\gamma)\le l_{m_{f,n}}(\gamma)+l_{\rho_L}(\gamma)$, which is uniformly bounded because $\{m_{f,n}\}$ is precompact and $\rho_L$ is fixed. Thus $\{\lambda_{f,n}\}$ is precompact in $\ML(S_g)$, and by continuity of $E^r\colon\Teich(S_g)\times\ML(S_g)\to\Teich(S_g)$, a subsequence satisfies $\rho_{R,n}\to\rho_R\in\Teich(S_g)$. If we lift $\rho_{R,n}\to\rho_R$ in $\SL_2(\R)$ and apply Proposition~\ref{prop:compact}, we obtain a future-convex spacelike Cauchy surface $\Sigma\subset\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d)$.

\emph{Part~(2).} To prove continuity of $\Psi_d^+\colon\Teich(S_g)\to\Teich(S_g)$, let $\rho_{L,n}\to\rho_L$ in $\Teich(S_g)$, set $\rho_{R,n}:=\Psi_d^+(\rho_{L,n})$, and let $\Sigma_n\subset\Omega(\rho_{L,n},\rho_{R,n})$ be the unique future-convex realization of $(S_g,d)$. Repeating the argument of Part~(1) that confines the right holonomies to a compact set, with the constant metric sequence $d_n=d$ and the precompact sequence $\{\rho_{L,n}\}$, shows that $\{\rho_{R,n}\}$ lies in a compact subset of $\Teich(S_g)$. By Proposition~\ref{prop:compact}, every convergent subsequence $\rho_{R,n_k}\to\rho_R^*\in\Teich(S_g)$ yields a future-convex spacelike Cauchy surface $\Sigma^*\subset\Omega(\rho_L,\rho_R^*)$ marked isometric to $(S_g,d)$, so $\rho_R^*=\Psi_d^+(\rho_L)$ by Theorem~\ref{thm:rigidity}. Hence $\rho_{R,n}\to\Psi_d^+(\rho_L)$, and $\Psi_d^+$ is continuous for every $\CAT(-1)$ metric $d$.

Let $\Psi_d^-\colon\Teich(S_g)\to\Teich(S_g)$ denote the past-convex realization map sending $\rho_L\mapsto\rho_R$ so that $\Omega(\rho_L,\rho_R)$ contains a past-convex Cauchy surface marked isometric to $(S_g,d)$. By Table~\ref{tab:sym}, applying $\iota(X)=X^{-1}$ sends a future-convex realization $\varphi\colon(\widetilde S,\tilde d)\to\widetilde\Omega(\rho_L,\rho_R)$ to a past-convex orientation-preserving realization $\iota\circ\varphi\colon(\widetilde S,\tilde d)\to\widetilde\Omega(\rho_R,\rho_L)$ of the same marked metric $(S_g,d)$. Uniqueness therefore gives $\Psi_d^-(\Psi_d^+(\rho_L))=\rho_L$ and symmetrically $\Psi_d^+(\Psi_d^-(\rho_L))=\rho_L$. Similarly, applying $(\sigma\circ\iota)(X)=RX^{-1}R$ composed with $\tilde r$ sends $\varphi$ to a future-convex orientation-preserving realization $(\sigma\circ\iota)\circ\varphi\circ\tilde r$ of $(S_g,r^*d)$ in $\Omega(r^*\rho_R,r^*\rho_L)$, so $\Psi_{r^*d}^+(r^*\rho_R)=r^*\rho_L$ and hence
\begin{equation}\label{eq:psi-inv}
\bigl(\Psi_d^+\bigr)^{-1}=\Psi_d^-=r^*\circ\Psi_{r^*d}^+\circ r^*.
\end{equation}
Since both $r^*$ and $\Psi_{r^*d}^+$ are continuous, $(\Psi_d^+)^{-1}$ is continuous and $\Psi_d^+\colon\Teich(S_g)\to\Teich(S_g)$ is a global homeomorphism.

\emph{Part~(3).} Fix an unmarked hyperbolic metric $h_L$ and an unmarked $\CAT(-1)$ metric $d$ on $S_g$. To verify that $\Isom^\pm(S_g,d)$ injects into $\Mod^\pm(S_g)$ (the same proof applies to $h_L$), pick $h_0\in\Teich(S_g)$ and let $\varphi\colon(\widetilde S,\tilde d)\to\widetilde\Omega(\rho_{h_0},\rho_R)$ be the realization from Part~(1). If $\psi\in\Isom^\pm(S_g,d)$ is homotopic to $\id_{S_g}$, then $\psi$ is orientation-preserving and lifting a homotopy $\id_{S_g}\simeq\psi$ yields a $\Gamma$-equivariant isometry $\tilde\psi\colon(\widetilde S,\tilde d)\to(\widetilde S,\tilde d)$. Then $\varphi\circ\tilde\psi$ is another marked $(\rho_{h_0},\rho_R)$-equivariant realization of $(\widetilde S,\tilde d)$. Theorem~\ref{thm:rigidity} (with the same $\rho_{h_0}$ and $\rho_R$) implies $\varphi\circ\tilde\psi=\varphi$ in $\AdS^3=\PSL_2(\R)$, so $\tilde\psi=\id_{\widetilde S}$ and $\psi=\id_{S_g}$.

Choosing an orientation-preserving homotopy class $[f]\colon(S_g,d)\to(S_g,h_L)$ fixes a pair of markings of $(h_L,d)$ up to the simultaneous diagonal action of $\Mod^+(S_g)$, and by Part~(1) determines a unique $\Isom_0(\AdS^3)$-equivalence class of oriented unmarked realization pair $(\Omega,\Sigma)$ with left metric $h_L$ and future-convex Cauchy surface $\Sigma$ isometric to $(S_g,d)$ in the class $[f]$. Two classes $[f],[f']\in\Mod^+(S_g)$ determine the same $\Isom_0(\AdS^3)$-class if and only if $[f']=[\phi\circ f\circ\psi]$ for some $\phi\in\Isom^+(S_g,h_L)$ and $\psi\in\Isom^+(S_g,d)$, since composing markings with self-isometries preserves $(\Omega,\Sigma)$ and conversely any ambient isometry in $\Isom_0(\AdS^3)$ intertwining two realizations induces orientation-preserving self-isometries intertwining their markings. Thus oriented unmarked realization pairs $(\Omega,\Sigma)$ up to $\Isom_0(\AdS^3)$ correspond bijectively to $\Isom^+(S_g,h_L)\backslash\Mod^+(S_g)/\Isom^+(S_g,d)$.
\end{proof}

\begin{remark*}
In Part~(2), $\Psi_d^-$ does not equal $\Psi_d^+$ in general: for a hyperbolic metric $m\in\Teich(S_g)$, $\Psi_m^+(E^l_\lambda(m))=E^r_\lambda(m)$ whereas $\Psi_m^-(E^r_\lambda(m))=E^l_\lambda(m)$. In Part~(3), the time-preserving orientation-reversing component $\sigma\circ\iota$ of $\Isom(\AdS^3)$ swaps the left and right holonomy factors, so $\Isom_0(\AdS^3)$ is precisely the subgroup preserving both time orientation and the left holonomy factor.
\end{remark*}

\subsection{Proof of Theorem~\ref{thm:main2}}\label{sec:compact-thm2}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
Given $\CAT(-1)$ length metrics $d_+,d_-$ on $S_g$, choose smooth $K<-1$ approximations $d_{+,n}\to d_+$ and $d_{-,n}\to d_-$ uniformly on $S_g\times S_g$ by Lemma~\ref{lem:smooth-approx}. By Tamburelli~\cite[Theorem~3.2 and Corollary~3.3]{Tam18}, for each $n$ there exists a marked GHMC spacetime $\Omega_n=\Omega(\rho_{L,n},\rho_{R,n})$ containing a smooth future-convex Cauchy surface $\Sigma_{+,n}$ marked isometric to $(S_g,d_{+,n})$ and a smooth past-convex Cauchy surface $\Sigma_{-,n}$ marked isometric to $(S_g,d_{-,n})$.

Let $(m_{f,n},\lambda_{f,n})$ and $(m_{p,n},\lambda_{p,n})$ be the induced hyperbolic metrics and measured bending laminations on $\partial_f C(\Omega_n)$ and $\partial_p C(\Omega_n)$. Applying~\cite[Lemma~5.5]{Pro25} (and its past-convex version by $\sigma$) together with Lemma~\ref{lem:len-lb} to $d_{+,n}$ and $d_{-,n}$ gives $l_{h_0}(\gamma)\le C_+ l_{m_{f,n}}(\gamma)$ and $l_{h_0}(\gamma)\le C_- l_{m_{p,n}}(\gamma)$ for all $n\ge n_0$ and all non-trivial $\gamma\in\Gamma$. As in the proof of Theorem~\ref{thm:main1}(1), \cite{PT07,Thu98} and~\cite[Lemma~5.11]{Tam18} imply that both $\{m_{f,n}\}$ and $\{m_{p,n}\}$ lie in a compact subset $K\subset\Teich(S_g)$. Hence there is a uniform constant $C_K>1$ such that $l_{m_{p,n}}(\lambda)/l_{m_{f,n}}(\lambda)\le C_K$ for every $\lambda\in\ML(S_g)$ and all $n$. Applying Diallo's lemma~\cite[Proposition~5]{Dia13} (also~\cite[Lemma~5.12]{Tam18}) on the past-convex boundary $(m_{p,n},\lambda_{p,n})$ with $\eps:=1/(2C_K)>0$ gives $A>0$ such that $l_{m_{p,n}}(\lambda_{p,n})\ge A$ implies $l_{m_{f,n}}(\lambda_{p,n})\le\eps\,l_{m_{p,n}}(\lambda_{p,n})$, contradicting $l_{m_{p,n}}(\lambda_{p,n})/l_{m_{f,n}}(\lambda_{p,n})\le C_K$. Thus $l_{m_{p,n}}(\lambda_{p,n})<A$ for all $n$, so $\{\lambda_{p,n}\}$ is precompact in $\ML(S_g)$. By Mess's earthquake relations on $\partial_p C(\Omega_n)$ (obtained from $\partial_f C$ using $\iota$), we have $\rho_{L,n}=E^r_{\lambda_{p,n}}(m_{p,n})$ and $\rho_{R,n}=E^l_{\lambda_{p,n}}(m_{p,n})$. Continuity of the earthquake maps yields a subsequence with $(\rho_{L,n},\rho_{R,n})\to(\rho_L,\rho_R)\in\Teich(S_g)\times\Teich(S_g)$.

We apply Proposition~\ref{prop:compact} to $\Sigma_{+,n}\subset\Omega(\rho_{L,n},\rho_{R,n})$ and get a future-convex spacelike Cauchy surface $\Sigma_+\subset\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d_+)$. Applying Proposition~\ref{prop:compact} simultaneously to the future-convex surfaces $\sigma(\Sigma_{-,n})\subset\Omega(r^*\rho_{L,n},r^*\rho_{R,n})$ (with marked metrics $r^*d_{-,n}\to r^*d_-$) and pulling back by $\sigma$, we obtain a past-convex spacelike Cauchy surface $\Sigma_-\subset\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d_-)$.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:prosanov}}\label{sec:compact-cor1}

\begin{proof}[Proof of Corollary~\ref{cor:prosanov}]
Fix a finite non-empty set $V\subset S_g$ and $\rho_L\in\Teich(S_g)$. In Prosanov's notation~\cite[\S3.4.5]{Pro25}, elements of $\mathcal{P}_-^s$ are pairs $(\rho_R,f)$ with $\rho_R\in\Teich(S_g)$ and $f\colon V\to\Omega(\rho_L,\rho_R)$ in strictly convex position, determining a future-convex bent Cauchy surface $\Sigma(f)\subset\Omega(\rho_L,\rho_R)$. Suppose $(\rho_{R,1},f_1),(\rho_{R,2},f_2)\in\mathcal{P}_-^s$ satisfy $I_-^s(\rho_{R,1},f_1)=I_-^s(\rho_{R,2},f_2)=[d]\in\mathcal{D}_-^s$. By the definition of $\mathcal{D}_-^s$~\cite[\S3.2 and \S3.4.5]{Pro25}, there exist marking homeomorphisms $\zeta_i\colon\Sigma(f_i)\to S_g$ with $\zeta_i\circ f_i=\id_V$ and an orientation-preserving homeomorphism $h$ isotopic to $\id_{S_g}$ with $h|_V=\id_V$ such that $\zeta_2^{-1}\circ h\circ\zeta_1\colon(\Sigma(f_1),d_1)\to(\Sigma(f_2),d_2)$ is a marked orientation-preserving isometry sending $f_1(v)\mapsto f_2(v)$ for every $v\in V$. Lifting $\zeta_1^{-1}$ and $\zeta_2^{-1}\circ h$ to $\Gamma$-equivariant isometric embeddings $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\SL_2(\R)$ of the globally $\CAT(-1)$ universal cover $(\widetilde S,\tilde d)$ (every cone angle at $V$ exceeds $2\pi$), Theorem~\ref{thm:rigidity} yields a constant $R_0\in\SL_2(\R)$ such that $\rho_{R,2}(\gamma)=R_0^{-1}\rho_{R,1}(\gamma)R_0$ for all $\gamma\in\Gamma$ and $\varphi_2(x)=\varphi_1(x)R_0$ for all $x\in\widetilde S$. Under the marked ambient isometry $(I,R_0^{-1})\colon\Omega(\rho_L,\rho_{R,1})\to\Omega(\rho_L,\rho_{R,2})$, projecting $\varphi_2(\tilde v)=\varphi_1(\tilde v)R_0$ at a lift $\tilde v\in\widetilde S$ of each $v\in V$ shows that $f_2(v)=(\zeta_2^{-1}\circ h)(v)=f_1(v)$ for every $v\in V$. Hence $(\rho_{R,1},f_1)=(\rho_{R,2},f_2)$ in $\mathcal{P}_-^s$, so $I_-^s$ is injective. The same argument proves injectivity of $I_-\colon\mathcal{P}_-^c\to\mathcal{D}_-^c$, even when $2\pi$-angle vertices are permitted.

By~\cite[Lemma~3.33, Theorem~AdS1, and Lemma~AdS2]{Pro25}, $I_-^s\colon\mathcal{P}_-^s\to\mathcal{D}_-^s$ is continuous, surjective, and proper: in Prosanov's blow-up $I_\vee^s\colon\mathcal{P}_\vee^s\to\mathcal{D}_\vee^s$, we have $(I_\vee^s)^{-1}(\mathcal{D}_-^s)=\mathcal{P}_-^s$, so properness of $I_\vee^s$ restricts to properness of $I_-^s$. A continuous proper bijection between topological manifolds of the same dimension $6g-6+3|V|$ is a global homeomorphism.

Finally, if $\Sigma\subset\Omega(\rho_L,\rho_R)$ is any future-convex spacelike Cauchy surface marked isometric to a concave hyperbolic cone-metric $d\in\mathcal{D}_-^s$, let $(\rho'_R,f):=(I_-^s)^{-1}(d)\in\mathcal{P}_-^s$ be its bent realization from~\cite[Theorem~AdS1]{Pro25}. By Theorem~\ref{thm:rigidity}, $\rho_R=\rho'_R$ and $\Sigma=\Sigma(f)$ inside $\Omega(\rho_L,\rho_R)$, so $\Sigma$ is bent with vertex set $V$.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:dual}}\label{sec:compact-cor2}

\begin{proof}[Proof of Corollary~\ref{cor:dual}]
Fix $\rho_L\in\Teich(S_g)$ and a $\CAT(-1)$ length metric $d^*$ on $S_g$.

\emph{Part~(1).} By Theorem~\ref{thm:main1}(1) in its past-convex form ($\Psi_{d^*}^-=r^*\circ\Psi_{r^*d^*}^+\circ r^*$) applied to $(\rho_L,d^*)$, we obtain a unique right holonomy $\rho_R\in\Teich(S_g)$ and a unique past-convex spacelike Cauchy surface $\Sigma^*\subset\Omega(\rho_L,\rho_R)$ marked isometric to $(S_g,d^*)$. Define its full closed past in $\cl(\widetilde\Omega_\rho)$ by
\[
K_-^\full(\widetilde\Sigma^*):=\cl\bigl(I^-(\widetilde\Sigma^*)\cap\widetilde\Omega_\rho\bigr)\subset\cl(\widetilde\Omega_\rho),
\]
which contains $\cl(\widetilde C_\rho)$ and has future boundary $\widetilde\Sigma^*\cup\Lambda_\rho$ and past boundary $\partial^-\cl(\widetilde\Omega_\rho)\supset\partial_{\mathrm{past}}\widetilde\Omega_\rho$. Set $K:=(K_-^\full(\widetilde\Sigma^*))^*$ and $A:=\cl(I^-(\partial_p\widetilde C_\rho)\cap\widetilde\Omega_\rho)$. Since $A$ is the closed convex hull of $\cl(\widetilde C_\rho)\cup\partial_{\mathrm{past}}\widetilde\Omega_\rho$ and $(\partial_{\mathrm{past}}\widetilde\Omega_\rho)^*$ cuts out the closed past of $\partial_p\widetilde C_\rho$, we have $A^*=A$. From $A\subset K_-^\full(\widetilde\Sigma^*)\subset\cl(\widetilde\Omega_\rho)$, Lemma~\ref{lem:polar}(1) and bipolarity imply $\cl(\widetilde C_\rho)\subset K\subset A$, $K^*=K_-^\full(\widetilde\Sigma^*)$, $\partial_p(K^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*$, and future boundary of $K$ equal to $\partial_p\widetilde C_\rho$, while $\partial_f K\subset\widetilde\Omega_\rho\cup\partial^-\cl(\widetilde\Omega_\rho)$ has spacelike part $(\widetilde\Sigma^*)^*\subset\widetilde\Omega_\rho\cup\partial_{\mathrm{past}}\widetilde\Omega_\rho$.

For uniqueness, suppose $(\rho'_R,K')$ is another pair with $\cl(\widetilde C_{\rho'})\subset K'\subset\cl(\widetilde\Omega_{\rho'})$, future boundary $\partial_p\widetilde C_{\rho'}$, and $\partial_p((K')^*)\cap\widetilde\Omega_{\rho'}$ a past-convex Cauchy surface marked isometric to $(S_g,d^*)$. Applying Theorem~\ref{thm:rigidity} through $\sigma$ shows that $\rho'_R=\rho_R$ and $\partial_p((K')^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*$. Since $K'$ has future boundary $\partial_p\widetilde C_\rho$, we have $K'\subset A$, so $A=A^*\subset(K')^*$; thus $\partial_{\mathrm{past}}\widetilde\Omega_\rho\cup\Lambda_\rho\subset(K')^*$ and hence $K_-^\full(\widetilde\Sigma^*)\subset(K')^*$. On the other hand, $\partial_p((K')^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*$ implies $(K')^*\cap\widetilde\Omega_\rho\subset K_-^\full(\widetilde\Sigma^*)$. Moreover, $(K')^*$ contains no point $w\in\partial^+\cl(\widetilde\Omega_\rho)\setminus K_-^\full(\widetilde\Sigma^*)$: picking any $z\in\widetilde C_\rho\subset(K')^*\cap\widetilde\Omega_\rho$, convexity puts the open segment $(z,w)$ inside $(K')^*\cap\widetilde\Omega_\rho$, and because $K_-^\full(\widetilde\Sigma^*)$ is closed, points of $(z,w)$ near $w$ would lie in $I^+(\widetilde\Sigma^*)\cap\widetilde\Omega_\rho$, contradicting $\partial_p((K')^*)\cap\widetilde\Omega_\rho=\widetilde\Sigma^*$. Therefore $(K')^*=K_-^\full(\widetilde\Sigma^*)=K^*$, and bipolarity implies $K'=K$.

\emph{Part~(2).} By Lemma~\ref{lem:polar}(3), $\partial_f K\cap\AdS^3=(\widetilde\Sigma^*)^*$ is a future-convex spacelike Cauchy surface strictly inside $\widetilde\Omega_\rho$ (descending to $\Sigma\subset\Omega(\rho_L,\rho_R)\setminus C(\Omega)$ with $(\Sigma^*)^*=\Sigma$) if and only if $\widetilde\Sigma^*\cap\widetilde C_\rho=\emptyset$, or equivalently $\Sigma^*$ contains no complete ambient spacelike geodesic of $\AdS^3$. We treat (a)--(c), and then the converse.
\begin{itemize}
\item[(a)] If $d^*$ is smooth with $K^*<-1$, then by~\cite[Proposition~6.1]{Tam18}, \cite{CS25}, and Theorem~\ref{thm:rigidity}, the unique realization $\Sigma^*$ is smooth and strictly past-convex ($\II^*<0$), so it contains no ambient geodesic segment. Hence $\Sigma^*\cap C(\Omega)=\emptyset$, and $\Sigma=(\Sigma^*)^*\subset\Omega$ is smooth and strictly future-convex with $I_{\Sigma^*}=\III_\Sigma$ by Lemma~\ref{lem:polar}(2).
\item[(b)] By definition~\cite[\S3.4.5]{Pro25}, $\Sigma^*$ is strictly polyhedral if and only if $d_{\mathrm{timelike}}(\Sigma^*,\partial_p C(\Omega))>0$, which implies $\Sigma^*\cap C(\Omega)=\emptyset$. Since $\Sigma^*$ has finitely many $\Gamma$-orbits of vertices and compact polygonal faces disjoint from $C(\Omega)$, projective duality exchanges compact faces of $\Sigma^*$ with discrete vertices of $\Sigma$ and locally finite vertices of $\Sigma^*$ with compact polygonal faces of $\Sigma$; compactness of $\Sigma\subset\Omega\setminus C(\Omega)$ gives $d_{\mathrm{timelike}}(\Sigma,\partial_f C(\Omega))>0$, so $\Sigma$ is strictly polyhedral.
\item[(c)] When $\rho_R=\rho_L$ in $\Teich(S_g)$, after conjugating so that $\widetilde C_\rho=H_0$, the convex core is a single totally geodesic spacelike plane. If $p\in\widetilde\Sigma^*\cap H_0$, any supporting plane $\Pi$ to $K_-^\full(\widetilde\Sigma^*)$ at $p$ contains $p\in H_0$ and has $H_0\subset K_-^\full(\widetilde\Sigma^*)$ on its closed past side, so $\Pi=H_0$ and $\widetilde\Sigma^*=H_0$, contradicting $K^*\not\equiv -1$. Thus $\Sigma^*\cap C(\Omega)=\emptyset$.
\end{itemize}
Conversely, a future-convex Cauchy surface $\Sigma'\subset\Omega(\rho_L,\rho'_R)$ realizes the dual metric $d^*$ if and only if its polar dual $(\Sigma')^*$ is a past-convex spacelike Cauchy surface strictly inside $\Omega(\rho_L,\rho'_R)$ marked isometric to $(S_g,d^*)$. Whenever $\Sigma^*$ meets $\partial_p C(\Omega)$, Lemma~\ref{lem:polar}(3) implies $(\widetilde\Sigma^*)^*\cap\partial_{\mathrm{past}}\widetilde\Omega_\rho\neq\emptyset$. Any future-convex Cauchy surface $\Sigma'\subset\Omega(\rho_L,\rho'_R)$ with $(\Sigma')^*\subset\Omega(\rho_L,\rho'_R)$ marked isometric to $(S_g,d^*)$ would satisfy $\rho'_R=\rho_R$ and $(\Sigma')^*=\Sigma^*$ by past-convex uniqueness, and hence $\Sigma'=((\Sigma')^*)^*=(\Sigma^*)^*$ by Lemma~\ref{lem:polar}(3), contradicting $\Sigma'\subset\Omega(\rho_L,\rho_R)$.
\end{proof}
\space
\section{Smooth and hyperbolic surfaces}\label{sec:smooth}

When the two future-convex spacelike Cauchy surfaces $\Sigma_1\subset\Omega(\rho_L,\rho_{R,1})$ and $\Sigma_2\subset\Omega(\rho_L,\rho_{R,2})$ are smooth of Gaussian curvature $K_d\le -1$, the rigidity argument of Sections~\ref{sec:div} and~\ref{sec:ext} can be carried out with classical calculus in place of $\BV$ theory and Klein charts, and, in contrast with~\cite{CS25}, without an elliptic equation or a continuity method:
\begin{enumerate}[label=(\arabic*)]
\item Lift $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\SL_2(\R)$ compatibly with $\rho_L$ as in~\eqref{eq:sl2-equiv}, and form the smooth $\Gamma$-invariant $1$-forms $\omega_{12}:=-\langle\alpha_1,G_2^R\rangle_{\sltwo}$, $\omega_{21}:=-\langle\alpha_2,G_1^R\rangle_{\sltwo}$, and $\omega:=\omega_{12}+\omega_{21}$ on $(S_g,d)$.
\item By the divergence theorem on closed $(S_g,d)$ and~\eqref{eq:gauss-deriv},
\begin{align*}
0&=\int_{S_g}\Div_d(\omega^\sharp)\,dA_d \\
&=\int_{S_g}\Bigl[(H_1+H_2)\cosh\delta-\tr_d\langle\alpha_1,\alpha_2\circ A_2\rangle_{\sltwo}-\tr_d\langle\alpha_2,\alpha_1\circ A_1\rangle_{\sltwo}\Bigr]\,dA_d\ge 0,
\end{align*}
because the Lie-bracket terms $C_{12}=-C_{21}=(\cosh\delta+1)\sin(\alpha-\beta)$ cancel. The non-negative integrand therefore vanishes at every point of $S_g$, which implies as in Proposition~\ref{prop:nu-decomp}(3) that the shape-operator term $\kappa_{2,1}\langle u_2,v_1\rangle_{\sltwo}-\kappa_{2,2}\langle u_1,v_2\rangle_{\sltwo}$ in $-d\omega_{12}$ vanishes on all of $S_g$.
\item By Stokes' theorem on closed $S_g$, \eqref{eq:mc}, and~\eqref{eq:gauss-deriv},
\[
0=-\int_{S_g}d\omega_{12}
=\int_{S_g}\Bigl[(\cosh\delta-1)+(\cosh\delta+1)\bigl(1-\cos(\alpha-\beta)\bigr)\Bigr]\,dA_d\ge 0.
\]
Hence $\delta=0$ and $\alpha-\beta\equiv 0\pmod{2\pi}$ on all of $S_g$, so $\alpha_1=\alpha_2$, $d(\varphi_1^{-1}\varphi_2)=0$, and $\varphi_2=\varphi_1 R_0$ on $\widetilde S$.
\end{enumerate}

This argument gives a direct proof of Chen and Schlenker's rigidity theorem~\cite[Theorem~1.1]{CS25} for smooth metrics with $K<-1$, and extends without change to smooth metrics with degenerate curvature $K\le -1$, where the shape operator may vanish on any set.

Finally, when $d=m\in\Teich(S_g)$ is a hyperbolic metric ($K\equiv -1$), any future-convex realization $\Sigma\subset\Omega(\rho_L,\rho_R)$ is the future-convex boundary $\partial_f C(\Omega)$ of the convex core, pleated along a measured geodesic lamination $\lambda\in\ML(S_g)$ with $\rho_L=E^l_\lambda(m)$ and $\rho_R=E^r_\lambda(m)$~\cite{Mes07}. Because the proof of Theorem~\ref{thm:rigidity} in Sections~\ref{sec:klein}--\ref{sec:ext} is independent of earthquake theory, this gives a direct proof of uniqueness in Mess and Thurston's earthquake parameterization: prescribing $m$ and $\rho_L=E^l_\lambda(m)$ uniquely determines $\lambda$ and $\rho_R=E^r_\lambda(m)$.
\space

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AFP00}
L.~Ambrosio, N.~Fusco, and D.~Pallara, \emph{Functions of bounded variation and
  free discontinuity problems}, Oxford Mathematical Monographs, Clarendon
  Press, Oxford, 2000.

\bibitem{BBZ11}
T.~Barbot, F.~B\'eguin, and A.~Zeghib, \emph{Prescribing {G}auss curvature of
  surfaces in 3-dimensional spacetimes: application to the {M}inkowski problem
  in the {M}inkowski space}, Ann. Inst. Fourier (Grenoble) \textbf{61} (2011),
  no.~2, 511--591, doi:10.5802/aif.2622; arXiv:0804.1053.

\bibitem{BBD12}
T.~Barbot, F.~Bonsante, J.~Danciger, W.~M. Goldman, F.~Gu\'eritaud, F.~Kassel,
  K.~Krasnov, J.-M. Schlenker, and A.~Zeghib, \emph{Some open questions on
  anti-de {S}itter geometry}, 2012, arXiv:1205.6103.

\bibitem{BB09}
R.~Benedetti and F.~Bonsante, \emph{Canonical {W}ick rotations in 3-dimensional
  gravity}, Mem. Amer. Math. Soc. \textbf{198} (2009), no.~926, viii+164.

\bibitem{BDMS21}
F.~Bonsante, J.~Danciger, S.~Maloni, and J.-M. Schlenker, \emph{The induced
  metric on the boundary of the convex hull of a quasicircle in hyperbolic and
  anti-de {S}itter geometry}, Geom. Topol. \textbf{25} (2021), no.~6,
  2827--2911, doi:10.2140/gt.2021.25.2827; arXiv:1902.04027; with Appendix~A by
  B.~Diallo.

\bibitem{BS09}
F.~Bonsante and J.-M. Schlenker, \emph{{A}d{S} manifolds with particles and
  earthquakes on singular surfaces}, Geom. Funct. Anal. \textbf{19} (2009),
  no.~1, 41--82.

\bibitem{CEG06}
R.~D. Canary, D.~B.~A. Epstein, and P.~L. Green, \emph{Notes on notes of
  {T}hurston}, Fundamentals of Hyperbolic Geometry: Selected Expositions,
  Cambridge University Press, Cambridge, 2006, pp.~1--115.

\bibitem{CS25}
Q.~Chen and J.-M. Schlenker, \emph{Convex surfaces with prescribed induced
  metrics in anti-de {S}itter spacetimes}, Bull. Lond. Math. Soc. \textbf{57}
  (2025), no.~1, 164--180, doi:10.1112/blms.13189; arXiv:2405.01912v1.

\bibitem{Cul86}
M.~Culler, \emph{Lifting representations to covering groups}, Adv. Math.
  \textbf{59} (1986), no.~1, 64--70.

\bibitem{Dia13}
B.~Diallo, \emph{Prescribing metrics on the boundary of convex cores of
  globally hyperbolic maximal compact {A}d{S} 3-manifolds}, 2013,
  arXiv:1303.7406; published as Appendix~A of Geom. Topol. 25 (2021),
  2827--2911.

\bibitem{DS26}
B.~Dular and J.-M. Schlenker, \emph{Convex co-compact hyperbolic manifolds are
  determined by the induced metric on the boundary of their convex core}, 2026,
  arXiv:2612.00396v1.

\bibitem{FM12}
B.~Farb and D.~Margalit, \emph{A primer on mapping class groups}, Princeton
  Mathematical Series, vol.~49, Princeton University Press, Princeton, NJ,
  2012.

\bibitem{Fil11}
F.~Fillastre, \emph{Fuchsian polyhedra in {L}orentzian space-forms}, Math. Ann.
  \textbf{350} (2011), no.~2, 417--453, doi:10.1007/s00208-010-0563-x;
  arXiv:math/0702532v3.

\bibitem{Lab22}
H.~Labeni, \emph{Realizing metrics of curvature $\le -1$ on closed surfaces in
  {F}uchsian anti-de {S}itter manifolds}, J. Aust. Math. Soc. \textbf{112}
  (2022), no.~3, 312--334, doi:10.1017/S1446788720000506; arXiv:1912.03123v2.

\bibitem{LS00}
F.~Labourie and J.-M. Schlenker, \emph{Surfaces convexes fuchsiennes dans les
  espaces lorentziens \`a courbure constante}, Math. Ann. \textbf{316} (2000),
  no.~3, 465--483, doi:10.1007/s002080050339.

\bibitem{Mes07}
G.~Mess, \emph{Lorentz spacetimes of constant curvature}, Geom. Dedicata
  \textbf{126} (2007), no.~1, 3--45, \nolinkurl{doi:10.1007/s10711-007-9155-7};
  arXiv:0706.1570.

\bibitem{Mun60}
J.~Munkres, \emph{Obstructions to the smoothing of piecewise-differentiable
  homeomorphisms}, Ann. of Math. (2) \textbf{72} (1960), no.~3, 521--554.

\bibitem{PT07}
A.~Papadopoulos and G.~Th\'eret, \emph{On the topology defined by {T}hurston's
  asymmetric metric}, Math. Proc. Cambridge Philos. Soc. \textbf{142} (2007),
  no.~3, 487--496.

\bibitem{Pro25}
R.~Prosanov, \emph{Polyhedral surfaces in anti-de {S}itter $(2+1)$-spacetimes},
  2025, arXiv:2510.09313v2.

\bibitem{PS26}
R.~Prosanov and J.-M. Schlenker, \emph{Rigidity of anti-de {S}itter
  $(2+1)$-spacetimes with convex boundary near the {F}uchsian locus}, J. Lond.
  Math. Soc. (2) \textbf{113} (2026), no.~2, e70439, doi:10.1112/jlms.70439;
  arXiv:2502.01599v2.

\bibitem{PSS26}
R.~Prosanov, J.-M. Schlenker, and G.~A. Smith, \emph{On $(2,1)$-dimensional
  anti-de {S}itter spacetimes with convex boundary}, 2026, arXiv:2610.05506v2.

\bibitem{Roc70}
R.~T. Rockafellar, \emph{Convex analysis}, Princeton Mathematical Series,
  vol.~28, Princeton University Press, Princeton, NJ, 1970.

\bibitem{Tam18}
A.~Tamburelli, \emph{Prescribing metrics on the boundary of anti-de {S}itter
  3-manifolds}, Int. Math. Res. Not. IMRN \textbf{2018} (2018), no.~5,
  1281--1313, doi:10.1093/imrn/rnw278; arXiv:1604.05186v3; numbered references
  refer to this arXiv version.

\bibitem{Thu98}
W.~P. Thurston, \emph{Minimal stretch maps between hyperbolic surfaces}, 1998,
  arXiv:math/9801039.

\bibitem{TomR}
T.~S. Tomar, \emph{The boundary of the convex core of anti-de {S}itter
  spacetimes with particles and of quasi-{F}uchsian manifolds}, 2026, Version
  3, Zenodo, \nolinkurl{doi:10.5281/zenodo.25573641}.

\bibitem{TomK}
\bysame, \emph{Compact convex anti-de {S}itter spacetimes are determined by the
  hyperbolic cone metrics on their boundary}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25677520}.

\bibitem{TomP}
\bysame, \emph{Realization and global rigidity of {$\mathrm{CAT}(-1)$} {C}auchy
  surfaces in anti-de {S}itter $(2+1)$-spacetimes with massive particles},
  2026, Version 3, Zenodo, \nolinkurl{doi:10.5281/zenodo.25585180}.

\bibitem{Tom26}
\bysame, \emph{Rigidity of {F}uchsian convex surfaces in {M}inkowski and
  anti-de {S}itter 3-space for general metrics}, 2026, Version 2, Zenodo,
  doi:10.5281/zenodo.25533639; aiXiv:2612.07853.

\bibitem{TomG}
\bysame, \emph{Simultaneous uniformization and rigidity of {$\mathrm{CAT}(0)$}
  {C}auchy surfaces in flat $(2+1)$-spacetimes}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25543880}.

\bibitem{Zaj79}
L.~Zaj\'i\v{c}ek, \emph{On the differentiation of convex functions in finite
  and infinite dimensional spaces}, Czechoslovak Math. J. \textbf{29} (1979),
  no.~3, 340--348.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}